\documentclass[12pt]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage{upgreek}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{placeins}
\graphicspath{{./}{figures/}}
\usepackage[labelfont=bf,labelsep=space]{caption}
\usepackage[numbers,square,sort&compress]{natbib}

\let\cite\citep
\usepackage[hidelinks]{hyperref}

\newcommand{\Atot}{A_{\mathrm{tot}}}
\newcommand{\Asurf}{A_{\mathrm{surf}}}
\newcommand{\Afree}{A_{\mathrm{free}}}
\newcommand{\Arest}{A_{\mathrm{rest}}}
\newcommand{\Sfree}{S_E^{\mathrm{free}}}
\newcommand{\Stech}{S_E^{\mathrm{tech}}}
\newcommand{\dalc}{\Delta\alpha_{\mathrm{cat}}}
\newcommand{\dalp}{\Delta\alpha_{\mathrm{pol}}}
\newcommand{\Gz}{\Gamma_{0,q}}
\newcommand{\esm}[1]{script~#1}

\title{Closed-trajectory tests of electric-field dephasing across charge states in trapped-ion crystals}
\author{Rongzhen Dai\\[2pt]
\small Independent Researcher, Yangzhou, Jiangsu, China\\
\small \texttt{dairongzhen3@gmail.com}\quad ORCID: 0009-0005-7165-0080}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We propose a test of whether one classical electric-field process explains dephasing at two probe charges. In the harmonic model, each ion's two motional branches reunite in position and momentum before readout. For a spatially common field in the specified trap, a force on the logic ion alone matches the response per unit probe charge across settings. For fields varying separately at two fixed sites, forces conditioned on the same interferometer branch set both ions' branch separations to match both local field weights per unit probe charge. A $10~\upmu$s sequence selects the time-weighted sum or difference of the two local fields near $1$~MHz. With shared joint field statistics and coupling linear in charge, the matched weights give phase laws $X$ and $2X$ for the singly and doubly charged probes. Their contrasts $r_1=|\mathbb E e^{-iX}|$ and $r_2=|\mathbb E e^{-2iX}|$ obey $2r_1^2-r_2-1\leq0$ for arbitrary phase statistics and independent deterministic offsets. A positive calibrated lower bound on the left-hand side excludes this hypothesis for the tested controls. We bound errors from gradients and finite excursions, including midpoint shifts, and relate contrast to single-ion heating via one-sided spectra. At an equivalent single-ion heating rate of $1458$ phonons per second, the difference setting predicts a violation above the combined error budget in a Gaussian model with an extra field that exerts a force on the probe proportional to its squared charge. The predicted window for this field's one-sided spectrum at $1$~MHz is between $4.357\times10^{-11}$ and $1.127\times10^{-9}$~V$^2$\,m$^{-2}$\,Hz$^{-1}$. An engineered two-level bath also violates the bound and yields contrasts outside this Gaussian model's allowed region.
\end{abstract}

\noindent\textbf{Keywords:} electric-field noise; trapped-ion control; motional dephasing; charge states; noise spectroscopy; spatial correlations

\section{Introduction}
Electric-field fluctuations near trap electrodes drive motional heating and limit the coherence of trapped-ion motion~\cite{Brownnutt2015}. Spatial correlations between ions constrain models of surface dipoles~\cite{Galve2017}. Collective-mode heating measurements probe correlated drive noise~\cite{Kalincev2021}. Three-dimensional scans with a single ion help distinguish surface noise from technical backgrounds~\cite{Sagesser2026}. We ask whether the dephasing near a motional heating band can be accounted for by one classical electric-field process with a charge-linear coupling when the probe charge is changed. The observable in our test is the calibrated interference contrast. Heating-rate measurements provide independent spectral information for interpreting it.

A charge scan changes the equilibrium positions, normal modes and displacement of each ion. Recombining the motional branches in relative displacement and momentum enables coherent readout. A comparison across charges also requires the same time-dependent weights of the two local fields per unit probe charge. We impose this requirement throughout preparation, sensing and recombination. The charge-varying ion is the probe, and the auxiliary control ion is the logic ion. Mixed-charge calcium and ytterbium crystals realize distinct charge states in the same trap~\cite{Kwapien2007,Feldker2014,Heugel2016}. Quantum logic enables spectroscopy and cooling of ions with limited direct optical access~\cite{Schmidt2005,Micke2020,King2021}.

Inverse trajectory design for transport, state transfer and guided interferometry supplies control precedents~\cite{Palmero2014,Lu2022,Rodriguez2026}. Two-particle Coulomb models provide precedents for the static mode calculation~\cite{Penny2023}. Displaced trajectories and population readout supply tools for frequency-selective sensing~\cite{Milne2021,Keller2021}. Here the control constraint is equality of the full field response across two charge settings in the same spatial and temporal filter. For a static quadratic axial trap, a force confined to the logic ion gives a nonzero match for a spatially common field. For fields that can vary separately at the two sites, we prove the obstruction to this one-force implementation and construct a match using two conditional forces that share the same coherent branch label. A model calculation gives fixed-site sum and difference filters centred at $1$~MHz with explicit forces and finite-amplitude trajectory residuals. Using the same filter for both directions gives complementary sensitivity to common and differential fields, as in cross-correlation spectroscopy~\cite{Szankowski2016}.

We assume the same joint field statistics across charge settings and use the charge-linear electric coupling~\cite{Martinetz2022}. The phase distributions across settings are then those of $X$ and $2X$ for a single random phase $X$. The calibrated contrasts then measure $|\mathbb E e^{-iX}|$ and $|\mathbb E e^{-2iX}|$. Previous work identifies when classical-noise representations can account for pure dephasing~\cite{Chen2019,GuFranco2019}, and distinguishes a common surrogate field from setting-specific representations~\cite{SzankowskiCywinski2020}. We derive the exact region of compatible contrast pairs for a shared classical phase, allowing arbitrary phase distributions and different deterministic offsets in the two settings.

A finite trajectory can sample field variation across the two branches. We bound the associated coherence error using the field gradient, the curvature of the field and the measured or modelled trajectory midpoints. This bound enters the same error budget as force tracking and spin readout. A violation after these calibrations excludes the shared charge-linear classical phase model for the selected controls and frequency weighting. Technical voltage pickup and classical surface noise both lie within the null when their field statistics transfer and their coupling is charge-linear. A classical positional coupling and an engineered quantum bath illustrate alternative responses. Attribution to a specific mechanism requires its independently calibrated prediction.

\section{Complete response matching and the control model}\label{sec:model}

Consider a logic ion with charge $e>0$ and a probe ion with charge $qe$, where the scan contains a finite set of positive charge numbers. The algebra extends to positive real $q$; physical charge states are positive integers. Their positive masses, $m_{Lq}$ and $m_{Sq}$, may depend on the setting. The mass matrix is $M_q=\operatorname{diag}(m_{Lq},m_{Sq})$. During one complete sequence, the axial trapping potential has constant curvature $\mathcal K_q>0$ and centre $z_{0q}$:
\begin{equation}
 U_q=\frac{e\mathcal K_q}{2}\big[(z_L-z_{0q})^2+q(z_S-z_{0q})^2\big]
 +\frac{k_e q e^2}{z_S-z_L},\qquad z_S>z_L,
 \label{eq:potential}
\end{equation}
where $k_e=(4\pi\epsilon_0)^{-1}$. Settings of the curvature and centre may change between charge states. They remain static during preparation, sensing and recombination.

Writing the equilibrium separation as $s_q$, force balance gives
\begin{equation}
 s_q^3=\frac{k_e e(q+1)}{\mathcal K_q},\qquad
 z_{Lq}^{(0)}=z_{0q}-\frac{q s_q}{q+1},\qquad
 z_{Sq}^{(0)}=z_{0q}+\frac{s_q}{q+1}.
 \label{eq:equilibrium}
\end{equation}
The axial Hessian is $K_q=e\mathcal K_qH_q$, with
\begin{equation}
 H_q=\begin{pmatrix}1+c_q&-c_q\\-c_q&q+c_q\end{pmatrix},
 \qquad c_q=\frac{2q}{q+1}.
 \label{eq:hessian}
\end{equation}
Its trace is positive and its determinant is $3q>0$. The axial harmonic dynamics is stable. Transverse confinement is an additional instrument condition, treated with the numerical examples and in the Supporting Analyses.

Let $\mathbf x_q=(x_{Lq},x_{Sq})^T$ be the difference between the positions of the two coherent motional branches, measured from the same equilibrium. Let $\mathbf F_q$ be the difference of the applied forces on those branches. Their harmonic equation is
\begin{equation}
 M_q\ddot{\mathbf x}_q+K_q\mathbf x_q=\mathbf F_q,
 \qquad \mathbf x_q(0)=\dot{\mathbf x}_q(0)=0.
 \label{eq:dynamics}
\end{equation}
The interval $[0,T]$ starts before the motional branches separate. Closure requires $\mathbf x_q(T)=\dot{\mathbf x}_q(T)=0$. We allow finite, piecewise-continuous forces, so positions and velocities are continuous. Unbounded impulsive controls and time-dependent trapping curvatures are outside this control class.

One implementation of the branch-force convention is a logic qubit in a coherent superposition with conditional forces $+\mathbf F_q/2$ and $-\mathbf F_q/2$. In the harmonic model, both branches have the same quadratic Hamiltonian. Closing the relative displacement and momentum recombines the conditional displacements. Calibrated deterministic phases and the final internal-state readout are retained in the measurement map below. With logic-only actuation, the probe does not need a directly addressable internal qubit.

In the local electric-field approximation, let $E_L(t)$ and $E_S(t)$ be the axial fields at the two equilibrium sites. They are real prescribed processes. Section~\ref{sec:gradient-error} bounds spatial variation over each branch excursion in the classical electric phase. The electric contribution to the branch phase is
\begin{equation}
 \varphi_q=-\frac e\hbar\int_0^T\mathbf k_q(t)^T\mathbf E(t)\,dt,
 \qquad \mathbf k_q=D_q\mathbf x_q,
 \qquad D_q=\operatorname{diag}(1,q).
 \label{eq:phase}
\end{equation}
The kernel has units of length, $\mathbf E$ has units V\,m$^{-1}$, and the phase is dimensionless. A stochastic-phase representation for a quantum environment needs justification from that environment's reduced dynamics; the control formulas alone do not impose it.

\paragraph{Complete matching criterion.}
For square-integrable kernels, $\varphi_q$ equals $q$ times a common functional for every square-integrable pair of field inputs if and only if
\begin{equation}
 D_q\mathbf x_q(t)=q\mathbf k_*(t)\quad\hbox{almost everywhere},
 \qquad \mathbf k_*=(u,v)^T.
 \label{eq:matching}
\end{equation}
Indeed, a difference of kernels with zero pairing against every field has zero squared norm, by choosing the test field equal to that difference. Thus every exactly matched trajectory has the form
\begin{equation}
 \mathbf x_q(t)=J_q\mathbf k_*(t),\qquad J_q=\operatorname{diag}(q,1).
 \label{eq:target}
\end{equation}
This criterion concerns equality of the input maps. Equality of the actual phase laws additionally requires a common joint field law across settings. The runs need not share the same realized noise. Different sampling positions or voltage-dependent noise must be measured or bounded when transferring that law. The fixed-site construction in Section~\ref{sec:two} removes the position change from this requirement.

\section{One local actuator: obstruction and a constructive exception}\label{sec:one}

\subsection{Both axial modes do not remove the arbitrary-field obstruction}

\paragraph{Proposition 1.}
For the common electrostatic axial potential of Eq.~\eqref{eq:potential} and any two distinct positive charge settings, nonzero complete matching for arbitrary two-site fields is impossible under Eq.~\eqref{eq:dynamics} when the branch force acts only on the logic ion: $F_{Sq}(t)=0$. This holds for positive masses and a static curvature chosen separately at each charge setting.

\emph{Proof.} Substitute Eq.~\eqref{eq:target} into the unforced probe equation and divide by $m_{Sq}$:
\begin{equation}
 \ddot v+a_qv-b_qu=0,
 \quad
 a_q=\frac{e\mathcal K_q}{m_{Sq}}\frac{q(q+3)}{q+1},
 \quad
 b_q=\frac{e\mathcal K_q}{m_{Sq}}\frac{2q^2}{q+1}>0.
 \label{eq:unforced}
\end{equation}
The ratio
\begin{equation}
 \frac{a_q}{b_q}=\frac{q+3}{2q}
 \label{eq:ratio}
\end{equation}
is strictly decreasing in $q$. For distinct settings $q,r$, the pairs $(a_q,b_q)$ and $(a_r,b_r)$ cannot both coincide. Subtracting the two probe equations gives
$(a_q-a_r)v-(b_q-b_r)u=0$. If $b_q\ne b_r$, then $u=Cv$ for a constant $C$ and Eq.~\eqref{eq:unforced} becomes a homogeneous second-order equation for $v$. Its initial data are $v(0)=\dot v(0)=0$, so $v=0$ and then $u=0$. If $b_q=b_r$, the different values of $a$ give $v=0$ directly, and $b_q>0$ gives $u=0$. This proves the proposition.\hfill$\square$

The result uses the whole two-coordinate dynamics rather than a selected normal mode. It applies even if a pulse sequence excites both axial modes and even before final closure is imposed. The restriction comes from the unforced probe equation together with the requirement to create a matched response from coincident branches. It does not follow from ordinary endpoint controllability. A pre-existing separated state would change the initial-value problem; its preparation must be included when applying the proposition to a complete experiment.

The specified locality of the actuator matters. A single patterned control field that applies a known force at both sites has a different input matrix. Proposition 1 addresses a force confined to the logic ion, and does not classify every one-input force pattern. The equal-mass single-mode result follows as a narrower geometrical obstruction: the charge-weighted direction of its lower mode changes with $q$. Its full derivation is given in Supporting Analyses, Sections S10 and S12.

\subsection{An exactly reachable common-field sequence}

When $E_L(t)=E_S(t)=E(t)$, the phase depends only on $x_{Lq}+qx_{Sq}$. This single spatial input allows a closed nonzero trajectory driven by the same local actuator.

\paragraph{Proposition 2.}
Fix $\Omega>0$, independent of charge, and choose
\begin{equation}
 \mathcal K_q=\frac{m_{Sq}\Omega^2}{3eq}.
 \label{eq:common-curvature}
\end{equation}
Let $g\in C^4[0,T]$ with $g,\dot g,\ddot g,g^{(3)}$ zero at both endpoints, and define $h=g+\ddot g/\Omega^2$. The trajectories
\begin{align}
 x_{Sq}&=\frac{c_q}{3}g,\nonumber\\
 x_{Lq}&=q\left[\left(1-\frac{c_q}{3}\right)g+\frac{\ddot g}{\Omega^2}\right]
 \label{eq:common-trajectory}
\end{align}
are produced by $F_{Sq}=0$ and the finite logic-ion force
\begin{align}
 F_{Lq}={}&\frac{m_{Sq}\Omega^2}{3}g+A_q\ddot g
             +\frac{m_{Lq}q}{\Omega^2}g^{(4)},\nonumber\\
 A_q={}&m_{Lq}q\left(1-\frac{c_q}{3}\right)
       +\frac{m_{Sq}(1+c_q)}3.
 \label{eq:common-force}
\end{align}
Both branches close, and the complete common-field response is
\begin{equation}
 x_{Lq}+qx_{Sq}=qh,
 \qquad \varphi_q=qX,
 \qquad X=-\frac e\hbar\int_0^T h(t)E(t)\,dt.
 \label{eq:common-response}
\end{equation}

\emph{Proof.} The probe's restoring-force row on these trajectories is
\begin{equation}
 -c_qx_{Lq}+(q+c_q)x_{Sq}
 =-c_qq\frac{\ddot g}{\Omega^2},
 \label{eq:probe-cancellation}
\end{equation}
because $c_q(q+1)=2q$. Multiplication by $e\mathcal K_q$ cancels $m_{Sq}\ddot x_{Sq}$ exactly. Substitution into the logic row gives Eq.~\eqref{eq:common-force}; its coefficient of $g$ reduces to $m_{Sq}\Omega^2/3$. The endpoint conditions close positions and velocities, and summing the weighted coordinates gives Eq.~\eqref{eq:common-response}.\hfill$\square$

The parameter $\Omega$ fixes a useful mechanical combination, $3e\mathcal K_qq/m_{Sq}$. It is not required to equal either normal-mode frequency. The construction shapes the complete driven trajectories and therefore does not require the natural frequencies to remain equal across the scan. This distinguishes it from a freely evolving single-mode cat with matched peak separation.

A concrete choice is
\begin{equation}
 g(t)=\ell\sin^6(\pi t/T),\qquad \ell>0.
 \label{eq:envelope}
\end{equation}
Its derivatives through fifth order vanish at the endpoints, so the force and its first derivative also turn on and off at zero. The identities
$\|g\|_\infty=\ell$,
$\|\ddot g\|_\infty=6\pi^2\ell/T^2$, and
$\|g^{(4)}\|_\infty=96\pi^4\ell/T^4$
give the explicit bound
\begin{equation}
 \|F_{Lq}\|_\infty\le\ell\left[
 \frac{m_{Sq}\Omega^2}{3}+\frac{6\pi^2A_q}{T^2}
 +\frac{96\pi^4m_{Lq}q}{\Omega^2T^4}\right].
 \label{eq:force-bound}
\end{equation}
Thus shortening the sequence introduces a fourth-derivative force cost. A specified actuator force ceiling can be checked directly against this bound. Measured actuator tracking errors enter the coherence-error budget in Section~\ref{sec:certification}.

\subsection{The residual for a differential field}

For a common joint law of $(E_L,E_S)$ across settings, define $E_d=(E_L-E_S)/2$ and compare each constructed phase with $q$ times the $q=1$ phase, using a common realization to evaluate their difference. Equations~\eqref{eq:phase} and \eqref{eq:common-trajectory} give
\begin{equation}
 \varepsilon_q:=\varphi_q-q\varphi_1
 =\frac{2e}{\hbar}\frac{q(c_q-1)}3
      \int_0^T g(t)E_d(t)\,dt.
 \label{eq:differential}
\end{equation}
This is a complete-sequence identity. It requires neither a Gaussian field nor independence between the common and differential components. If the filtered differential field has a bounded second moment, then
\begin{equation}
 \|\varepsilon_q\|_2
 =\frac{2e}{\hbar}\frac{q|c_q-1|}{3}
 \left\|\int_0^T g(t)E_d(t)\,dt\right\|_2.
 \label{eq:differential-budget}
\end{equation}
The norm is the non-centred root-mean-square size. It includes a deterministic offset unless separately calibrated. Spatial correlations must be characterized over this time filter; a single heating rate or one-frequency correlation is insufficient to evaluate the integral. The exact common-field construction and its finite-precision use are therefore connected by one explicit measured quantity.

\section{A closed spatial basis at fixed sampling sites}\label{sec:two}

Two independently specified local forces, conditioned on the same coherent branch label, implement any $C^2$ target $\mathbf k_*=(u,v)^T$ whose value and first derivative vanish at both endpoints. The necessary and sufficient force prescription is
\begin{equation}
 \mathbf F_q=M_qJ_q\ddot{\mathbf k}_*+K_qJ_q\mathbf k_*.
 \label{eq:two-force}
\end{equation}
Indeed, substitution gives the matched trajectory $\mathbf x_q=J_q\mathbf k_*$, and uniqueness of the initial-value problem gives its reachability and closure. A coherent implementation target is to correlate two auxiliary internal states as $(|00\rangle+|11\rangle)/\sqrt2$, apply the local conditional Hamiltonian
\begin{equation}
 H_{\rm ctrl}(t)=-\tfrac12[\sigma_z^{L}F_{Lq}(t)\hat z_L+
                                   \sigma_z^{S}F_{Sq}(t)\hat z_S],
 \label{eq:two-branch-control-resource}
\end{equation}
and undo the internal-state encoding after motional recombination. The two joint branches then experience force differences $(F_{Lq},F_{Sq})$. At each charge setting, the apparatus must apply a local conditional force to each ion using the same coherent branch label, including through a demonstrated coherent local actuator if the probe is closed-shell.

A device implementing the $1$~MHz example must calibrate the amplitudes and relative phases of both local force transfer functions, including cross-talk and the response over the filter band. It must maintain transverse stability, verify the positions and complete trajectories after changing the electrode settings, and measure or bound their effect on the field statistics. The peak forces below are targets for differences between the two branches. The prescribed control and the resulting overlap at recombination provide separate calibration checks.

Fix a physical separation $s_0$ and choose
\begin{equation}
 \mathcal K_0=\frac{k_ee}{s_0^3},\qquad
 \mathcal K_q=\mathcal K_0(q+1),\qquad
 z_{0q}=\frac{s_0(q-1)}{2(q+1)}.
 \label{eq:fixed-sites}
\end{equation}
The equilibrium sites are then $(-s_0/2,s_0/2)$ for every charge. In this family the physical stiffness matrix has the useful polynomial form
\begin{equation}
 K_q=e\mathcal K_0
 \begin{pmatrix}3q+1&-2q\\-2q&q(q+3)\end{pmatrix}.
 \label{eq:fixed-hessian}
\end{equation}
Keeping the sites fixed removes a change of sampling position. Noise changes caused by retuning the electrode voltages are included separately in the field-law transfer calibration.

For a fixed vector $\mathbf v=(v_L,v_S)^T$, set $\mathbf k_*=g\mathbf v$. Equation~\eqref{eq:two-force} becomes
\begin{align}
 F_{Lq}&=m_{Lq}qv_L\ddot g
    +e\mathcal K_0q[(3q+1)v_L-2v_S]g,\nonumber\\
 F_{Sq}&=m_{Sq}v_S\ddot g
    +e\mathcal K_0q[-2qv_L+(q+3)v_S]g.
 \label{eq:spatial-basis-force}
\end{align}
The four choices $(1,1),(1,-1),(1,0),(0,1)$ give an overcomplete set of closed measurement kernels spanning the two-site field-response space. The sum and difference directions form a basis; the local directions provide additional readouts and consistency checks.

\paragraph{Sum and difference trajectories.}
For $\mathbf x_q^+=(qg,g)^T$ the forces are
\begin{align}
 F_{Lq}^+&=m_{Lq}q\ddot g+e\mathcal K_0q(3q-1)g,\nonumber\\
 F_{Sq}^+&=m_{Sq}\ddot g+e\mathcal K_0q(3-q)g.
 \label{eq:fixed-forces-plus}
\end{align}
For $\mathbf x_q^-=(qg,-g)^T$ they are
\begin{align}
 F_{Lq}^-&=m_{Lq}q\ddot g+3e\mathcal K_0q(q+1)g,\nonumber\\
 F_{Sq}^-&=-m_{Sq}\ddot g-3e\mathcal K_0q(q+1)g.
 \label{eq:fixed-forces-minus}
\end{align}
The restoring-force terms of the difference trajectory have equal magnitudes and opposite signs. At $q=1$ their coefficient is $6e\mathcal K_0$, as required by the relative axial mode of two equally charged ions. The complete phases are
\begin{equation}
 \varphi_q^\pm=qX_\pm,\qquad
 X_\pm=-\frac e\hbar\int_0^Tg(t)[E_L(t)\pm E_S(t)]\,dt.
 \label{eq:sum-difference-phases}
\end{equation}
Both kernels retain the same time envelope and the same sites throughout the charge scan.

For the $\sin^6$ envelope in Eq.~\eqref{eq:envelope}, sufficient force ceilings for the difference sequence are
\begin{align}
 \|F_{Lq}^-\|_\infty&\le\ell\left[
 \frac{6\pi^2m_{Lq}q}{T^2}+3e\mathcal K_0q(q+1)\right],\nonumber\\
 \|F_{Sq}^-\|_\infty&\le\ell\left[
 \frac{6\pi^2m_{Sq}}{T^2}+3e\mathcal K_0q(q+1)\right].
 \label{eq:minus-force-bounds}
\end{align}
Thus spatial subtraction has a definite actuation cost. The corresponding sum-sequence bounds follow from Eq.~\eqref{eq:fixed-forces-plus} by replacing its signed coefficients with their absolute values.

\paragraph{Local targets.}
The target $(qg,0)^T$ requires
\begin{equation}
 F_{Lq}^{L}=m_{Lq}q\ddot g+e\mathcal K_0q(3q+1)g,
 \qquad F_{Sq}^{L}=-2e\mathcal K_0q^2g,
 \label{eq:left-target}
\end{equation}
whereas $(0,g)^T$ requires
\begin{equation}
 F_{Lq}^{S}=-2e\mathcal K_0qg,
 \qquad F_{Sq}^{S}=m_{Sq}\ddot g+e\mathcal K_0q(q+3)g.
 \label{eq:right-target}
\end{equation}
A local sensitivity target therefore generally uses both actuators. This basis is a concrete implementation of spatial noise comparisons, whose general spectroscopic principles are established~\cite{Galve2017,Szankowski2016}. The contribution here is their simultaneous realization with charge-normalized complete trajectories.

\subsection{Control examples and finite-amplitude check}\label{sec:numerical}

Table~\ref{tab:forces} uses $m_L=m_S=40\,\mathrm{u}$ (unified atomic mass units), $T=10~\upmu\mathrm s$ and $\ell=20$~nm. The single-force sequence uses $\Omega/(2\pi)=1$~MHz and Eq.~\eqref{eq:common-curvature}. The two-force sequences use $s_0=10~\upmu$m. The table distinguishes peak applied probe forces from upper bounds on the logic force.

\begin{table}[htbp]
\centering\small
\caption{Peak branch-difference forces on 4001 time points and conservative logic-force ceilings. All values are in aN ($10^{-18}$ N). The probe peak is the applied force difference; it is identically zero for logic-only control.}
\label{tab:forces}
\begin{tabular}{llrrr}
\toprule
Control & $q$ & Logic peak & Probe peak & Logic bound\\
\midrule
One force, common field & 1 & 0.016464 & 0.000000 & 0.018562\\
 & 2 & 0.016058 & 0.000000 & 0.019030\\
 & 3 & 0.015740 & 0.000000 & 0.019411\\
 & 4 & 0.015457 & 0.000000 & 0.019758\\
Two forces, sum & 1 & 0.008442 & 0.008442 & 0.010015\\
 & 2 & 0.044568 & 0.008442 & 0.047715\\
 & 3 & 0.108380 & 0.000787 & 0.113100\\
 & 4 & 0.199876 & 0.019243 & 0.206169\\
Two forces, difference & 1 & 0.026898 & 0.026898 & 0.028472\\
 & 2 & 0.081481 & 0.082268 & 0.084628\\
 & 3 & 0.163750 & 0.165323 & 0.168470\\
 & 4 & 0.273703 & 0.276063 & 0.279996\\
\bottomrule
\end{tabular}
\end{table}

The harmonic integrations cover the single-force, sum, difference and both local targets. The force expressions are evaluated analytically, and the full two-coordinate equations are integrated independently. The Supporting Analyses and the archived two-force simulations give the error estimates, radial conditions and trajectory traces.

The exact-Coulomb calculation applies the single-force harmonic design to two classical branches driven by $\pm F_{Lq}/2$. At the stated 20~nm amplitude, its normalized common-kernel discrepancies for $q=1,2,3,4$ are approximately $1.1\times10^{-15}$, $2.97\times10^{-8}$, $1.40\times10^{-7}$ and $3.48\times10^{-7}$. The archived single-force simulations include this finite-amplitude check and its amplitude scan. The additional bath examples below use their separately specified effective Hamiltonians and instrument-error budgets.

\subsection{Fixed-site controls centred at 1 MHz}\label{sec:mhz-control}

The unmodulated envelope in Eq.~\eqref{eq:envelope} has Fourier components at integer multiples of $1/T$ only through $3/T$ when paired with the corresponding Fourier basis on $[0,T]$. In particular its response at $1$~MHz vanishes for $T=10~\upmu$s. A filter centred in the motional heating band can instead use
\begin{equation}
 g_b(t)=\ell\sin^6(\pi t/T)\cos[\omega_b(t-T/2)],\qquad
 \omega_b=2\pi\times 1~{\rm MHz}.
 \label{eq:mhz-envelope}
\end{equation}
The envelope and its first derivative vanish at the endpoints. With $\mathbf{k}_*=(g_b,\pm g_b)^T$ and the forces in Eqs.~\eqref{eq:fixed-forces-plus} and \eqref{eq:fixed-forces-minus}, both charge settings close and match exactly in the axial harmonic model. The carrier shifts the Fourier response to the chosen band while both spatial directions retain the same temporal weighting.

For $G_b(f)=\int_0^T g_b(t)e^{2\pi ift}\,dt$ one obtains $|G_b(f_b)|/(\ell T)=5/32$ at $f_b=\omega_b/(2\pi)$. Indeed, the constant term of $\sin^6(\pi t/T)$ is $10/32$ and the term oscillating at $2\omega_b$ integrates to zero at this duration. The neighbouring frequencies at half the carrier power are $0.890$ and $1.110$~MHz for this illustrative filter. The full frequency weighting, including the tails, enters Eq.~\eqref{eq:filtered-cross-spectrum}.

For the equal-mass fixed-site example, the higher $q=2$ axial normal mode is at $1.060$~MHz, inside the half-power band. With the ideal harmonic inverse force, the driving Fourier component projected onto a normal mode vanishes at its mode frequency, and the relative motion closes. An implementation should measure both local actuator transfer functions over the band, verify the final relative displacement and momentum, and calibrate the field statistics before and after retuning the electrodes.

For $m_L=m_S=40$~u, $s_0=10~\upmu$m, $T=10~\upmu$s and $\ell=20$~nm, the calculated peak branch-difference force pairs $(|F_L|_{\max},|F_S|_{\max})$ are $(0.04400,0.04400)$ and $(0.06032,0.04400)$~aN for the sum setting, and $(0.02555,0.02555)$ and $(0.02346,0.02982)$~aN for the difference setting, ordered by $q=1,2$. These are sampled peaks from the analytical pulse functions. In a separate axial integration with the full Coulomb interaction and the same forces, the largest sampled branch-separation discrepancy is about $1.46\times10^{-5}\ell$, for the $q=2$ difference setting. The two branch midpoints for that setting move by up to about $0.039$~nm from their respective equilibrium sites, and the largest final relative displacement and speed are about $1.31\times10^{-5}\ell$ and $6.29\times10^{-7}$~m\,s$^{-1}$. These are model residuals to include in calibration for a particular apparatus. Application requires the two coherent forces of Eq.~\eqref{eq:two-branch-control-resource}, stable transverse confinement and measured transfer functions for the actuator and readout.

\section{Calibrated records and filtered spatial covariance}\label{sec:readout}

For a setting $c$, including charge and the complete control sequence, write $z(c)$ for the complex coherence response. A calibrated analysis phase $\theta$ gives
\begin{equation}
 p(c,\theta)=A_c+B_c\operatorname{Re}\{e^{i\theta}f_cz(c)\}.
 \label{eq:readout}
\end{equation}
Here $A_c$ is the offset, $B_c\ne0$ the signed gain and $f_c$ a state-specific complex background whose factorization is independently supported. Opposite phases recover
\begin{align}
 \operatorname{Re}(f_cz)&=\frac{p(c,0)-p(c,\pi)}{2B_c},\nonumber\\
 \operatorname{Im}(f_cz)&=\frac{p(c,3\pi/2)-p(c,\pi/2)}{2B_c}.
 \label{eq:quadratures}
\end{align}
Division by $f_c$ uses a certified positive lower bound on $|f_c|$. Correlated backgrounds are instead retained in the full probability model. Closed oscillator trajectories and population readout provide established experimental precedents for this instrument description~\cite{Milne2021,Keller2021}.

\subsection{What the four spatial kernels determine}

Define the dimensionless local field integrals
\begin{equation}
 Y_L=\frac e\hbar\int_0^TgE_L\,dt,\qquad
 Y_S=\frac e\hbar\int_0^TgE_S\,dt,
 \qquad
 \Sigma_g=\begin{pmatrix}V_L&C_g\\C_g&V_S\end{pmatrix},
 \label{eq:filtered-gram}
\end{equation}
where $V_i=\operatorname{Var}(Y_i)$ and $C_g=\operatorname{Cov}(Y_L,Y_S)$. The sum and difference phase variances obey
\begin{equation}
 V_+=V_L+V_S+2C_g,\qquad
 V_-=V_L+V_S-2C_g.
 \label{eq:covariance-inversion}
\end{equation}
Consequently, the two sum/difference records determine $C_g=(V_+-V_-)/4$ and $V_L+V_S=(V_++V_-)/2$. The two local targets additionally determine $V_L$ and $V_S$ separately. The consistency conditions
\begin{equation}
 V_++V_-=2(V_L+V_S),\qquad
 V_L,V_S\ge0,\qquad C_g^2\le V_LV_S
 \label{eq:gram-consistency}
\end{equation}
provide a calibration check for these measurements under one common two-site field law. Where $V_LV_S>0$, the filtered Pearson coefficient is $\rho_g=C_g/\sqrt{V_LV_S}$.

For Gaussian phase noise, $V_{\mathbf v}=-2\ln|z_{q,\mathbf v}|/q^2$. A second-moment extraction is also available for a general field with finite second moments: scale the entire envelope and force by a real amplitude $\eta$ and use
\begin{equation}
 V_{\mathbf v}=-\left.\frac1{q^2}
 \frac{\partial^2}{\partial\eta^2}\operatorname{Re}
 \ln z_{q,\mathbf v}(\eta)\right|_{\eta=0}.
 \label{eq:amplitude-curvature}
\end{equation}
The characteristic function is nonzero in a neighbourhood of the origin. Finite amplitude estimates of this derivative require a bound on their truncation error. Thus the covariance reconstruction has either a declared Gaussian model or a controlled small-amplitude limit.

These are filtered quantities. Write $S_{LS,1}(f)$ for the one-sided cross spectrum per Hz of a stationary two-site field, equal to twice the corresponding two-sided Fourier spectrum at positive $f$. For $G(f)=\int_0^T g(t)e^{2\pi ift}dt$,
\begin{equation}
 C_g=\frac{e^2}{\hbar^2}\int_0^\infty
 |G(f)|^2\operatorname{Re}S_{LS,1}(f)\,df .
 \label{eq:filtered-cross-spectrum}
\end{equation}
Identical real filters access this symmetric projection. Additional relative delays or different filters give further projections; this distinction is standard in cross-correlation spectroscopy~\cite{Szankowski2016}. One window at one separation determines neither the full time-correlation function nor a spatial correlation length without an additional model.

Figure~\ref{fig:spatial-basis} shows the antisymmetric control forces and an ambiguity that remains for Gaussian fields. At $s_0=10~\upmu$m, the two normalized spatial correlations
\begin{equation}
 R_1(s)=e^{-|s|/(20~\upmu{\rm m})},\qquad
 R_2(s)=e^{-[s/(\sqrt{200}~\upmu{\rm m})]^2}
 \label{eq:correlation-ambiguity}
\end{equation}
have the same value $e^{-1/2}$ and the same local value 1. With the same temporal covariance they produce the same four Gaussian records at these two sites, while their spatial profiles and $1/e$ lengths differ. A separation scan distinguishes them. Within a specified one-parameter exponential model, by contrast, a measured $0<\rho_g<1$ does give $\xi=-s_0/\ln\rho_g$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{spatial_basis_v2.pdf}
\caption{Unmodulated spatial-control example. Left: branch-difference forces for the antisymmetric trajectory at the parameters of Table~\ref{tab:forces}; solid curves are logic forces and dashed curves probe forces. Right: two positive spatial covariance models with identical local variances and the same correlation at the chosen separation. The closed spatial basis determines that filtered correlation. Measurements at additional separations can distinguish these two models.}
\label{fig:spatial-basis}
\end{figure}

\section{Specified response models and finite charge tests}\label{sec:models}

\subsection{Gaussian and non-Gaussian common classical phases}

For a matched charge-linear classical field, $\varphi_q=qX$ and
\begin{equation}
 z_q=\mathbb E e^{-iqX}.
 \label{eq:characteristic}
\end{equation}
Positive random-phase and Hamiltonian-ensemble representations of pure dephasing are established~\cite{Chen2019,GuFranco2019}. Here a single distribution of $X$ is shared across the selected charge settings after full trajectory matching. This is the cross-setting consistency assumption tested below. A Gaussian $X$ with mean $\mu$ and variance $2a$ gives $z_q=e^{-iq\mu-aq^2}$. For a zero-free analytic neighbourhood of the characteristic function, its cumulants give
\begin{equation}
 \ln z_q=\sum_{m\ge1}\frac{(-iq)^m}{m!}\kappa_m.
 \label{eq:cumulants}
\end{equation}
This expansion is used only inside its convergence domain. Cumulant spectroscopy of non-Gaussian fields is an established method~\cite{Sung2019}; its role here is to state the baseline tested by the complete charge trajectories.

Let $y_q=-\ln|z_q|$ where the coherence is nonzero. Ordinary second differences in $q$ do not remove the Gaussian term: $\Delta_q^2(aq^2)=2a$ at unit spacing. A convenient Gaussian-canceling diagnostic uses divided differences in $x=q^2$:
\begin{align}
 \Gamma_{123}&=\frac1{8}\left[\frac{y_3-y_2}{5}
                         -\frac{y_2-y_1}{3}\right]
               =\frac{5y_1-8y_2+3y_3}{120},\nonumber\\
 \Gamma_{234}&=\frac1{12}\left[\frac{y_4-y_3}{7}
                         -\frac{y_3-y_2}{5}\right]
               =\frac{7y_2-12y_3+5y_4}{420}.
 \label{eq:quartic-contrasts}
\end{align}
For $y_q=b+aq^2+\gamma q^4$, both contrasts equal $\gamma$, canceling the constant and Gaussian terms. Their disagreement tests departures from this specified quartic model.

Non-Gaussian classical fields also generate these contrasts. For example, let $X=G_a+b_0S$, where $G_a$ is a centred Gaussian of variance $2a$, $S=\pm1$ with equal probabilities and the two are independent. Then
\begin{equation}
 z_q=e^{-aq^2}\cos(b_0q),\qquad
 y_q=aq^2-\ln|\cos(b_0q)|.
 \label{eq:classical-telegraph}
\end{equation}
In the region $|b_0q|<\pi/2$, the quartic term of $y_q$ is $b_0^4q^4/12$. A positive quartic contrast therefore detects departure from a Gaussian phase model, while remaining compatible with an ordinary charge-linear non-Gaussian field.

\subsection{A bounded test of the whole common-phase class}

Set $U=e^{-iX}$. Since $|U|=1$, the first two charge records satisfy
\begin{equation}
 |z_2-z_1^2|=|\mathbb E(U-\mathbb EU)^2|
 \le\mathbb E|U-\mathbb EU|^2=1-|z_1|^2.
 \label{eq:moment}
\end{equation}
Equivalently, the $3\times3$ Toeplitz moment matrix for $z_0=1,z_1,z_2$ is positive semidefinite. Equation~\eqref{eq:moment} is the elementary two-moment consequence of positive-probability Fourier representations~\cite{Chen2019}. Its zeroth moment is a mathematical normalization. The same argument gives positive semidefiniteness for higher finite Toeplitz matrices. Define
\begin{equation}
 F(z_1,z_2)=|z_2-z_1^2|+|z_1|^2-1.
 \label{eq:witness}
\end{equation}
A positive value excludes the declared common charge-linear classical phase model, including its non-Gaussian members. It tests a joint physical model: the coupling, field-law transfer and instrument calibration enter along with the field statistics. A common representation across settings is a stronger requirement than fitting each setting separately~\cite{SzankowskiCywinski2020}. Here the selected charges are measured at one fixed duration with prescribed complete kernels. The test checks whether these records share phase moments, while process-level conditions address transfer across arbitrary system contexts.

\paragraph{A phase-offset-invariant consequence.}
The reverse triangle inequality in Eq.~\eqref{eq:moment} gives
\begin{equation}
 W=2|z_1|^2-|z_2|-1\le0.
 \label{eq:modulus-witness}
\end{equation}
This consequence uses only moduli and is invariant under an arbitrary deterministic phase offset at each charge setting. For simultaneous error disks $|z_j-\widehat z_j|\le\epsilon_j$, a valid lower bound is
\begin{equation}
 W_{\rm low}=2\bigl[\max(0,|\widehat z_1|-\epsilon_1)\bigr]^2
               -(|\widehat z_2|+\epsilon_2)-1.
 \label{eq:modulus-witness-errors}
\end{equation}
A positive $W_{\rm low}$ excludes the calibrated common-phase model at the stated joint coverage. Random drift and amplitude errors enter the error disks. For the centred Gaussian positional candidate in Eq.~\eqref{eq:quartic-witness} and the bath benchmark in Eq.~\eqref{eq:quantum-example}, $0\le z_2\le z_1^2$, so $W=F$.

\paragraph{Exact compatibility of two moduli.}
For $r_1,r_2\in[0,1]$, a common classical phase distribution with $|\mathbb E e^{-iX}|=r_1$ and $|\mathbb E e^{-2iX}|=r_2$ exists if and only if
\begin{equation}
 2r_1^2-r_2-1\le0.
 \label{eq:two-modulus-compatibility}
\end{equation}
Necessity follows from Eq.~\eqref{eq:modulus-witness}. Sufficiency follows from an explicit four-atom phase distribution given in Supporting Analyses, Section S3. Thus $W$ completely characterizes compatibility of these two moduli when their phases are free. With the measured complex phases retained, Eq.~\eqref{eq:moment} supplies the corresponding stronger test.

\subsection{A local charge-quadratic positional response}\label{sec:quadratic-candidate}

As an explicit additional hypothesis, couple a real fluctuating field $\eta(t)$ to the probe position through
\begin{equation}
 \delta H_q(t)=-e q^2\eta(t)\hat z_S.
 \label{eq:quadratic-position-coupling}
\end{equation}
This operator acts within each fixed-charge sector through position. It differs from monitoring a scalar total-charge label, whose dissipator vanishes inside such a sector. Equation~\eqref{eq:quadratic-position-coupling} specifies an added positional susceptibility; its strength is a model parameter to be constrained by the data.

On the fixed-site trajectories $\mathbf x_q^\pm$, put
$Y=(e/\hbar)\int_0^Tg\eta\,dt$. If $Y$ is Gaussian with mean $\vartheta$ and variance $2\gamma$, independent of a centred Gaussian ordinary-field phase of variance $2a_\pm$, the complete response is
\begin{equation}
 z_q^\pm=\exp[-a_\pm q^2-\gamma q^4\pm i\vartheta q^2].
 \label{eq:quadratic-response}
\end{equation}
This family is physically admissible: it is an average over unitary evolution in an explicitly specified classical random positional potential. For each $q$, its dephasing channel is completely positive and trace preserving. A charge-dependent ordinary electric field $E_S^{\rm extra}(q,t)=q\eta(t)$ gives the same response with the usual charge-linear electric coupling. The finite-charge test thus detects failure of a common charge-normalized field law, and attributing this response requires independently calibrated source constraints.

For arbitrary $\vartheta$, write $r=e^{-2(a+\gamma)}$ and $s=e^{-4a-16\gamma}$. Direct substitution gives
\begin{equation}
 F=\sqrt{r^2+s^2-2rs\cos(2\vartheta)}+r-1.
 \label{eq:quadratic-general-witness}
\end{equation}
For the centred example $\vartheta=0$, the expression reduces to
\begin{equation}
 F(a,\gamma)=2e^{-2(a+\gamma)}-e^{-4a-16\gamma}-1.
 \label{eq:quartic-witness}
\end{equation}
Its maximum over $\gamma\ge0$ lies at
\begin{equation}
 \gamma_* =\frac{\ln4-2a}{14},\qquad
 F_{\max}=\frac74\exp\left[-\frac{12a+\ln4}{7}\right]-1
 \label{eq:quartic-maximum}
\end{equation}
when a positive witness is possible. In particular,
\begin{equation}
 \exists\,\gamma\ge0:\ F(a,\gamma)>0
 \quad\Longleftrightarrow\quad
 0\le a<a_c:=\frac{7\ln7-8\ln4}{12}.
 \label{eq:quartic-domain}
\end{equation}
For $0<a<a_c$, the admissible strengths form a bounded open interval between two roots of Eq.~\eqref{eq:quartic-witness}; for $a=0$, its lower endpoint is zero. This follows from
$\partial_\gamma F=4e^{-2(a+\gamma)}[4e^{-2a-14\gamma}-1]$
and $F(a,0)=-(1-e^{-2a})^2$. At large $\gamma$, both coherences vanish and $F\to-1$, closing the violation window.

\subsection{An explicit quantum-bath comparison}\label{sec:quantum-bath}

Quantum-bath propagators and classical stochastic phases have established consistency conditions for reproducing the same dephasing~\cite{GuFranco2019}; the distinction between a setting-specific fit and a transferable noise representation is analyzed in Ref.~\cite{SzankowskiCywinski2020}. The explicit comparison here keeps the coupling linear in $q$ and uses one specified engineered two-level bath across the charge settings. On a prescribed guided-path subspace, let $b=\pm1$ label the two branches and specify
\begin{equation}
 H_{B,b}^{(q)}(t)=\frac{\hbar f(t)}2
       (\omega_B\sigma_x+bqG\sigma_z),\qquad
 f(t)=\sin^6(\pi t/T),\qquad \rho_B=I/2.
 \label{eq:bath-hamiltonian}
\end{equation}
The initial logic--bath state is $\rho_{\rm logic}\otimes I/2$, with no initial logic--bath correlations. The same $\omega_B,G,f$ and initial bath state are used at every charge. The coupling is the effective local-probe electric interaction on the guided paths, with $G=eE_B\ell/\hbar$ up to the branch-sign convention. The bath drive is externally shaped by $f(t)$; $\omega_B$ is distinct from the trap parameter $\Omega$. This is a specified controlled-path Hamiltonian, with projection and trajectory-preservation errors included in its instrument budget.

Since each branch Hamiltonian is a fixed matrix times $f(t)$, its propagation is explicit. With $I_f=\int_0^Tf(t)dt=5T/16$,
\begin{equation}
 z_q=\frac12\operatorname{Tr}(U_{q,-}^{\dagger}U_{q,+})
 =1-\frac{2q^2G^2}{\omega_B^2+q^2G^2}
 \sin^2\left[\frac{I_f}{2}\sqrt{\omega_B^2+q^2G^2}\right].
 \label{eq:quantum-response}
\end{equation}
The common joint unitary gives a completely positive, trace-preserving reduced channel at each charge. At $\omega_B=0$, Eq.~\eqref{eq:quantum-response} becomes $\cos(qGI_f)$, a common classical two-point phase law. Noncommuting bath dynamics changes the ordered response when $\omega_BG\ne0$.

For $\omega_BI_f=2\pi$ and $GI_f=\pi$, independent matrix exponentiation gives
\begin{equation}
 (z_1,z_2,z_3,z_4)\simeq
 (0.947474,\ 0.070892,\ 0.533077,\ 0.269941),
 \qquad F=0.724521.
 \label{eq:quantum-example}
\end{equation}
An independent classical Gaussian background multiplies these responses by $e^{-aq^2}$. At $a=0.01,0.05,0.10$, the witness remains approximately $0.691749,0.566516,0.422440$, respectively. These are calculated outputs of one stated bath and pulse sequence. Together with Eq.~\eqref{eq:quadratic-response}, they show how the same finite-charge witness can be reached by quantum bath dynamics or by an explicitly classical charge-dependent positional response. Attributing a violation requires independent constraints on coupling nonlinearity, field-law transfer and instrument errors. Two specified implementations are distinguishable when their calibrated predictions, including uncertainties, are disjoint.

\subsection{Distinguishing specified source and coupling models}\label{sec:specified-discrimination}
The Gaussian positional family in Eq.~\eqref{eq:quadratic-response}, including a nonnegative ordinary Gaussian background, obeys
\begin{equation}
 y_1=a+\gamma,\quad y_2=4a+16\gamma,
 \qquad 4y_1\le y_2\le16y_1,
 \label{eq:gaussian-cone}
\end{equation}
for $a,\gamma\ge0$. Equivalently,
\begin{equation}
 |z_1|^{16}\le |z_2|\le |z_1|^4.
 \label{eq:gaussian-modulus-region}
\end{equation}
Conversely these inequalities, for nonzero moduli, give $\gamma=(y_2-4y_1)/12\ge0$ and $a=(16y_1-y_2)/12\ge0$. They therefore characterize the allowed modulus region for this model. The bath parameters in Eq.~\eqref{eq:quantum-example} give $|z_1|^{16}\simeq0.421770>|z_2|\simeq0.070892$. The inferred $a\simeq-0.148609$ lies outside that region. For the bath pair $z_1^{Q},z_2^{Q}$, adding a charge-linear Gaussian exponent $a_{\rm bg}$ retains this separation precisely when
\begin{equation}
 a_{\rm bg}<a_*:=\frac{16\ln|z_1^{Q}|-\ln|z_2^{Q}|}{12}
                  \simeq0.148609.
 \label{eq:background-separation-threshold}
\end{equation} A finite-error sufficient test is
\begin{equation}
 [\max(0,|\widehat z_1|-\epsilon_1)]^{16}
       > |\widehat z_2|+\epsilon_2.
 \label{eq:gaussian-model-exclusion}
\end{equation}
This comparison separates the two specified response families under their source and coupling calibrations. A charge-dependent non-Gaussian classical environment belongs to a larger model class and requires its own constraints. Equation~\eqref{eq:gaussian-model-exclusion} tests exclusion of the Gaussian positional family using the calibrated coherence moduli.

\begin{table}[htbp]
\centering\small
\caption{Contrast tests for the controlled response. The complete kernel and field-law transfer calibration apply to the shared-phase tests.}
\label{tab:inference-tasks}
\begin{tabular}{p{.14\linewidth}p{.40\linewidth}p{.37\linewidth}}
\toprule
Test & Inputs and assumptions & Conclusion\\
\midrule
$F$ & Two complex coherences and error bounds & Shared phase-law test for the pair, Eq.~\eqref{eq:moment}\\
$W$ & Two moduli and their error bounds & Exact compatibility for the ideal pair and calibrated exclusion with phase offsets\\
Gaussian region & The specified positional family, $a,\gamma\ge0$ & Exclusion using Eq.~\eqref{eq:gaussian-model-exclusion}\\
\bottomrule
\end{tabular}
\end{table}

\section{Error bounds and a conditional detection window}\label{sec:certification}

\subsection{From measured coherences to a robust witness}

Suppose calibrated estimates have simultaneous complex error radii
$|z_j-\widehat z_j|\le\epsilon_j$ for $j=1,2$. Two triangle inequalities give
\begin{equation}
 F(z_1,z_2)\ge F(\widehat z_1,\widehat z_2)
       -\epsilon_2-4|\widehat z_1|\epsilon_1-2\epsilon_1^2.
 \label{eq:moment-bound}
\end{equation}
A strictly positive right-hand side excludes the common-phase model at the stated joint coverage.

For design forecasts, uncertainty on both sides of the comparison is retained. Let $\epsilon_j^{\rm alt}$ bound the distance between a candidate's nominal response and the data, and let $\epsilon_j^{0}$ be the radius used in the common-phase test. Put $\rho_j=\epsilon_j^{\rm alt}+\epsilon_j^0$. A sufficient condition for detection is
\begin{equation}
 \mathcal C=F(z_1^{\rm alt},z_2^{\rm alt})
       -\rho_2-4|z_1^{\rm alt}|\rho_1-2\rho_1^2>0.
 \label{eq:design-certificate}
\end{equation}
To prove it, apply Eq.~\eqref{eq:moment-bound} from the candidate to the data and use $|\widehat z_1|\le|z_1^{\rm alt}|+\epsilon_1^{\rm alt}$ in the data-to-null bound. The two quadratic remainders combine into $2\rho_1^2$. On the candidate's coverage event, Eq.~\eqref{eq:design-certificate} guarantees a positive lower margin for the measured data. No independence between calibration errors is required.

The logarithmic contrasts in Eq.~\eqref{eq:quartic-contrasts} use a different precision condition. If $\epsilon_q<|\widehat z_q|$, then
\begin{equation}
 |y_q-\widehat y_q|\le
 -\ln\left(1-\frac{\epsilon_q}{|\widehat z_q|}\right).
 \label{eq:log-error}
\end{equation}
The corresponding contrast radius is the sum of these bounds weighted by the absolute coefficients in Eq.~\eqref{eq:quartic-contrasts}. At small $|z_4|$, finite-shot data may support the bounded two-charge witness while providing no finite useful four-charge logarithmic estimate. The two tasks have separate resolution requirements.

\subsection{Force and Hamiltonian errors}

For a classical phase error $\varepsilon_q$, the characteristic response satisfies
\begin{equation}
 |z_q-z_q^{\rm ideal}|\le\mathbb E|\varepsilon_q|
 \le\|\varepsilon_q\|_2.
 \label{eq:phase-bound}
\end{equation}
This uses a non-centred RMS norm and permits correlation with the desired phase. For a deterministic kernel error and non-centred field second moment $C(t,s)$,
\begin{equation}
 \mathbb E\varepsilon_q^2=
 \frac{e^2}{\hbar^2}\int_0^T\!\int_0^T
 \delta\mathbf k_q(t)^TC(t,s)\delta\mathbf k_q(s)\,dt\,ds.
 \label{eq:covariance-budget}
\end{equation}
The force-to-trajectory Green function and its $L^2$ bound are given in Supporting Analyses, Section S7. Any final motional nonclosure caused by tracking errors contributes a separately calibrated coherence radius to the instrument budget. Independent constant gains instead give $\delta\mathbf F_q=\operatorname{diag}(\lambda_{Lq},\lambda_{Sq})\mathbf F_q$. Supporting Analyses, Section S23, propagates both gain sensitivities, includes thermal overlap from residual branch displacement, and gives an unmodulated $10~\upmu$s difference-sequence example with each gain bounded by $10^{-3}$. Its phase radius uses a specified covariance bound for both tested hypotheses. A particularly transparent calibration model is a multiplicative force error $\delta\mathbf F_q=\lambda_q\mathbf F_q$ with $|\lambda_q|\le r_F$. In the harmonic model, the complete trajectory and its phase scale by $1+\lambda_q$, giving a coherence radius at most $r_F\|\varphi_q\|_2$ and preserving endpoint closure.

For the quantum-bath model, the error bound must account for both conditional Hamiltonians. Duhamel's inequality gives
\begin{equation}
 |\delta z_q|\le\frac1\hbar\int_0^T
   [\|\delta H_{B,+}^{(q)}(t)\|+
    \|\delta H_{B,-}^{(q)}(t)\|]dt.
 \label{eq:duhamel}
\end{equation}
A directly calibrated relative error $r_G$ in $G$ contributes at most $q|G|I_f r_G$. Common-path shifts, errors in the bath drive and controlled-path projection enter the full Hamiltonian budget in Eq.~\eqref{eq:duhamel}. In particular, a common addition proportional to $\sigma_z$ can change the response because it need not commute with the bath drive, even when the relative ion path is preserved. This specifies the additional calibration supplied by an implementation of Eq.~\eqref{eq:bath-hamiltonian}.

Finally, Eq.~\eqref{eq:readout} maps a coherence radius $\epsilon_c$ to an absolute probability radius at most $b_ch_c\epsilon_c$ when $|B_c|\le b_c$ and $|f_c|\le h_c$. Other readout error bounds enter the budget once.

\subsection{Spatial field variation along finite branches}\label{sec:gradient-error}

Let $d_{iq}$ be the signed separation of the two branch centres of ion $i$ in setting $q$, and $c_{iq}$ the displacement of their midpoint from its fixed equilibrium site $z_i^{(0)}$. Write $E_i^{(q)}(z,t)$ for the axial field in its neighbourhood, with $Q_L(q)=1$ and $Q_S(q)=q$. In the guided-path description the exact electric contribution is the field integral between the branch centres. Its spatial error relative to evaluating the field at $z_i^{(0)}$ is controlled by bounds $\mathcal L_{iq}$ and $\mathcal M_{iq}$ on $|\partial_z E_i^{(q)}|$ and $|\partial_z^2 E_i^{(q)}|$ on the segment from the equilibrium site to the midpoint and on the branch interval, respectively. For each time and field realization,
\begin{align}
 &\left|\int_{-d_{iq}/2}^{d_{iq}/2}
   E_i^{(q)}(z_i^{(0)}+c_{iq}+y,t)\,dy
       -d_{iq} E_i^{(q)}(z_i^{(0)},t)\right| \nonumber\\
 &\hspace{7mm}\le
 \mathcal L_{iq}|d_{iq}|\,|c_{iq}|
 +\frac{\mathcal M_{iq}}{24}|d_{iq}|^3 .
 \label{eq:spatial-variation-bound}
\end{align}
Taylor expansion about the midpoint gives an odd first-order term whose signed symmetric integral vanishes. Integrating the bound $\mathcal M_{iq}y^2/2$ gives the cubic term. Comparing the midpoint field with the fixed-site field gives the gradient term.

The electric phase error consequently contributes a coherence radius
\begin{equation}
 B_q=\frac{e}{\hbar}\sum_{i=L,S}Q_i(q)\,
 \mathbb E\int_0^T\left[
    \mathcal L_{iq}|d_{iq}|\,|c_{iq}|
    +\frac{\mathcal M_{iq}}{24}|d_{iq}|^3
 \right]dt.
 \label{eq:spatial-coherence-radius}
\end{equation}
The expectations allow stochastic derivative bounds with a finite integral. For a shared law of the fields at the equilibrium sites, use the radii $\epsilon_q+B_q$ in Eq.~\eqref{eq:modulus-witness-errors}, with $\epsilon_q$ covering the other calibrated errors, including field weighting, motional overlap and readout. The coverage statement applies jointly to the radii used in the inequality. This prescription permits different derivative bounds in the two charge settings. A positive lower witness after these contributions excludes the stipulated charge-linear shared phase law at the fixed sites.

For the ideal centred sum or difference trajectory of Eq.~\eqref{eq:mhz-envelope}, $\frac{e}{24\hbar}\int |g_b|^3\,dt\simeq3.99\times10^{-16}$~m$^3$\,V$^{-1}$. With time-independent derivative ceilings, this coefficient multiplies $q^3\mathcal M_{Lq}+q\mathcal M_{Sq}$ in Eq.~\eqref{eq:spatial-coherence-radius}. If the full spatial field law in the two neighbourhoods is also shared, a sharper comparison is available for exactly centred matched paths. The probe integral cancels between the $q=2$ phase and twice the $q=1$ phase, since the probe takes the same excursion with doubled charge. For a logic-ion separation $u$, write $I(u)=\int_{-u/2}^{u/2}E_L(z_L^{(0)}+y,t)\,dy$. With $a=|u|/2$, the difference $I(2u)-2I(u)$ is, up to sign, the integral from $0$ to $a$ of $H(y+a)-H(y)$, where $H(y)=E_L(z_L^{(0)}+y,t)+E_L(z_L^{(0)}-y,t)$. The bound $|H'(y)|\le2\mathcal M_L y$ gives $|I(2u)-2I(u)|\le\mathcal M_L|u|^3/4$. Thus the spatial contribution can instead be allowed as an upper offset of the true modulus witness,
\begin{equation}
 W\le \frac{e}{4\hbar}\,\mathbb E\int_0^T\mathcal M_L|u|^3\,dt.
 \label{eq:witness-curvature-offset}
\end{equation}
Here a coupled realization of the common field law relates the two phase histories. The phase difference bounds the change of the $q=2$ contrast from the second moment of the $q=1$ phase by $|e^{ix}-e^{iy}|\le|x-y|$. The unit-circle moment inequality then gives Eq.~\eqref{eq:witness-curvature-offset}. The instrument-only lower witness can be compared with this upper offset. For $u=g_b$ and a constant ceiling $\mathcal M_L$, the multiplier is $2.39\times10^{-15}$~m$^3$\,V$^{-1}$. The general bound in Eq.~\eqref{eq:spatial-coherence-radius} accounts for displaced midpoints and separate settings.

These coefficients convert apparatus-specific derivative bounds into contrast tolerances. The model calculation supplies the paths and force targets. Field derivatives, transfer of the field statistics under electrode retuning, and any wave-packet correction to the guided-path calculation require corresponding calibration or separate bounds.

\subsection{Heating calibration and the 1 MHz violation window}\label{sec:forecast}

Use the pulse $g_b$ of Eq.~\eqref{eq:mhz-envelope} with $T=10~\upmu$s and $\ell=20$~nm. A single ion of charge $e$ and reference mass $m=40$~u in a mode at $f_b=1$~MHz fixes the heating-rate scale~\cite{Brownnutt2015},
\begin{equation}
 \dot{\bar n}_{\rm ref}=\frac{e^2}{4m\hbar(2\pi f_b)}\,S_{E,1}(f_b).
 \label{eq:one-sided-heating}
\end{equation}
Here $S_{E,1}$ is the one-sided electric-field spectrum per Hz, and the rate is that of the reference single-ion oscillator. Using it to predict a fringe loss requires a spectrum across the filter and the two-site cross spectrum.

In the example, the two sites have the same ordinary spectrum $S_{E,1}(f)=S_{E,1}(f_b)P_0(f)$ and real cross spectrum $\rho S_{E,1}(f)$, with $\rho=e^{-1/2}$. The band shape is $P_\beta(f)=(f/f_b)^{-\beta}$ on $0.5$--$1.5$~MHz and zero outside. The plotted spectra use $\beta=0$. With $G_b(f)$ the transform of the full pulse, define
\begin{align}
 J_\beta&=\int_0^\infty |G_b(f)|^2 P_\beta(f)\,df,\nonumber\\
 V_0&=\frac{e^2}{\hbar^2}S_{E,1}(f_b)J_0,\qquad
 a_\pm=V_0(1\pm\rho),\qquad
 \gamma=\frac{e^2}{2\hbar^2}S_{\eta,1}(f_b)J_0.
 \label{eq:band-design}
\end{align}
The additional local field $\eta$ in Eq.~\eqref{eq:quadratic-position-coupling} is independent of the ordinary Gaussian field and has the stipulated one-sided spectrum $S_{\eta,1}(f_b)P_0(f)$. Its variance contributes $\gamma q^4$ equally to the two spatial settings. The ordinary fringe loss in the Gaussian example is $1-e^{-q^2a_\pm}$. An integral of the actual filter gives $J_0=2.25585935\times10^{-22}$~m$^2$\,s, checked against the full positive-frequency weight $(1/2)\int_0^T g_b(t)^2\,dt$. The omitted portion of that weight is $8.9\times10^{-9}$. An experimental spectrum outside the modelled band enters through the same filter or through an independent error bound.

At $S_{E,1}(f_b)=10^{-11}$~V$^2$\,m$^{-2}$\,Hz$^{-1}$, the equivalent heating rate is $1458$ phonons\,s$^{-1}$ and $V_0=0.005207$. At $q=2$, the ordinary fringe losses are $3.29\%$ in the sum setting and $0.816\%$ in the difference setting. The two contrasts at $q=1,2$ remain compatible with the shared classical law in this Gaussian example, with $W=-(1-e^{-2a_\pm})^2$. The sum and difference losses quantify sensitivity to spatial correlations. The modulus witness tests whether a common charge-linear phase law fits the two charge settings after calibration.

For scale, a weighted free-intercept fit to one deposited axial heating scan of $^{9}$Be$^+$ at $0.990$~MHz and $152~\upmu$m gives $1.52(27)$ phonons\,s$^{-1}$~\cite{Sagesser2026}. Its one-sided spectrum is $2.31\times10^{-15}$~V$^2$\,m$^{-2}$\,Hz$^{-1}$ at the measured frequency. Using the reported nearby axial spectral slope $\beta=1.7$ as an illustrative continuation across our band gives $J_{1.7}=2.29972\times10^{-22}$~m$^2$\,s and a $40$~u reference rate of about $0.332$ phonons\,s$^{-1}$. With the stipulated two-site correlation this amplitude gives $q=2$ sum and difference fringe losses of $7.76\times10^{-6}$ and $1.90\times10^{-6}$. The single-ion data anchor the spectrum at one frequency. The continuation and two-site correlation are model inputs.

\paragraph{One budget for both spatial settings.}
For one preselected spatial setting, take $q=1,2$, four analysis phases and $N=10^6$ independent trials per phase and charge. The statistical radius is evaluated for the calibrated readout with $B=1/2$ and $|f|=1$. With $\alpha=0.01$, the same argument as in the Supporting Analyses applies. For each of the eight Bernoulli settings at one preselected duration and one spatial protocol, Hoeffding's inequality bounds a sample-mean error by $t=\sqrt{\ln(16/\alpha)/(2N)}$ with simultaneous probability at least $1-\alpha$ after a union bound~\cite{Hoeffding1963}. Each calibrated quadrature is a difference of two probabilities, giving the complex-coherence radius
\begin{equation}
 \epsilon_{\rm stat}=2\sqrt{\frac{\ln(16/\alpha)}{N}}=0.0054324.
 \label{eq:shot-radius}
\end{equation}
The two conditional forces have a common fractional gain error of at most $r_F=10^{-3}$ within each charge setting. We use a phase RMS ceiling $R_q=3.2q$ and a remaining coherence allowance $\epsilon_{\rm cal}=0.002$ for calibrated readout, motional overlap, other tracking errors and any independently bounded field-law transfer error. Independent actuator errors outside the common-gain description need separate calibration within the applicable budget.

Equation~\eqref{eq:spatial-coherence-radius} includes stochastic midpoint motion through the time-integrated expectation of $\mathcal L_{iq}|d_{iq}|\,|c_{iq}|$. To bound $B_q$ experimentally, use the two branch trajectories to estimate or bound their separation $d_{iq}$ and midpoint offset $c_{iq}$, and calibrate upper bounds on the field gradient and curvature over the regions they sample. Apply these bounds to the weighted expectation in that equation, or use upper envelopes for its factors. The forecast uses $B_1=0.0005814$ and $B_2=0.0023623$ as calibration targets. One sufficient combination is a midpoint excursion of at most $0.05$~nm and ceilings $\mathcal L_{iq}\le3\times10^4$~V\,m$^{-2}$ and $\mathcal M_{iq}\le5\times10^{11}$~V\,m$^{-3}$ for the ordinary field. With $q|g_b|$ and $|g_b|$ the ideal separation magnitudes on the two sites, use their envelopes enlarged by the gain tolerance and an additional displacement allowance of $1.6\times10^{-5}\ell$. The stipulated full positional potential of Eq.~\eqref{eq:quadratic-position-coupling} is spatially linear at the probe; its force is uniform over the branch interval in this model. With these envelopes, the sufficient combination yields the stated $B_q$ values. The single-hypothesis radii for either spatial direction are
\begin{equation}
 \epsilon_q^0=\epsilon_q^{\rm alt}
 =\epsilon_{\rm stat}+\epsilon_{\rm cal}+r_FR_q+B_q,
 \label{eq:design-radii}
\end{equation}
giving $0.011214$ and $0.016195$. These are prospective requirements on the actual experiment. The ordinary field and the additional position coupling can drive common motion of the branch centres. The open-loop control calculation in Sec.~\ref{sec:mhz-control} fixes the relative paths; it supplies no bound on this stochastic midpoint motion. If feedback or selection is used, the effective kernels, shared field statistics and candidate contrast predictions must be checked for the resulting records. The candidate's phase RMS divided by $q$ remains below $3.025$ over the plotted range $\dot{\bar n}_{\rm ref}\le10^5$ phonons\,s$^{-1}$ and $0\le\gamma\le1$. The corresponding ceiling and spatial bounds for the null must be calibrated as well. Summing absolute Fourier coefficients of the four force pairs bounds the largest continuous branch-difference force, including the common gain tolerance, by $0.0604$~aN. Each plotted window has the same $0.1$~aN actuator ceiling.

\paragraph{Modulus violation under the error bounds.}
Write $r_j^{\rm alt}=\exp(-a_\pm j^2-\gamma j^4)$ and $d_j=\epsilon_j^{\rm alt}+\epsilon_j^0$. On the candidate's calibrated coverage event, the measured modulus at $j=1$ is at least $r_1^{\rm alt}-\epsilon_1^{\rm alt}$ and that at $j=2$ is at most $r_2^{\rm alt}+\epsilon_2^{\rm alt}$. Substitution into the data-to-null bound, Eq.~\eqref{eq:modulus-witness-errors}, gives the prospective margin
\begin{equation}
 \mathcal C_W =
 2\big[\max(0,r_1^{\rm alt}-d_1)\big]^2-r_2^{\rm alt}-d_2-1.
 \label{eq:band-modulus-certificate}
\end{equation}
A positive lower margin means that the measured contrast pair excludes the calibrated shared-phase explanation. Instrument bounds are taken jointly. A point in Fig.~\ref{fig:detection-window} corresponds to one preselected design; a scan with adaptive choices needs its own allocation of statistical coverage.

At the $1458$ phonons\,s$^{-1}$ reference, the approximate roots in $\gamma$ are $(0.011697,0.286947)$ for the sum setting and $(0.011341,0.293621)$ for the difference setting. Accordingly, conservative interior windows for the additional one-sided spectrum $S_{\eta,1}(f_b)$ are $(4.493\times10^{-11},\,1.102\times10^{-9})$ and $(4.357\times10^{-11},\,1.127\times10^{-9})$~V$^2$\,m$^{-2}$\,Hz$^{-1}$, respectively. At fixed pulse and calibration, raising the ordinary background closes the sum window at $\dot{\bar n}_{\rm ref}\simeq2.68\times10^4$ phonons\,s$^{-1}$. The difference window remains open at the upper end of the illustrated scan. These windows are conditional predictions for the specified classical positional alternative. The heating-rate conversion fixes the spectral scale at the reference frequency. The baseline contrast also depends on the frequency profile and the two-site cross spectrum.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.98\linewidth]{forecast_1MHz_one_sided.pdf}
\caption{Sensitivity and conditional violation windows for the $10~\upmu$s pulse. (a) Frequency responses of the modulated and unmodulated trajectories. Shading marks the model band. (b) Ordinary fringe loss under the declared Gaussian spectrum and spatial correlation. The $q=1$ sum and $q=2$ difference curves nearly overlap at $\rho=e^{-1/2}$. The dotted line gives the single-coherence statistical radius. (c) Modulus witness and calibrated lower margin at the $1458$ phonons\,s$^{-1}$ reference. (d) Positive intervals of the lower margin as the equivalent background heating rate changes. The sum window closes where its maximum lower margin reaches zero. The vertical lines in (b) and (d) mark the reference heating rate. The two spatial settings use identical statistical and instrument allowances.}
\label{fig:detection-window}
\end{figure}

\section{Conclusion}

A comparison of electric-field dephasing across probe charges can be made at fixed sampling sites and with the same complete field weighting. In the specified static quadratic axial trap, one local force yields an exactly matched common-field response. Two coherent conditional forces yield both sum and difference responses for general two-site fields. The $1$~MHz example supplies a matched design in a motional heating band together with force targets and a finite-amplitude check.

The first test uses Eq.~\eqref{eq:two-modulus-compatibility} to exclude a shared classical phase law with charge-linear coupling when the two calibrated contrasts violate its bound. The coherence radii include finite excursions, midpoint motion and instrument errors. The second test uses Eq.~\eqref{eq:gaussian-model-exclusion} to exclude the specified Gaussian charge-quadratic positional model, including its ordinary Gaussian background, when the calibrated contrast pair lies below the allowed modulus region. The engineered two-level bath gives a model example that violates the first bound and falls outside the second region. Other charge-dependent classical environments require their own calibrated constraints.

\FloatBarrier
\section*{Methods and reproducibility}

The companion script \path{verify_p03_mhz_gradient.py} reproduces the $1$~MHz filter response, forces, axial trajectory checks and spatial-error coefficients. It evaluates the Fourier transform analytically and by quadrature, propagates both branches using DOP853 in the harmonic and full Coulomb models, and records the inputs and numerical results. The script \path{verify_p03_1MHz_forecast.py} integrates the same filter against the one-sided band spectra, re-fits the deposited heating scan, propagates the spatial and instrument radius, and reproduces Fig.~\ref{fig:detection-window}. The archive identified in Data and code availability contains both scripts, the heating-scan extract and the numerical output. Table~\ref{tab:inference-tasks} lists the assumptions of the individual response tests. The accompanying replication files include independent-gain and finite-source calculations, the self-contained program \path{compute_v2.py}, force-table inputs, the unmodulated sum/difference detection forecasts, twelve harmonic integrations, parameter values, package versions and output hashes. The integrations cover the difference and two local targets for $q=1,2,3,4$, with analytic force functions and independent DOP853 propagation on a 4001-point grid. The replication files also contain the single-force and sum-sequence calculations and the full-Coulomb branch checks. A separate matrix-exponentiation calculation checks the specified quantum bath, the Kraus completeness relation, Choi eigenvalues and the finite Toeplitz witness for the effective branch-bath model. For the exploratory calculations and code development disclosed in Acknowledgements, the checks were analytic derivations and direct numerical comparisons, as described above. The cited claims were assessed against the original sources.

The Supporting Analyses identify the code for the single-mode, spectral, stability and public-data calculations. The measurements of Ref.~\cite{Sagesser2026} use a single $^{9}$Be$^{+}$ ion in a Penning trap. Those deposited fixed-charge heating records benchmark the calibration pipeline; the cross-charge detection windows are prospective predictions. Calculation settings and prospective calibration targets are specified with each result.

\appendix
\section{Local charge-density sources and noise bounds}\label{sec:density-source}

We now construct a local-density model for charge-dependent dephasing. A dimensionless charge density, a positive spatial rate measure and the complete ion trajectories determine a dephasing exponent. This supplies a physical interface between a proposed irreversible source dynamics and observable loss of positional coherence. A source relation connecting the rate measure to a specified conservative action then makes that implementation quantitatively testable against ordinary backgrounds. A total-charge operator $Q$ is scalar inside a fixed-charge sector, so $\mathcal D[f(Q)]$ vanishes there. A positional density mode supplies the required nontrivial carrier map.

For the two ions, use the dimensionless density mode
\begin{equation}
 n_{\mathbf k,q}(\hat{\mathbf r}_L,\hat{\mathbf r}_S)
 =e^{i\mathbf k\cdot\hat{\mathbf r}_L}
       +q e^{i\mathbf k\cdot\hat{\mathbf r}_S},
 \label{eq:local-density}
\end{equation}
and the positive paired real/imaginary generator
\begin{equation}
 \mathcal L_{\Lambda,q}\rho=
 \int\{\mathcal D[\operatorname{Re}n_{\mathbf k,q}]
       +\mathcal D[\operatorname{Im}n_{\mathbf k,q}]\}\rho\,
       d\Lambda(\mathbf k).
 \label{eq:density-generator}
\end{equation}
Here $\mathcal D[A]\rho=A\rho A^\dagger-\{A^\dagger A,\rho\}/2$ and $\Lambda$ is a finite positive rate measure. Under the stated guided-path error bounds, the source exponent is
\begin{align}
 \chi_{q,\mathbf v}^{\rm src}
 &=\int w_{q,\mathbf v}(\mathbf k)d\Lambda(\mathbf k),\nonumber\\
 w_{q,\mathbf v}(\mathbf k)
 &=\frac12\int_0^T|\Delta n_{\mathbf k,q}(t)|^2dt,\qquad
 \Delta n_{\mathbf k,q}
 =\sum_{i=L,S}q_i
  [e^{i\mathbf k\cdot\mathbf r_i^+}-e^{i\mathbf k\cdot\mathbf r_i^-}],
 \label{eq:density-exact-weight}
\end{align}
with $q_L=1,q_S=q$. The factor $1/2$ follows from the coherence decay of each Hermitian dissipator. The complete trajectories, including splitting and recombination, enter this weight. Charge-density decoherence kernels and their environmental realizations have established antecedents~\cite{Martinetz2022}.

For the fixed-site sum/difference paths, the small-displacement limit is
\begin{equation}
 w_{q,\pm}(\mathbf k)
 =q^2 I_g k_z^2[1\pm\cos(k_zs_0)]+o(\ell^2).
 \label{eq:density-linear-weight}
\end{equation}
Finite $\int k_z^2d\Lambda$ suffices for the integrated leading limit by dominated convergence. A quantitative finite-amplitude remainder needs its own bound on a spatial moment or tail; the exact positive weight in Eq.~\eqref{eq:density-exact-weight} remains available without a Taylor truncation. Finite spatial gradients can therefore generate higher charge powers even for a common classical local source. Testing a linear electric-field kernel requires this spatial approximation to be calibrated, or the full branch form factor to be evaluated. The Coulomb calculation checks mechanical trajectory accuracy; the full density form factor or an independent spatial-spectrum bound controls the spatial-noise approximation. At leading order, a charge-linear local-density source can share the same $q^2$ response as ordinary Gaussian electric noise.

Suppose an independently specified source implementation ties its conservative action to a positive measure $\Lambda_V$ in the same mode normalization and imposes
\begin{equation}
 d\Lambda\ge\zeta\,d\Lambda_V\ge0.
 \label{eq:same-source-floor}
\end{equation}
This is an additional source relation. Continuous-monitoring and instantaneous-feedback models provide examples of such noise costs after their coupling and units are fixed~\cite{TilloyDiosi2017}; the lower relation leaves the actual excess noise free. Positivity gives the trajectory-specific certificate
\begin{equation}
 \chi_{q,\mathbf v}^{\rm src}\ge\zeta B_{q,\mathbf v},
 \qquad
 B_{q,\mathbf v}=\int w_{q,\mathbf v}\,d\Lambda_V.
 \label{eq:source-projection-bound}
\end{equation}
All quantities refer to these ions and this complete sequence. If independent additive dephasing backgrounds have a lower bound on their combined exponent $b_L$ and the calibrated total exponent has upper limit $d_U$, a finite $0<B_{q,\mathbf v}<\infty$ implies
\begin{equation}
\zeta\le\frac{d_U-b_L}{B_{q,\mathbf v}}\qquad(d_U\ge b_L).
 \label{eq:source-fraction-bound}
\end{equation}
If $d_U<b_L$, the assumed additive model is already incompatible with the bounds. Compatibility is checked jointly across kernels using one source measure and one allowed background family. Equations~\eqref{eq:quadratic-position-coupling}, \eqref{eq:bath-hamiltonian} and \eqref{eq:density-generator} define separate response models. The source relation in Eq.~\eqref{eq:same-source-floor} constrains the rate measure of the local-density model; a minimum-noise choice fixes a particular member of that model family.

\paragraph{An explicit positive spatial source.}
Choose an even axial rate measure supported at $\mathbf k=\pm k_0\mathbf e_z$, with total rate $\nu$ and $k_0=\pi/(3s_0)$. Its reference measure is
\begin{equation}
 d\Lambda_V=\frac{\nu}{2}
 [\delta_{k_0\mathbf e_z}+\delta_{-k_0\mathbf e_z}],
 \qquad [\nu]={\rm s}^{-1}.
 \label{eq:finite-spatial-source}
\end{equation}
The finite rate and wave number make the exact weight finite. On symmetric branches about the fixed sites, set $u(t)=k_0g(t)/2$. Equation~\eqref{eq:density-exact-weight} gives the dimensionless projections
\begin{equation}
 B_{q,\pm}=2\nu\int_0^T\!
 [\sin^2(qu)+q^2\sin^2u
       \pm2q\sin(qu)\sin u\cos(k_0s_0)]dt.
 \label{eq:finite-spatial-projections}
\end{equation}
At $s_0=10~\upmu$m, $\ell=20$~nm and $T=10~\upmu$s, exact integration gives $B_{1,+}/\nu\simeq1.48430\times10^{-11}$~s and $B_{1,-}/\nu\simeq4.94765\times10^{-12}$~s. For the realization $\Lambda=\zeta\Lambda_V$, both source exponents equal $\zeta B_{q,\pm}$. The lower source relation alone supplies separate lower bounds for the two exponents. Thus $B_{q,+}\simeq(3/2)\nu q^2k_0^2I_g$ and
$B_{q,-}\simeq(1/2)\nu q^2k_0^2I_g$ at small amplitude. This common source predicts both spatial readouts with one $\nu$. With $\nu$ fixed by the source calibration, exponent bounds constrain the source-strength parameter $\zeta$ through Eq.~\eqref{eq:source-fraction-bound}; otherwise they constrain the product $\zeta\nu$. The mode measure and the source relation specify this realization. The example supplies a concrete source--motion--readout prediction for comparison with separately calibrated electric-field backgrounds.

For a stationary Gaussian background, one can also bound the ordinary contribution from above. Let $S_{\rm bg,1}(f)\succeq0$ be its one-sided two-site spectral matrix per Hz, so its dephasing exponent is $\chi_{\rm bg}=\int_0^\infty\operatorname{tr}[W(f)S_{\rm bg,1}(f)]\,df$. For the fixed-site kernel $qg\mathbf v$, the normalization is $W=(e^2q^2/2\hbar^2)|G(f)|^2\mathbf v\mathbf v^T$. The factor $1/2$ converts the phase variance to its Gaussian exponent. Suppose independent probe constraints are
$\int_0^\infty\operatorname{tr}[C_j(f)S_{\rm bg,1}(f)]\,df\le u_j$.
For a target weight matrix $W(f)\succeq0$, any $a_j\ge0$ satisfying
\begin{equation}
 \sum_j a_jC_j(f)\succeq W(f)
 \quad\hbox{for positive frequencies, including the filter tails}
 \label{eq:spectral-cover}
\end{equation}
gives a background bound $b_U=\sum_j a_ju_j$. The proof is the positivity of the trace of a product of positive matrices, integrated over frequency. A target-sensitive direction invisible to every probe can instead carry arbitrarily large positive spectral weight. The coverage condition makes explicit what the background calibration must observe. For a measured exponent lower limit $d_L>b_U$, the declared Gaussian ordinary-background class is excluded. A non-Gaussian extension requires an additional bound on the higher-cumulant remainder; second-order spectral data alone do not bound its full coherence exponent.

These bounds from positive spectra and the nonlinear-response witness answer different physical questions. They use the same controlled trajectories but different source premises. When two mechanisms generate the same controlled multi-time process on all accessible degrees of freedom and the same instrument, their recorded probabilities coincide. Distinction then requires a separately calibrated source constraint, such as Eq.~\eqref{eq:same-source-floor}, or a different predicted response under an allowed control.

\section*{Acknowledgements}
\noindent\emph{Validation of exploratory calculations and code by analytic derivation and numerical comparison is detailed in Methods and reproducibility.}\par\bigskip\par
Anthropic Claude, OpenAI ChatGPT, and OpenAI Codex assisted with exploratory analysis, literature searches, language editing and preparation of draft text, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Statements and Declarations}

\paragraph{Funding.} No funding was received for this study.

\paragraph{Competing interests.} The author declares no competing interests.

\paragraph{Data and code availability.} Zenodo version~6, \url{https://doi.org/10.5281/zenodo.24200923}, contains \path{Reproduction_1MHz.zip} for the $1$~MHz controls, spatial-error bounds, heating-scan extract and one-sided sensitivity forecast, \path{ESM_5.zip} for the single-force and full-Coulomb checks, and \path{ESM_6.zip} for the two-force benchmarks and unmodulated forecasts. The Supporting Analyses identify the additional archives and their contents. The earlier unmodulated reference release is Zenodo version~5, \url{https://doi.org/10.5281/zenodo.24199255}. The complete public heating dataset is available at \url{https://doi.org/10.3929/ethz-c-000796764}. The preprint is also available as Zenodo version~4 at \url{https://doi.org/10.5281/zenodo.22088680}.

\paragraph{Author contribution.} R.D. conceived and directed the study and is the sole author.

\clearpage
\clearpage
\begingroup
\makeatletter
\renewcommand{\normalsize}{\@setfontsize\normalsize{10.95}{13.6}\abovedisplayskip 11pt plus 3pt minus 6pt\abovedisplayshortskip 0pt plus 3pt\belowdisplayshortskip 6.5pt plus 3.5pt minus 3pt\belowdisplayskip\abovedisplayskip}
\renewcommand{\small}{\@setfontsize\small{10}{12}}
\renewcommand{\footnotesize}{\@setfontsize\footnotesize{9}{11}}
\renewcommand{\scriptsize}{\@setfontsize\scriptsize{8}{9.5}}
\renewcommand{\large}{\@setfontsize\large{12}{14}}
\renewcommand{\Large}{\@setfontsize\Large{14.4}{18}}
\renewcommand{\LARGE}{\@setfontsize\LARGE{17.28}{22}}
\makeatother
\normalsize
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{subsubsection}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thetable}{S\arabic{table}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\theHsection}{SI.\arabic{section}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHequation}{SI.\arabic{equation}}
\renewcommand{\theHtable}{SI.\arabic{table}}
\renewcommand{\theHfigure}{SI.\arabic{figure}}

\begin{center}
{\LARGE Supporting Analyses for\\Closed-trajectory tests of electric-field dephasing across charge states in trapped-ion crystals\par}
\vskip 1.5em
{\large Rongzhen Dai\\[2pt]
\small Independent Researcher, Yangzhou, Jiangsu, China\\
\small \texttt{dairongzhen3@gmail.com}\quad ORCID: 0009-0005-7165-0080\par}
\end{center}
\vskip 1em

\section*{Guide to the supporting analyses}
These analyses connect the main article's charge-dependent response models to control conditions, measurable coherences and calibrated error budgets.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.52\linewidth}p{0.43\linewidth}@{}}
\toprule
Question or calculation & Supporting sections\\
\midrule
Control formulas, force budgets and stability & \ref{si:sv2:controls}, \ref{si:sv2:green}, \ref{si:sec:intro}; restricted single-mode radial analysis in \ref{si:app:radial}\\
Phase moments, two moduli and the quantum bath & \ref{si:sv2:moments}, \ref{si:sv2:bath}\\
Statistical certificates and independent actuator gains & \ref{si:sv2:statistics}, \ref{si:sec:independent-actuator-gains}\\
Density sources, positive-spectrum bounds and finite-source projections & \ref{si:sv2:density}, \ref{si:sec:finite-source-projections}\\
Single-mode control and readout comparisons & \ref{si:sec:matching}--\ref{si:app:matchingproofs}\\
Narrow-band spectral and platform diagnostics & \ref{si:sec:channels}--\ref{si:app:exponents}\\
Public heating-data calibration & \ref{si:app:public-heating-calibration}\\
Calculation files and reproduction entry points & \ref{si:sec:methods}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\section{Spatial controls and numerical checks}\label{si:sv2:controls}

The main article uses the fixed-site Hessian
$K_q=e\mathcal K_0\left(\begin{smallmatrix}3q+1&-2q\\-2q&q(q+3)\end{smallmatrix}\right)$
and target $\mathbf x_q=(qv_Lg,v_Sg)^T$. Matrix multiplication gives its two restoring forces directly:
\begin{equation}
 (K_q\mathbf x_q)_L=e\mathcal K_0q[(3q+1)v_L-2v_S]g,
 \qquad
 (K_q\mathbf x_q)_S=e\mathcal K_0q[-2qv_L+(q+3)v_S]g.
\end{equation}
At $(v_L,v_S)=(1,-1)$ the coefficients are $+3q(q+1)$ and $-3q(q+1)$. The factor includes both the local trap restoring force and the Coulomb coupling. For $q=1$, the relative coordinate has restoring coefficient $6e\mathcal K_0$. The same multiplication yields the two local targets $(1,0)$ and $(0,1)$ without a single-mode approximation.

The harmonic integrations use $m_L=m_S=40\,\mathrm{u}$ (unified atomic mass units), $s_0=10~\upmu$m, $T=10~\upmu$s and $\ell=20$~nm. They solve the two-coordinate forced initial-value problem from zero displacement and velocity, using the displayed forces and DOP853. The largest position discrepancy divided by $\ell$ across the twelve cases is $2.465\times10^{-14}$, the largest charge-normalized spatial-kernel discrepancy divided by $\ell$ is $1.608\times10^{-14}$, and the largest relative equation residual is $4.390\times10^{-16}$. The output includes every trace and every endpoint error. These checks concern the harmonic equations and their implementation, not experimental tracking precision.

An additional independent check applies the difference-sequence forces to both branches with the full classical Coulomb interaction, without retuning the design. For $q=1,2,3,4$, the maximum discrepancy of $(\Delta z_L/q,\Delta z_S)$ from $(g,-g)$, divided by $\ell$, is $3.79460\times10^{-6}$, $7.57259\times10^{-6}$, $1.25136\times10^{-5}$ and $1.87566\times10^{-5}$. Halving the maximum integration step and tightening the tolerances at $q=4$ changes the last value by $8.9\times10^{-16}$. These discrepancies are larger than for the common-field design and are reported separately. They are finite-amplitude mechanical sensitivity results, not a general instrument-error or quantum-bath certificate. The code and branch-level diagnostics are supplied in \path{ESM_6.zip}.

\begin{table}[htbp]
\centering\small
\caption{Additional local-target force peaks and analytic ceilings (aN). These eight cases are supplied in the reproducibility output; the difference-sequence cases are in the main article.}
\begin{tabular}{lcrrrr}
\toprule
Target & $q$ & Logic peak & Probe peak & Logic bound & Probe bound\\
\midrule
Logic local & 1 & 0.017670 & 0.009228 & 0.019243 & 0.009228\\
Logic local & 2 & 0.063025 & 0.036913 & 0.066172 & 0.036913\\
Logic local & 3 & 0.136065 & 0.083055 & 0.140785 & 0.083055\\
Logic local & 4 & 0.236789 & 0.147653 & 0.243083 & 0.147653\\
Probe local & 1 & 0.009228 & 0.017670 & 0.009228 & 0.019243\\
Probe local & 2 & 0.018457 & 0.045355 & 0.018457 & 0.046928\\
Probe local & 3 & 0.027685 & 0.082268 & 0.027685 & 0.083841\\
Probe local & 4 & 0.036913 & 0.128410 & 0.036913 & 0.129983\\
\bottomrule
\end{tabular}
\end{table}

The main force table is generated from named output fields. For a logic-only actuator, the applied probe-force column is identically zero, while the final column is a positive logic-force upper bound. \path{ESM_5.zip} and \path{ESM_6.zip} supply the numerical entries and their run records.

The effective transverse stability condition is unchanged by the sign of an axial branch force in this harmonic model. With net radial single-ion springs $K_{Lq}^{\perp},K_{Sq}^{\perp}$, the transverse Hessian is
\begin{equation}
 K_q^\perp=\operatorname{diag}(K_{Lq}^\perp,K_{Sq}^\perp)
 -\frac{k_eqe^2}{s_q^3}\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\end{equation}
The sufficient condition $\min_iK_{iq}^\perp>2k_eqe^2/s_q^3$ is met by the stated fixed-site choice $K_{iq}^{\perp}=16e\mathcal K_0$ for $q=1,2,3,4$. Its minimum transverse frequency is $0.839$~MHz. This is an effective confinement condition; an electrode implementation must supply its measured stability and force-bandwidth certificates.

\section{Spatial covariance: identifiable projections}\label{si:sv2:covariance}

For the random vector $\mathbf Y=(Y_L,Y_S)^T$, every spatial target $\mathbf v$ has variance $V_{\mathbf v}=\mathbf v^T\Sigma_g\mathbf v$. Evaluating this quadratic form on $(1,1)$ and $(1,-1)$ yields the sum and difference identities in the main article. Their coefficient rows on the three independent matrix entries are $(1,1,2)$ and $(1,1,-2)$; their rank is two. The local target $(1,0)$ adds an independent row. Thus at least one local measurement in addition to the two sign choices identifies the full real $2\times2$ covariance matrix; measuring both local targets gives an overdetermined consistency check.

For a real stationary vector field, $S_{LS}(-\omega)=S_{LS}(\omega)^*$ and $|G(-\omega)|^2=|G(\omega)|^2$. Their integral removes the odd imaginary part. It therefore determines only the real cross-spectrum weighted by the chosen filter. Varying the pulse duration or relative delay supplies additional projections. Correlation spectroscopy with independently varied filters has established precedents~\cite{si:Szankowski2016}; no unrestricted inversion of a function follows from a finite set of such integrals.

The two spatial models $R_1(s)=\exp(-|s|/20~\upmu\mathrm m)$ and $R_2(s)=\exp[-(s/\sqrt{200}~\upmu\mathrm m)^2]$ are positive covariance functions. Their Fourier transforms are nonnegative Lorentzian and Gaussian densities, respectively. At $s=0$ and $s=10~\upmu$m they coincide. Multiplying either by the same positive temporal covariance gives two admissible stationary Gaussian fields with the same two-site covariance and hence the same complete Gaussian phase records at that separation. The ambiguity concerns a spatial function; it persists even if all phase moments at that pair of sites are known exactly.

\section{Finite moment constraints and analytic model domains}\label{si:sv2:moments}

For $U=e^{-iX}$, the Gram matrix of $1,U,U^2$ is
\begin{equation}
 T_2=\begin{pmatrix}1&z_1&z_2\\z_1^*&1&z_1\\z_2^*&z_1^*&1\end{pmatrix}.
\end{equation}
Its determinant can be written
\begin{equation}
 \det T_2=(1-|z_1|^2)^2-|z_2-z_1^2|^2.
\end{equation}
For physically allowed individual coherences $|z_1|,|z_2|\le1$, positivity is equivalent to the moment inequality used in the main text. Each individual qubit dephasing channel only requires $|z_q|\le1$; it does not by itself require that the different charge settings be moments of one common random variable.

\paragraph{Sufficiency with only two moduli specified.}
Let $r_1,r_2\in[0,1]$ satisfy $2r_1^2\le1+r_2$ and set $s=(1+r_2)/2$. For $r_1<1$, define
\begin{equation}
 \begin{aligned}
 t&=\frac{s-r_1^2}{1-r_1^2}\in[0,1],\qquad\theta=\arccos r_1,\\
 \mu&=\frac{1-t}{2}(\delta_\theta+\delta_{-\theta})
       +\frac{t(1+r_1)}2\delta_0+\frac{t(1-r_1)}2\delta_\pi.
 \end{aligned}
 \label{si:sv2:modulus-construction}
\end{equation}
All weights are nonnegative and sum to one. Direct integration gives $z_1=(1-t)r_1+tr_1=r_1$ and $z_2=(1-t)(2r_1^2-1)+t=2s-1=r_2$. For $r_1=1$ the inequality requires $r_2=1$, supplied by $\mu=\delta_0$. This covers zero moduli, $r_2=1$ and the equality boundary. It establishes existence after freeing the phases of the observations. The actual complex pair is tested separately by the moment disk.

For the real centred Gaussian positional candidate and the printed bath benchmark, $0\le z_2\le z_1^2$, giving $W=F$. A centred phase law need not satisfy that sign condition: equal weights at $X=\pm\pi/2$ give $z_1=0,z_2=-1$, hence $F=0$ but $W=-2$. The complex test retains the measured relative phase.

For the explicit centred candidate $z_q=\exp(-aq^2-\gamma q^4)$ with $a,\gamma\ge0$, $z_1^2\ge z_2$ and the witness reduces to
$F=2e^{-2a-2\gamma}-e^{-4a-16\gamma}-1$.
The derivative has at most one zero on $\gamma\ge0$, at $(\ln4-2a)/14$. If this point is nonnegative, substitution gives $F_{\max}=(7/4)\exp[-(12a+\ln4)/7]-1$. If it is negative, $F$ decreases from its nonpositive value at zero. Solving $F_{\max}>0$ yields $a<(7\ln7-8\ln4)/12=0.2109180129\ldots$. For $a=0$, $F(0)=0$ and the derivative is positive at zero. For $0<a<a_c$, $F(0)<0$, the maximum is positive and $F\to-1$; there are exactly two positive roots. This establishes the bounded violation interval and all boundary cases.

An often-used phenomenological family is $z_q=\exp[-\sigma^2q^\alpha/2]$ with $\sigma^2\ge0$. Let $A=e^{-\sigma^2}$ and $r=2^{\alpha-1}$. If $\alpha>1$, then
\begin{equation}
 F=2A-1-A^r.
\end{equation}
For $1<\alpha\le2$, $1<r\le2$ and $A^r\ge A^2$, so $F\le-(1-A)^2\le0$. For $\alpha\le1$, $A^r\ge A$ and $F=A^r-1\le0$. If $\alpha>2$, the weak-noise expansion is $F=(2^{\alpha-1}-2)\sigma^2+O(\sigma^4)$, positive for sufficiently small nonzero noise. At $\sigma^2\ge\ln2$, however, $2A-1\le0$ and no $\alpha>1$ gives a positive witness. This family does not justify the statement that a large exponent always gives a detectable violation. Its physical coupling and cross-charge field law must still be specified.

For a common classical Gaussian plus two-point field, $z_q=e^{-aq^2}\cos(b_0q)$ is automatically a positive-definite moment sequence. Its visibility exponent nevertheless contains $b_0^4q^4/12$ near the origin. Higher-order visibility terms and violation of the whole common-phase class are therefore different tests. The two divided differences in $q^2$ given in the main text remove $b+aq^2$ exactly; they do not remove an arbitrary classical non-Gaussian contribution.

\section{Explicit quantum bath and its error budget}\label{si:sv2:bath}

Put $a=I_f\sqrt{\omega_B^2+q^2G^2}/2$ and $\mathbf n_\pm=(\omega_B,0,\pm qG)/\sqrt{\omega_B^2+q^2G^2}$. The prescribed branch unitaries are
$U_\pm=\cos a\,I-i\sin a\,\mathbf n_\pm\cdot\boldsymbol\sigma$.
The Pauli identity gives
\begin{equation}
 \tfrac12\operatorname{Tr}(U_-^\dagger U_+)
 =\cos^2a+(\mathbf n_-\cdot\mathbf n_+)\sin^2a
 =1-\frac{2q^2G^2}{\omega_B^2+q^2G^2}\sin^2a.
\end{equation}
The total unitary is $U=|+\rangle\langle+|\otimes U_++|-\rangle\langle-|\otimes U_-$. For the initial product state $\rho_{\rm logic}\otimes I/2$, a Kraus set is $K_{jk}=2^{-1/2}\langle j|U|k\rangle$, so $\sum_{jk}K_{jk}^\dagger K_{jk}=I$. This proves complete positivity and trace preservation without treating the bath as a classical phase variable.

At $\omega_BI_f=2\pi$ and $GI_f=\pi$, the independent matrix-exponentiation calculation agrees with the analytic coherences to $5.6\times10^{-16}$ or better. The Kraus completeness discrepancy is below $1.3\times10^{-15}$; the normalized Choi eigenvalues are $(0,0,(1-z_q)/2,(1+z_q)/2)$ up to roundoff. The $3\times3$ common-phase Toeplitz eigenvalues are approximately $(-0.304953,0.929108,2.375845)$. Positivity of each physical channel is compatible with failure of the shared classical-phase moment condition.

An independent Gaussian phase background multiplies the coherence by $e^{-aq^2}$. For this example the witness is
$F(a)=2z_1^2e^{-2a}-z_2e^{-4a}-1$, since $z_1^2>z_2>0$. It remains positive on the interval stated by this expression; the main text reports selected values. The benchmark evolves the specified guided-path bath Hamiltonian.

For the Hamiltonian uncertainty bound, write $V=U_-^\dagger U_+$ and use
$|\operatorname{Tr}(\rho_B\delta V)|\le\|\delta V\|$
and $\|\delta V\|\le\|\delta U_-\|+\|\delta U_+\|$.
Duhamel's integral formula for each unitary then gives the main-text two-branch norm budget. If a common term $\hbar f(t)b\sigma_z/2$ is added to both branch Hamiltonians, their difference remains unchanged while their noncommuting dynamics changes. For $q=1$ and the same parameters as above, the coherences are $0.9474737756$, $0.9390060219$ and $0.2662553420$ at $b=0,0.1G,G$. \path{ESM_6.zip} supplies this counterexample in \path{audit_v2/check_common_detuning.py} and its output file \path{audit_v2/qubit_common_detuning_counterexample.json}. A relative-path certificate alone is consequently insufficient for the quantum-bath example; the common-path and bath-drive calibration are part of its full conditional-Hamiltonian budget.

\section{Statistical and design-certificate details}\label{si:sv2:statistics}

For each of the eight Bernoulli settings at one preselected duration and one spatial protocol, Hoeffding's inequality bounds a sample-mean error by $t=\sqrt{\ln(16/\alpha)/(2N)}$ with simultaneous probability at least $1-\alpha$ after a union bound~\cite{si:Hoeffding1963}. For signed gain $B=1/2$, each reconstructed quadrature is a difference of two probabilities and has error at most $2t$. The complex radius is therefore $2\sqrt2t=2\sqrt{\ln(16/\alpha)/N}$. This statement assumes independent trials and a specified stable probability within each setting. Instrument calibration has its own simultaneous validity condition; if its bounds are probabilistic, their allocated failure probability is added to the declared coverage budget.

Let $a_j$ be the candidate-to-data radius and $n_j$ the data-to-null radius. The witness first satisfies
\begin{equation}
 F(\widehat z)\ge F(z^{\rm alt})-a_2-4|z_1^{\rm alt}|a_1-2a_1^2.
\end{equation}
Subtracting $n_2+4|\widehat z_1|n_1+2n_1^2$ and applying $|\widehat z_1|\le|z_1^{\rm alt}|+a_1$ yields
\begin{equation}
 F(z^{\rm alt})-(a_2+n_2)-4|z_1^{\rm alt}|(a_1+n_1)-2(a_1+n_1)^2.
\end{equation}
The cross term $4a_1n_1$ is retained. The same addition of radii enters the modulus forecast in the main article. It certifies separation of the candidate's possible data from the declared null test; it does not assign a detection probability without the stated candidate coverage event.

For comparison, the archived unmodulated duration scan uses $\ell=20$~nm, $s_0=10~\upmu$m, $\rho=e^{-1/2}$ and a one-sided ordinary white spectrum $S_{E,1}=1.920522995\times10^{-11}$~V$^2$\,m$^{-2}$\,Hz$^{-1}$. The archived program uses the white covariance coefficient $S_{E,1}/2$ in time. The maximum candidate RMS divided by $q$ over $q=1,2$, $2\le T/(\upmu{\rm s})\le200$ and $0\le\gamma\le1$ is $3.04717$, below the historical ceiling of $3.2$. The main article gives the separate $1$~MHz forecast with a spatial error allowance.

\begin{table}[htbp]
\centering\small
\caption{Archived unmodulated example. The one-sided extra-field spectra are in $10^{-12}$~V$^2$\,m$^{-2}$\,Hz$^{-1}$. A dash means that the two-sided witness certificate has no positive interval. All listed designs satisfy the declared $q=1,2$ force ceiling. Spectral endpoints are twice the white covariance coefficients used in the original calculation.}
\begin{tabular}{lcrrrr}
\toprule
Protocol & $T$ ($\upmu$s) & $\gamma_-$ & $\gamma_+$ & $S_{\eta,1}^{\min}$ & $S_{\eta,1}^{\max}$\\
\midrule
Sum & 5 & 0.01136 & 0.28194 & 43.62552 & 1082.94298\\
Sum & 10 & 0.01259 & 0.26475 & 24.17334 & 508.45082\\
Sum & 20 & 0.01638 & 0.22937 & 15.72540 & 220.25784\\
Sum & 40 & 0.03511 & 0.14896 & 16.85946 & 71.52150\\
Sum & 80 & -- & -- & -- & --\\
Sum & 120 & -- & -- & -- & --\\
Difference & 5 & 0.01066 & 0.29477 & 40.92796 & 1132.22098\\
Difference & 10 & 0.01086 & 0.29062 & 20.86428 & 558.14288\\
Difference & 20 & 0.01134 & 0.28229 & 10.88594 & 271.06888\\
Difference & 40 & 0.01253 & 0.26545 & 6.01578 & 127.45078\\
Difference & 80 & 0.01618 & 0.23084 & 3.88402 & 55.41778\\
Difference & 120 & 0.02239 & 0.19414 & 3.58356 & 31.07142\\
\bottomrule
\end{tabular}
\end{table}

Each table entry is a separate preselected unmodulated design. The one-percent statistical allocation does not assert simultaneous coverage over all listed times or over an adaptively selected duration. Nor does it extend the RMS ceiling to the four-charge logarithmic diagnostic. For example, at $T=10~\upmu$s in the difference sequence and $\gamma=0.1$, $|z_4|=\exp[-16a_--256\gamma]\simeq6.72\times10^{-12}$. The two-charge bounded witness is well separated from zero there, while a four-charge logarithmic fit needs a separately achievable resolution and background model.

\section{Exact density weights and source certificates}\label{si:sv2:density}

For a Hermitian diagonal Lindblad operator with branch eigenvalues $a_+,a_-$, its off-diagonal element decays at rate $(a_+-a_-)^2/2$. Applying this identity to the paired real and imaginary parts of $n_{\mathbf k,q}$ gives $|\Delta n|^2/2$ and fixes the normalization of the main-text positive weight. For the symmetric harmonic branches at fixed sites,
\begin{equation}
 \Delta n_{\mathbf k,q}(t)
 =2i\left[e^{-ik_zs_0/2}\sin(k_zqg/2)
       \;\mathord{\pm}\;q e^{ik_zs_0/2}\sin(k_zg/2)\right].
 \label{si:sv2:exact-form-factor}
\end{equation}
This expression includes all finite-displacement spatial powers. Its leading term is
$iqk_zg(e^{-ik_zs_0/2}\pm e^{ik_zs_0/2})$, which yields $q^2I_gk_z^2[1\pm\cos(k_zs_0)]$ after integration and division by two. The bound $|\sin x|\le|x|$ dominates the amplitude-rescaled integrand by a constant times $k_z^2$ for each fixed finite charge set. Finite second spatial moment therefore suffices for the integrated leading limit; a numerical Taylor remainder requires further control of the spatial tails.

If $d\Lambda\ge\zeta d\Lambda_V$, integration against this exact nonnegative weight gives the source bound immediately. This relation needs a specified physical implementation and common units for both measures. It is not implied by charge conservation or complete positivity. A source can have noise above its lower floor, and ordinary backgrounds can overlap its measured phase channel. The result becomes an experimental source-strength bound only after those assumptions and the actual carrier-to-position map are certified.

For stationary Gaussian ordinary backgrounds, the spectral covering certificate follows from
\begin{equation}
 \operatorname{tr}\{[\textstyle\sum_j a_jC_j-W]S_{\rm bg}\}\ge0.
\end{equation}
This inequality uses two positive semidefinite matrices and remains valid when they do not commute, because $\operatorname{tr}(AB)=\operatorname{tr}(A^{1/2}BA^{1/2})\ge0$. Integrating proves the upper bound. If a spectral direction is invisible to every calibration probe but has a positive target weight, adding an arbitrary positive rank-one measure in that direction proves the absence of a finite bound. This argument is about spectral coverage; the Gaussian condition is what makes the quadratic target functional equal to a visibility exponent.

\section{Force-to-phase transfer}\label{si:sv2:green}

For zero initial tracking error, define $W_q=(M_q^{-1/2}K_qM_q^{-1/2})^{1/2}$. A deterministic force mismatch gives
\begin{equation}
 \delta\mathbf x_q(t)=\int_0^t M_q^{-1/2}W_q^{-1}
 \sin[W_q(t-s)]M_q^{-1/2}\delta\mathbf F_q(s)\,ds.
\end{equation}
The operator norm of its Green kernel is at most $1/(m_{\min,q}\omega_{\min,q})$. Young's inequality and $\delta\mathbf k_q=\operatorname{diag}(1,q)\delta\mathbf x_q$ give
\begin{equation}
 \|\delta\mathbf k_q\|_{L^2}\le
 \frac{\max(1,q)T}{m_{\min,q}\omega_{\min,q}}
 \|\delta\mathbf F_q\|_{L^2}.
\end{equation}
If the non-centred field second-moment operator is bounded by $\kappa I$, multiplication by $e\sqrt\kappa/\hbar$ gives a sufficient classical phase-RMS radius. More precise measured tracking errors can be inserted directly into the quadratic covariance form. This deterministic-kernel result does not replace the quantum conditional-Hamiltonian budget.

\begin{figure}[p]
\centering\includegraphics[width=.92\linewidth]{control_design.pdf}
\caption{Control trajectories from \texttt{ESM\_5.zip}. Top: charge-normalized logic and probe sensitivities for the common-field one-actuator construction, together with their matched sum. Middle: logic-only force. Bottom: fixed-site sum-sequence forces. Solid curves denote logic quantities and dashed curves probe quantities; forces are branch differences.}
\end{figure}

\section{Scope of the supporting calculations}\label{si:sec:intro}

The main article proves the complete two-mode actuation obstruction, constructs the closed single-actuator common-field sequence and the two-actuator arbitrary-field sequence, and connects their errors to calibrated records. This companion presents the single-mode results and the charge-contrast, spectral, coupled-mode, stability and public-data analyses under their stated calculation settings.

The single-mode results below require a scalar trajectory on one specified mode. Their common-field formulas are targets within that restricted model. The main article provides a distinct reachable trajectory that uses both coordinates and finite forces throughout preparation, sensing and recombination. Equal natural frequencies are required for proportional free evolution on an unforced interval; they are not a universal requirement for the continuously driven construction in the main article. The spectral comparisons below retain their narrow-band or explicit trajectory assumptions.

The physical control model specifies a conditional force difference, with branches driven by plus and minus one half of that difference. The two-actuator construction requires both local forces to be conditioned on the same coherent branch label. Effective radial springs and ideal force waveforms specify a theoretical instrument; numerical integration is a check of this declared model. The main article's finite-amplitude sensitivity calculation uses the full classical Coulomb force and does not propagate non-Gaussian quantum motional states.

\subsection{Reproduction of the control calculations}

\path{ESM_5.zip} contains \path{verify_control_designs.py}, the declared parameters, the 4001-point target trajectories and force traces, the numeric summary and a run manifest. The program uses analytic derivatives of $g(t)=\ell\sin^6(\pi t/T)$ and separately integrates the harmonic equations using DOP853. It checks the force equations, full time-dependent matching, endpoint closure, force bounds, axial and declared transverse stability, and the differential-field identity. The exact no-go result is proved analytically; sampling values of its coefficient identity is an implementation check, not its proof.

The separate \path{control_nonlinear_check.py} applies the prescribed logic force to two branches with the exact Coulomb force. The dimensionless units are $\tau=\Omega t$ and $l_0=[k_ee^2/(m\Omega^2)]^{1/3}$. The run sets $T\Omega=20\pi$, evaluates $q=1,2,3,4$, and retains the harmonic-design force without fitting it to the nonlinear result. For the physical example $m=40\,\mathrm u$, $\Omega=2\pi\times1$~MHz and $\ell=20$~nm, $l_0=4.447655313~\upmu$m and $\ell/l_0=0.0044967513424$. The dimensionless common-kernel error is the maximum difference between $\Delta z_L+q\Delta z_S$ and its harmonic target, divided by $q\ell$.

\begin{table}[htbp]
\centering
\caption{Full-Coulomb common-kernel discrepancies in the physical 20~nm example. These are numerical trajectory discrepancies, not experimental uncertainty estimates.}
\begin{tabular}{cr}
\toprule
$q$ & Maximum common-kernel discrepancy divided by $q\ell$\\
\midrule
1 & $1.06\times10^{-15}$\\
2 & $2.97434\times10^{-8}$\\
3 & $1.39813\times10^{-7}$\\
4 & $3.47695\times10^{-7}$\\
\bottomrule
\end{tabular}
\end{table}

At $q=4$ the final relative-position and relative-velocity residuals, normalized by $\ell$ and $\Omega\ell$, are $2.10418\times10^{-7}$ and $1.83448\times10^{-7}$, respectively. On the $+F_{Lq}/2$ branch, the maximum relative change of the inter-ion distance is $7.30689\times10^{-4}$. The equality of masses and charges at $q=1$ decouples the common coordinate from the internal Coulomb force. Consequently its common-kernel discrepancy is at numerical precision even though the individual internal trajectories need not coincide with their harmonic targets. The physical case is reproduced by \path{control_nonlinear_physical_case.py} in the same directory as \path{control_nonlinear_check.py}.

An additional amplitude scan at $q=4$ gives common-kernel discrepancies $1.71956\times10^{-8}$, $1.71949\times10^{-6}$ and $4.29816126260\times10^{-5}$ for $\ell/l_0=0.001,0.01,0.05$. Reducing the maximum integration step by two and tightening the tolerances by a factor of 100 in the largest case gives $4.29816126064\times10^{-5}$. The amplitude trend and refined calculation quantify this particular small-displacement approximation; they do not turn the harmonic proposition into a general nonlinear theorem.

\section{Methods and calculation files}\label{si:sec:methods}

The six ESM files listed below are publicly archived in Zenodo version~5, \url{https://doi.org/10.5281/zenodo.24199255}. The supplementary archive \path{Reproduction_1MHz.zip}, archived in Zenodo version~6 at \url{https://doi.org/10.5281/zenodo.24200923}, supplies the code, heating-scan extract and numerical results for the $1$~MHz predictions in the main article.

\path{ESM_1.zip} provides the theoretical analysis scripts, figure script, run manifest and number-to-script table. The text below identifies the script and, where needed, the block that produces each diagnostic. \path{ESM_2.zip} provides the public heating-data reanalysis and outputs, and \path{ESM_3.pdf} documents its source, selection and limitations. The same documentation is included in \path{ESM_2.zip} as \path{Supplement_public_heating.txt}. \path{ESM_4.zip} provides the conditional gradient example with its stated spatial-noise assumption. \path{ESM_5.zip} supplies the single-force and sum-sequence control calculations and run records. \path{ESM_6.zip} supplies the difference and local targets, response models and detection forecast.

The public-data illustration uses measurements at a fixed charge, rather than a charge-state decoherence scan. Its published inputs and the distinction between deposited uncertainties and their description in the publication are stated in Section~\ref{si:app:public-heating-calibration}. The main article gives the data, code, authorship and AI-use declarations.
\section{The single-mode matching special case}\label{si:sec:matching}

We establish when scalar control of one crystal mode can make a charge scan sample one common random phase, and give the required trajectory and logic-ion kick when the field is uniform. The condition concerns the motion during the entire sequence: preparation, free evolution and closure all contribute to the phase. Normal-mode force projection supplies the starting point~\cite{si:Kalincev2021}; the comparison below applies that projection to the complete phase response.

Let the logic and scanned ions have charges $e$ and $qe$, where $e>0$ is the elementary charge and $q>0$ ranges over a finite set of scanned charge numbers. Physical charge numbers are positive integers; the mode formula below also has a continuous extension to positive real $q$. We use $q=1$ as the reference for the constructive targets. Let $m>0$ be the common ion mass in the equal-mass approximation. Ionisation does not leave the exact masses equal; using distinct physical masses requires a mass-weighted mode calculation.

For each charge state choose one stable mode with real, signed, Euclidean unit vector
$\mathbf u(q)=(u_L(q),u_S(q))^T$. In the small-amplitude local-field approximation, write the two branch separations as
\begin{equation}
 \Delta x_L(t)=u_L(q)a_q(t),\qquad
 \Delta x_S(t)=u_S(q)a_q(t),\qquad 0\le t\le T .
 \label{si:match:coordinates}
\end{equation}
Here $a_q$ is a real physical mode displacement in metres, and the same $T>0$ includes the full sequence for every $q$. Reversing the overall sign of $\mathbf u$ and $a_q$ together changes no trajectory. Taking absolute values of individual components would change the coupling.

Let $\mathbf E^{(q)}=(E_L^{(q)},E_S^{(q)})^T$ denote the axial electric fields sampled at the two equilibrium positions, in V\,m$^{-1}$. These are real classical processes in a declared stochastic-phase description; applying that description to an effective quantum environment requires its own justification. To compare kernels, assume first that these two-channel processes have the same joint time-dependent law across $q$, so that each can be represented by a process $\mathbf E$ with that common law. Different runs need not share the same realised noise. Positions and trap settings can change with charge, so this equality of laws needs independent support. With $\hbar$ the reduced Planck constant, the phase from the local charge-linear interaction~\cite{si:Martinetz2022} is
\begin{equation}
 \varphi_q=-\frac e\hbar\int_0^T\mathbf k_q(t)^T\mathbf E(t)\,dt,
 \qquad
 \mathbf k_q(t)=a_q(t)\mathbf v_q,\qquad
 \mathbf v_q=\begin{pmatrix}u_L(q)\\q u_S(q)\end{pmatrix}.
 \label{si:match:phase}
\end{equation}
The vector kernel $\mathbf k_q$, with units of length, specifies how both positions weight the field throughout the sequence. The phase is dimensionless.

\paragraph{Complete two-channel matching.}
Suppose, temporarily, that any square-integrable scalar waveform $a_q$ is allowed. There is a nonzero common kernel $\mathbf k_*$ such that the phase functional is $q$ times the same functional for every two-channel field if and only if all $\mathbf v_q$ are collinear. Explicitly, the condition is
\begin{equation}
 a_q(t)\mathbf v_q=q\mathbf k_*(t)
 \quad\hbox{for almost every }t,\quad\hbox{for every }q,
 \qquad \mathbf k_*\ne0\ \hbox{on a set of positive measure}.
 \label{si:match:criterion}
\end{equation}
When $\mathbf v_q=b_q\mathbf v_*$ with $b_q\ne0$, one construction is
$a_q=q a_*/b_q$ and $\mathbf k_*=a_*\mathbf v_*$.
Thus arbitrary scalar pulse shaping cannot rotate the spatial coupling direction. In an actual apparatus this construction is sufficient only if all the required complete waveforms belong to its reachable control set. The proof is given in Section~\ref{si:app:matchingproofs}.

This is an equality of functionals for arbitrary two-channel inputs. Different kernels can nevertheless give the same marginal phase law under a particular noise law, for example after variance matching for a particular Gaussian field. For a known field, a kernel difference with zero integrated action almost surely is another exception. A known field of the form $E_i^{(q)}(t)=b_i(q)\xi(t)$ has only one random spatial direction and needs only its scalar projection matched, provided that projection is nonzero. This includes spatially nonuniform rank-one fields. A spectral matrix of rank one at a single frequency does not establish this representation over the full trajectory. Zero trajectories, zero fields and zero phase targets give trivial matches without a nonzero signal.

\paragraph{The specified low axial mode.}
The static two-particle axial model and its general charge- and mass-dependent normal modes are established~\cite{si:Penny2023}. We use its equal-mass, positive-charge specialisation to address the matching task. Consider the untilted two-ion model with static axial potential energy
\begin{equation}
 U_q=\frac{e\mathcal K}{2}(z_L^2+qz_S^2)
      +\frac{k_e q e^2}{|z_S-z_L|},
 \qquad \mathcal K>0,\qquad k_e=(4\pi\epsilon_0)^{-1}.
 \label{si:match:potential}
\end{equation}
Here $z_i$ are axial coordinates, $\mathcal K$ is the electric-potential curvature in V\,m$^{-2}$ and $\epsilon_0$ is the vacuum permittivity. At equilibrium the Hessian divided by $e\mathcal K$ is
\begin{equation}
 H_q=\begin{pmatrix}1+c_q&-c_q\\-c_q&q+c_q\end{pmatrix},
 \qquad c_q=\frac{2q}{q+1}.
 \label{si:match:hessian}
\end{equation}
Take its low-mode vector with $u_L,u_S>0$. The following charge-weighted direction is an elementary specialisation of that normal-mode solution:
\begin{align}
 t(q)&=\frac{u_L(q)}{q u_S(q)}
 =\frac{q^2-1+\sqrt{q^4+14q^2+1}}{4q^2}>\frac12,
 \label{si:match:direction}\\
 t'(q)&=-\frac{2q\,t(q)[2t(q)-1]}{q^2[4t(q)-1]+1}<0.
 \label{si:match:monotone}
\end{align}
Consequently any two distinct positive $q$ give noncollinear $\mathbf v_q$, and this single mode cannot satisfy the nonzero two-channel condition~\eqref{si:match:criterion}, even with arbitrary scalar waveforms. Retuning $\mathcal K$ multiplies the dynamical matrix by a positive scalar and leaves this conclusion unchanged. The result assumes stable operation of the full crystal; axial positivity alone does not establish transverse stability. It does not cover unequal masses, tilted three-dimensional modes, additional axial potentials or independently driven multiple modes. At $q=0$ the scanned coordinate loses confinement in this model, and $q<0$ is outside its same-sign charge assumptions.

\paragraph{An independently established uniform field.}
If the field is the same process at both positions, throughout the relevant time and frequency range and across charge states, set
\begin{equation}
 \kappa_q=u_L(q)+q u_S(q),\qquad
 C_q=\frac{q\kappa_1}{\kappa_q},\qquad
 a_q(t)=C_q a_1(t).
 \label{si:match:commonmode}
\end{equation}
For the low mode $\kappa_q>0$. This complete proportional trajectory gives
\begin{equation}
 \varphi_q=qX_T,\qquad
 X_T=-\frac e\hbar\int_0^T\kappa_1a_1(t)E(t)\,dt .
 \label{si:match:commonphase}
\end{equation}
For an independently justified rank-one field $E_i^{(q)}=b_i(q)\xi$ with the same scalar-process law across $q$, the vector-law assumption can be relaxed: the construction uses
$u_L(q)b_L(q)+q u_S(q)b_S(q)$ in place of $\kappa_q$.
The weights must describe the full relevant process; a zero projection cannot be divided out.

For a nonzero undriven free segment, proportional trajectories require equal mode frequencies $\omega_q=\omega_1=\omega$. At fixed $m$ and $\omega$, the coherent-state separation $\Delta\alpha_q$ is complex: its free displacement is
$a_q(t)=\sqrt{2\hbar/(m\omega)}\,\operatorname{Re}(\Delta\alpha_q e^{-i\omega t})$
relative to a common time and phase origin. Hence the target is
$\Delta\alpha_q=C_q\Delta\alpha_1$, including phase. Matching peak separation or the final state alone is insufficient.

Let $\Delta p_L(q)$ be a branch-difference momentum kick applied to the logic ion. Its projection gives
$\Delta\dot a_q=u_L(q)\Delta p_L(q)/m$~\cite{si:Kalincev2021}.
For nonzero reference kick the target ratio is therefore
\begin{equation}
 \frac{\Delta p_L(q)}{\Delta p_L(1)}
 =C_q\frac{u_L(1)}{u_L(q)}
 =\frac{q\kappa_1u_L(1)}{\kappa_qu_L(q)} .
 \label{si:match:kick}
\end{equation}
A calibration by logic-ion spatial separation instead needs
$\Delta x_L(q)/\Delta x_L(1)=C_qu_L(q)/u_L(1)$ at corresponding nonzero separations. These are different control conventions. A logic-ion kick generally excites the other mode as well. Mode selectivity or a separate closure and phase-error bound for that mode is required. Initial coordinates, velocities and finite preparation and closure pulses must all produce~\eqref{si:match:commonmode}; equal free frequencies and the projected kick ratio alone do not prove reachability.

\paragraph{The remaining differential-field error.}
Assume the same joint law across $q$ can still be assigned to
$E_c=(E_L+E_S)/2$ and $E_d=(E_L-E_S)/2$.
Define $d_q=u_L(q)-qu_S(q)$. Apply~\eqref{si:match:commonmode} and use the $q=1$ low mode, for which $d_1=0$. With $X_T$ in~\eqref{si:match:commonphase} formed from $E_c$, the exact residual in this model is
\begin{equation}
 \varphi_q=qX_T+\varepsilon_q,\qquad
 \varepsilon_q=-\frac e\hbar q\kappa_1
   \int_0^T a_1(t)\frac{d_q}{\kappa_q}E_d(t)\,dt,
 \qquad \frac{d_q}{\kappa_q}=\frac{t(q)-1}{t(q)+1}.
 \label{si:match:differential}
\end{equation}
For $q>1$ this coefficient is nonzero. Uniform-field amplitude matching therefore leaves a differential-field response unless its integrated action vanishes. Define the electric phase response
$z_q=\mathbb E e^{-i\varphi_q}$ and its matched target
$z_q^*=\mathbb E e^{-iqX_T}$. Whenever the second moment exists,
\begin{equation}
 |z_q-z_q^*|
 \le \mathbb E|\varepsilon_q|
 \le \sqrt{\mathbb E\varepsilon_q^2}.
 \label{si:match:phasebound}
\end{equation}
The same bound applies to either real component, without independence or a zero-mean error assumption. Trajectory, closure and cross-charge field-law errors require their own contributions to the absolute phase-error budget. The required inputs are complete signed trajectories, mode vectors and their errors, the reachable pulse set, closure evidence, and bounds on the spatial two-time field correlations over the actual filters. The formulas convert calibrated trajectories, mode vectors and filtered spatial correlations into absolute response-error budgets.

\section{Calibrated readout and comparison of field models}\label{si:sec:readout}

A control setting $c$ specifies a prepared positive charge, the measured mode, the complete preparation, holding and recombination sequence, its phase-sensitive time window and the electrode working point. The allowed settings must lie in the declared control range. Write $z(c)=\mathbb E e^{-i\varphi_c}$ for its complex electric response, with the phase and complete kernels specified in Sec.~\ref{si:sec:matching}. The following measurement map is an additional calibrated input, not a consequence of trajectory matching.

Let $\theta$ be a calibrated analysis phase in the allowed set $\Theta_c$. Let $A_c$ be the readout offset, $B_c\ne0$ its signed gain, and $f_c$ the state-specific complex background response. Where independent calibration supports factorization, the bright-outcome probability is
\begin{equation}
 p(c,\theta)=A_c+B_c\operatorname{Re}[e^{i\theta}y(c)],
 \qquad y(c)=f_c z(c).
 \label{si:eq:operational-readout}
\end{equation}
For common $A_c,B_c$ over four phases, opposite-phase differences give
\begin{equation}
 \operatorname{Re}y=\frac{p(c,0)-p(c,\pi)}{2B_c},\qquad
 \operatorname{Im}y=\frac{p(c,3\pi/2)-p(c,\pi/2)}{2B_c}.
 \label{si:eq:operational-quadratures}
\end{equation}
The phase zero, signed gain, raw outcomes and joint uncertainty are retained. A positive fringe magnitude does not supply these components. Each charge state, mode and sequence has its own background calibration, obtained independently of the tested charge law. Division by $f_c$ requires supported factorization and a nonzero lower bound on $|f_c|$. Otherwise we retain the full calibrated probability model, with any correlated remainder bounded. Electric heating remains part of the signal.

\subsection{A model difference at the actual readout}

Let $H_0,H_1$ be two specified effective field models, with predicted responses $z_0(c),z_1(c)$ for the same control and the same independently constrained instrument calibration. Define $\Delta z=z_1-z_0$. Equation~\eqref{si:eq:operational-readout} gives
\begin{equation}
 \Delta p(c,\theta)=B_c\operatorname{Re}
 [e^{i\theta}f_c\Delta z(c)].
 \label{si:eq:operational-gap}
\end{equation}
If every analysis phase is allowed, the maximum absolute gap is $|B_cf_c\Delta z|$. For only two orthogonal axes it is
$|B_c|\max\{|\operatorname{Re}(f_c\Delta z)|,
|\operatorname{Im}(f_c\Delta z)|\}$.
An unavailable phase optimization is not assumed.

Let $\bar p_j$ be a nominal probability under $H_j$, and let $\eta_j\ge0$ bound its total probability error from trajectory mismatch, background transfer and calibration. Their shared uncertainties are retained. Define $(x)_+=\max(x,0)$. At the stated joint coverage of these bounds,
\begin{equation}
 |p_1-p_0|\ge g:=
 (|\bar p_1-\bar p_0|-\eta_1-\eta_0)_+ .
 \label{si:eq:operational-certified-gap}
\end{equation}
For example, if $b_c\ge |B_c|$ and $h_c\ge |f_c|$ are valid gain and background bounds, and $s_j^2\ge\mathbb E_j\epsilon_c^2$ bounds a real trajectory-phase error under $H_j$, a sufficient error radius is $b_ch_cs_j+\eta_{{\rm other},j}$. Here $\eta_{{\rm other},j}$ bounds the remaining probability error from calibration and background transfer, without counting the same contribution twice. All bounds refer to their stated joint coverage; independence of the phase error from the desired phase is not required. A zero lower bound does not establish equality of the models.

\subsection{When the residual matters at finite precision}\label{si:sec:practical-residual}

For a real random variable $Z$, write $\|Z\|_2=(\mathbb E Z^2)^{1/2}$ for its non-centred root-mean-square size, not its standard deviation. Under the common two-channel law and complete reference trajectory of Sec.~\ref{si:sec:matching}, set
\begin{equation}
 J_c=\int_0^T a_1(t)E_c(t)\,dt,\qquad
 J_d=\int_0^T a_1(t)E_d(t)\,dt,\qquad
 \rho_T=\frac{\|J_d\|_2}{\|J_c\|_2},\qquad
 \sigma_{c,q}=\|qX_T\|_2 .
 \label{si:eq:practical-rms-definition}
\end{equation}
Here $\rho_T$ is defined only when the denominator is nonzero and the required second moments exist. With $r_q=d_q/\kappa_q$, Eq.~\eqref{si:match:differential} gives
\begin{equation}
 \|\varepsilon_q\|_2=|r_q|\rho_T\sigma_{c,q},\qquad
 \eta_{{\rm diff},q}=b_ch_c|r_q|\rho_T\sigma_{c,q}
 \label{si:eq:practical-probability-radius}
\end{equation}
as a sufficient absolute probability-error radius for this contribution. This applies Eq.~\eqref{si:match:phasebound} and the calibrated gain bound above; it is not an extra mechanism or an independence assumption. When $\|J_c\|_2=0$, the relative ratio is undefined and the absolute residual bound must be used instead. A spatial correlation at one frequency does not determine $\rho_T$, which contains the complete time filter. A common value across charges also requires the common joint field law already assumed.

To give a reproducible scale, take the equal-mass model with $m=40\,\mathrm u$, where $\mathrm u$ is the atomic mass unit, and fix its lower axial angular frequency at $\Omega=2\pi\times1.066$~MHz. For this illustration only, take a geometric length $d=230~\upmu$m, the ion--electrode distance of the reference single-ion trap~\cite{si:Niedermayr2014}. These two reference inputs do not specify that apparatus as an implementation of the proposed mixed-charge experiment. If $\lambda_-(q)$ is the lower eigenvalue of $H_q$, retuning the curvature gives
\begin{equation}
 \mathcal K_q=\frac{m\Omega^2}{e\lambda_-(q)},\qquad
 s_q=\left[\frac{k_e e(q+1)}{\mathcal K_q}\right]^{1/3}.
 \label{si:eq:practical-spacing}
\end{equation}
The separation $s_q$ follows from Eq.~\eqref{si:match:equilibriumproof}. Holding $\Omega$ fixed is different from holding $\mathcal K$ or the uncoupled single-ion frequency fixed. Now impose the additional, per-setting process assumption
\begin{equation}
 E_d^{(q)}(t)=\frac{s_q}{2d}E_c^{(q)}(t)
 \quad\hbox{throughout the complete sequence}.
 \label{si:eq:practical-gradient-assumption}
\end{equation}
It represents one smooth-gradient illustration, not a measured spatial-noise law or a consequence of the geometry. It gives the per-setting ratio $\rho_T^{(q)}=s_q/(2d)$ for any nonzero filtered common component. Because its coefficient changes with $q$, it does not establish a common two-channel joint law across the scan.

\newcommand{\ScaleSepTwo}{6.89}
\newcommand{\ScaleFracTwo}{0.24}
\newcommand{\ScaleSepThree}{8.07}
\newcommand{\ScaleFracThree}{0.41}
\newcommand{\ScaleSepFour}{9.04}
\newcommand{\ScaleFracFour}{0.53}

For $q=2,3,4$ the calculated spacings are respectively $\ScaleSepTwo$, $\ScaleSepThree$ and $\ScaleSepFour~\upmu$m; the corresponding residual phase root-mean-square fractions $|r_q|\rho_T^{(q)}$ are $\ScaleFracTwo\%$, $\ScaleFracThree\%$ and $\ScaleFracFour\%$ (\path{ESM_4.zip}). They quantify the error of using the uniform-field target under the stated example, not an unavoidable error for a known gradient: a known rank-one field can instead use its own nonzero scalar projection in Sec.~\ref{si:sec:matching}. They are not probability-error percentages. A calibrated gain, a common-phase size and bounds on the other errors are still required.

If a valid upper bound on $\eta_{{\rm diff},q}$ is smaller than an allocated probability tolerance, this certifies that this contribution is negligible at that tolerance. A bound exceeding the tolerance only fails to certify smallness; it does not prove a large actual error. Likewise, a model difference is certified only when the full error budget leaves a positive $g$ in Eq.~\eqref{si:eq:operational-certified-gap}. Thus exact non-matching can coexist with an adequate finite-precision measurement, while neither conclusion alone identifies a microscopic field origin.

For a permitted finite design $D$, let $P_j^D$ denote the joint law of its actual records, including reset, ordering and calibration. The total variation $\operatorname{TV}(P,Q)=\sup_{\mathcal E}|P(\mathcal E)-Q(\mathcal E)|$ is the largest difference of a recorded-event probability. For a specified joint record model, equal-prior discrimination is quantified by the standard total-variation identity derived in Section~\ref{si:app:matchingproofs}. A product of Bernoulli laws requires independently established trial independence.

A model of charge-dependent dephasing and ordinary electric noise that predict identical joint records for every allowed design remain equivalent for this experiment. Matching a common phase tests their shared effective response. Source attribution requires a model difference that remains resolvable after the controlled kernels and the full error budget are applied. Section 6 and Appendix A of the main article provide the response families and source constraints used for this comparison. A model outside the stochastic phase class must supply its own reduced measurement probabilities.

\section{Proofs for the single-mode special case}\label{si:app:matchingproofs}

\paragraph{Equality of phase functionals and collinearity.}
Work on the finite interval $[0,T]$ and the finite scanned set of positive $q$ defined in Section~\ref{si:sec:matching}. Assume the real kernels are square-integrable. Equality of the phase functionals for every square-integrable two-channel test field is equivalent to equality of their kernels almost everywhere: if their difference is $\mathbf h$, testing against $\mathbf E=\mathbf h$ gives $\int_0^T|\mathbf h(t)|^2dt=0$. The factor $e/\hbar$ is nonzero and does not alter this implication.

Every $\mathbf v_q$ is nonzero because $q>0$ and $\mathbf u(q)$ is a unit vector. Suppose~\eqref{si:match:criterion} holds. Since there are finitely many charge states, discard one common null set on which any of its equalities fails. On the remaining positive-measure set where $\mathbf k_*\ne0$, that vector belongs to every one-dimensional subspace
$\operatorname{span}(\mathbf v_q)$. Two distinct lines through the origin intersect only at zero, so all these subspaces coincide. Conversely, if $\mathbf v_q=b_q\mathbf v_*$ with $b_q\ne0$, choose any nonzero square-integrable $a_*$ and put $a_q=q a_*/b_q$. This gives~\eqref{si:match:criterion} directly. The proof uses the unrestricted scalar-waveform class; it cannot establish that these waveforms are available from a particular pulse sequence.

If equality is required only for a specified random field, the implication from equality of phases to pointwise equality of kernels need not hold. The difference can lie in the set of kernels whose integrated field action is zero almost surely. Equality of marginal phase laws is weaker still. For $E_i^{(q)}=b_i(q)\xi$, the phase depends only on the scalar coefficient
$u_Lb_L+qu_Sb_S$; nonzero projections can be matched by scalar amplitudes. These observations explain the exceptions without changing the arbitrary-input criterion.

\paragraph{Equilibrium and the axial matrix.}
Write the equilibrium coordinates as $z_L=-\ell_L$ and $z_S=\ell_S$, with $\ell_L,\ell_S>0$ and $s=\ell_L+\ell_S$. Force balance for~\eqref{si:match:potential} gives
\begin{equation}
 e\mathcal K\ell_L=q e\mathcal K\ell_S
   =\frac{k_e q e^2}{s^2},\qquad
 \ell_L=q\ell_S,\qquad
 s^3=\frac{k_e e(q+1)}{\mathcal K}.
 \label{si:match:equilibriumproof}
\end{equation}
The Coulomb part of the Hessian is
$k_c\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$,
where $k_c=2k_e q e^2/s^3$. Thus
$k_c/(e\mathcal K)=2q/(q+1)$ and the full Hessian is $e\mathcal K H_q$, proving~\eqref{si:match:hessian}. Its trace is positive and its determinant is $3q>0$, so both axial eigenvalues are positive. The nonzero off-diagonal element makes them distinct. For fixed component magnitudes its negative sign lowers the quadratic form when the components have the same sign; hence a low-mode unit vector can be chosen with both components positive.

For common mass $m$ the dynamical matrix is $(e\mathcal K/m)H_q$. Its eigenvectors are independent of the positive scale $\mathcal K$. In mass-weighted coordinates $Q$, the physical mode coordinate used here is $a=Q/\sqrt m$; this accounts for the units in~\eqref{si:match:coordinates} and for the mass factor in the kick projection. With unequal masses the matrix instead becomes $M^{-1/2}KM^{-1/2}$, where $M$ is the diagonal mass matrix and $K$ the physical Hessian. Each physical displacement then contains its own inverse square root of mass. The present positive root cannot simply be transferred to that problem.

\paragraph{Strict change of the low-mode direction.}
Set $x=u_L/u_S>0$. Eliminating the eigenvalue from the two rows of $H_q\mathbf u=\lambda\mathbf u$ yields
\begin{equation}
 c_q x^2+(1-q)x-c_q=0.
 \label{si:match:eigenratio}
\end{equation}
Substitute $x=qt$ and $c_q=2q/(q+1)$, and divide by the positive factor $q/(q+1)$. The result is
\begin{equation}
 F(q,t)=2q^2t^2-(q^2-1)t-2=0.
 \label{si:match:rootproof}
\end{equation}
The leading coefficient is positive and the constant term negative, so there is exactly one positive root. The quadratic formula gives~\eqref{si:match:direction}. Moreover $F(q,1/2)=-3/2<0$, placing that root above $1/2$. Implicit differentiation gives
\begin{equation}
 \frac{dt}{dq}
 =-\frac{\partial_qF}{\partial_tF}
 =-\frac{2q\,t(2t-1)}{q^2(4t-1)+1}<0 ,
 \label{si:match:derivativeproof}
\end{equation}
since every displayed factor in its numerator and denominator is positive. The component ratio of $\mathbf v_q$ is exactly $t(q)$; strict monotonicity proves noncollinearity for any two distinct positive charges.

For the reference $q=1$, $\mathbf u=(1,1)^T/\sqrt2$, $t=1$ and $\kappa_1=\sqrt2$. A short check against this reference is
$\det[(q,1)^T,H_q(q,1)^T]=-q(q-1)$, which is nonzero for $q>0$ with $q\ne1$. Strict monotonicity supplies the stronger comparison between arbitrary pairs. The direction difference may be small; the proof gives no lower bound on a finite-precision mismatch. At $q=0$, $H_q$ becomes $\operatorname{diag}(1,0)$ and the zero-frequency low mode has $\mathbf v_q=0$. This degenerate, unconfined coordinate is outside the theorem and cannot serve as a neutral trapped reference. Negative $q$ is outside the potential's same-sign stable-crystal assumptions.

\paragraph{Uniform-field target, free evolution and kicks.}
Substituting $E_L=E_S=E$ into~\eqref{si:match:phase} gives the scalar kernel $\kappa_qa_q$. Equation~\eqref{si:match:commonmode} makes it $q\kappa_1a_1$, proving~\eqref{si:match:commonphase}. The same substitution proves the stated rank-one version whenever the scalar projection is nonzero.

On an undriven interval let $a_q''+\omega_q^2a_q=0$ and $a_1''+\omega_1^2a_1=0$. If $a_q=C_qa_1$ is nonzero there, subtraction yields
$C_q(\omega_q^2-\omega_1^2)a_1=0$. Since $C_q\ne0$ and a nonzero harmonic solution is not identically zero on that interval, $\omega_q=\omega_1$. This proof does not apply to an interval with additional shaping forces.

For equal $m$ and $\omega$, the real and imaginary parts of $\Delta\alpha_q$ fix the two initial conditions of free motion. Proportional initial conditions are therefore equivalent to
$\Delta\alpha_q=C_q\Delta\alpha_1$ relative to a common phase origin. An impulse changes the physical logic-ion velocity by $\Delta p_L/m$. Projection onto the Euclidean unit mode gives
$\Delta\dot a_q=u_L(q)\Delta p_L(q)/m$.
Requiring this jump to scale by $C_q$ gives~\eqref{si:match:kick}. Instead projecting the displacement itself gives the spatial-separation ratio stated in Section~\ref{si:sec:matching}. Neither projection removes the kick's component along the other eigenmode, which requires separate control or an error bound.

\paragraph{Differential field and the absolute phase bound.}
The definitions of $E_c,E_d$ give
\begin{equation}
 u_LE_L+qu_SE_S=\kappa_qE_c+d_qE_d,\qquad
 \frac{d_q}{\kappa_q}
 =\frac{u_L/(qu_S)-1}{u_L/(qu_S)+1}
 =\frac{t(q)-1}{t(q)+1}.
 \label{si:match:decompositionproof}
\end{equation}
For the $q=1$ low mode, $d_1=0$. Substitution of $a_q=C_qa_1$ then separates the common term $qX_T$ from precisely the residual~\eqref{si:match:differential}. Since $t(1)=1$ and $t$ is strictly decreasing, $q>1$ has $t(q)<1$ and a nonzero differential coefficient.

For any real $x,\varepsilon$,
$|e^{-i(x+\varepsilon)}-e^{-ix}|=|e^{-i\varepsilon}-1|\le|\varepsilon|$.
Take expectations with $x=qX_T$, use the triangle inequality, and then use
$\mathbb E|\varepsilon_q|\le\sqrt{\mathbb E\varepsilon_q^2}$.
This proves~\eqref{si:match:phasebound}. Taking a real or imaginary part cannot increase the modulus, so both components obey the same bound. No step assumes that $\varepsilon_q$ is independent of $X_T$ or centred. A deterministic phase offset must also be included unless independently calibrated away.

\paragraph{Standard decision identity for recorded outcomes.}
For a permitted finite design $D$, let $P_j^D$ be the joint distribution of its actual recorded outcomes under $H_j$, including the specified reset, ordering and calibration procedure. A product of Bernoulli laws requires established independence. Define total variation by $\operatorname{TV}(P,Q)=\sup_{\mathcal E}|P(\mathcal E)-Q(\mathcal E)|$, where $\mathcal E$ ranges over recorded events. The standard equal-prior decision identity is
\begin{equation}
 P_{\rm err}^{*}(D)=\tfrac12[1-\operatorname{TV}(P_0^D,P_1^D)].
 \label{si:eq:operational-decision}
\end{equation}
For one bright/dark trial the total variation is $|\Delta p|$.

For equal prior probabilities, a decision based on an event $\mathcal E$ has success probability $[1+P_1^D(\mathcal E)-P_0^D(\mathcal E)]/2$. Taking the supremum over events gives Eq.~\eqref{si:eq:operational-decision}, with the infimum error understood if the optimum is not attained. This step concerns the declared joint record laws, without assuming independent trials.

\section{One coupling, many channels}\label{si:sec:channels}

For fixed trajectories and a charge-independent field state, the second-cumulant contribution from the charge-linear coupling scales as $q^2$. This is the Gaussian or second-order baseline used in the supporting spectral analysis below. Under the narrow-band or specified-trajectory conditions stated in Sections~\ref{si:sec:trajectory}--\ref{si:sec:requirements}, these diagnostics quantify channel degeneracy, charge-contrast biases and the frequency and geometry requirements for resolving a free-field contribution.

\paragraph{Experimental context.} Decoherence of charged superpositions has been studied from several directions: the loss of coherence through bremsstrahlung emitted when the two components of a superposition move relative to each other~\cite{si:BreuerPetruccione2000}, the modification of vacuum fluctuations near conducting plates~\cite{si:Mazzitelli2003,si:Hsiang2006}, a master-equation treatment of surface-induced decoherence and heating~\cite{si:Martinetz2022}, and measurements on free electrons passing semiconducting and metallic surfaces~\cite{si:Kerker2020}. For a trapped ion the same coupling sets the motional heating rate, which for a given electric-field noise (the fluctuating field at the ion, in a trap dominated by the electrodes) grows as the square of the charge~\cite{si:Wineland1998,si:Stark2021}, and this scaling is used as a working relation in experiments with highly charged ions~\cite{si:King2021,si:Stark2021}. Ions of one element in two charge states, Xe$^{11+}$ and Xe$^{19+}$, have each been crystallised with laser-cooled Ca$^{+}$ in the same trap~\cite{si:Prokhorov2026}, and crystals of singly and doubly charged ions of one element, Ca$^{+}$ with Ca$^{2+}$ and Yb$^{+}$ with Yb$^{2+}$, have been formed and characterised~\cite{si:Kwapien2007,si:Feldker2014,si:Heugel2016}.

For the charge-contrast and rate-estimation analysis, the observable is the decoherence exponent $\chi$. A rate $\Gamma=\chi/T$ is defined only when the decay is exponential in $T$, which the environments considered here do not guarantee: a quasi-static environment gives $\chi\propto T^2$, so that $\chi/T$ is not constant (Section~\ref{si:app:exponents} keeps these quantities apart). Every design below compares $\chi$ across charge states at one fixed hold time, which makes the charge exponent well defined without assuming exponential decay. For units we divide by that time and write $\Gamma_T(q)\equiv\chi(q,T)/T$, a quantity in s$^{-1}$ that carries no Markovian assumption; since $T$ is the same for every charge state, the division rescales every contrast below by the common factor $1/T$ and leaves every ratio of contrasts unchanged, and $\Gamma(q)$ means $\Gamma_T(q)$. Computed numbers in the charge-contrast, spectral and stability diagnostics are traced to the scripts of \path{ESM_1.zip}, cited by number (script~07, block~4, for example), either in the text or in its number-to-script table (Sec.~\ref{si:sec:methods}). The public heating-data reanalysis is supplied separately as described in \path{Supplement_public_heating.txt}.

As a concrete example, hold a single $^{40}$Ca$^{+}$ ion $230~\upmu$m above a chip electrode, split it into a superposition of two positions a micrometre apart, and watch the interference fade. Then remove one more electron and repeat with Ca$^{2+}$. If the trap voltages are retuned so that the ion's oscillation frequency is unchanged, then, at the same sensing duration and with a fixed trajectory filter, doubling the charge increases the Gaussian dephasing exponent by a factor of four. Ca$^{2+}$ has no cooling or readout transition and needs a co-trapped auxiliary ion for both, which changes the factor (Section~\ref{si:sec:twoion}). If the voltages are left alone, the motional frequency rises with the charge and samples a different part of the noise spectrum; if the field noise falls as $\omega^{-\alpha}$ with the spectral exponent $\alpha=1.43$ reported for one trap~\cite{si:Brownnutt2015}, the expected factor is 2.44 instead of 4 (Section~\ref{si:sec:constraint}; \esm{20}). Either outcome tests charge-linear coupling, but neither identifies which electromagnetic channel is acting (Section~\ref{si:sec:channels}).

The size of a superposition and its charge enter the rate as separate factors. Decoherence rates of motional superpositions of a single trapped $^{9}$Be$^{+}$ ion coupled to engineered reservoirs have been reported to scale with the square of a quantity describing the size of the superposition~\cite{si:Myatt2000}: the separation of the two wave packets in phase space for the amplitude reservoir, and the difference of the Fock indices for the phase reservoir. That experiment varied the applied noise and the size of the superposition; the ion stayed singly charged throughout, so it does not test how the rate moves with $q$. Section~\ref{si:sec:cat} shows that the amplitude law and the charge law are two factors of one expression, $\Gamma\propto q^2|\dalc|^2$, where $|\dalc|$ is the separation in phase space of the two wave packets of a cat state, a superposition of two coherent states of the motion, defined in Section~\ref{si:sec:cat}. Myatt and colleagues measured the dependence on superposition size at fixed charge.

\subsection{The master expression}\label{si:sec:master}

Consider a particle of charge $qe$ whose superposition has a branch separation $\Delta\mathbf{x}(t)$ small compared with the wavelength of the field modes that matter. The interaction is $H=-qe\,\mathbf{E}(t)\cdot\mathbf{x}(t)$, the same coupling with which trapped-ion decoherence measurements are analysed~\cite{si:Myatt2000}, and the phase difference between the branches is $\varphi=-(qe/\hbar)\int\mathbf{E}(t)\cdot\Delta\mathbf{x}(t)\,dt$. For a Gaussian environment the visibility is $V=e^{-\chi}$ with
\begin{equation}
\chi(T)=\frac{q^2e^2}{2\hbar^2}\int_0^\infty\frac{d\omega}{2\pi}\,S_E(\omega)\,|\Delta\tilde{x}_T(\omega)|^2 ,
\label{si:eq:D}
\end{equation}
where $\Delta\tilde{x}_T(\omega)=\int_0^T\Delta x(t)\,e^{i\omega t}\,dt$ is the Fourier transform of the separation over the hold time. We call $|\Delta\tilde{x}_T(\omega)|^2$ the trajectory filter: it states how much weight the motion places at each frequency, and every channel below is read through it. $S_E(\omega)$ is the one-sided power spectral density of the electric field along the direction of the motion, in the convention in which the heating rate of a trapped ion of mass $m$ at frequency $\omega_z$ is $\dot{n}=q^2e^2S_E(\omega_z)/(4m\hbar\omega_z)$; this is the relation given in Ref.~\cite[Eq.~(64)]{si:Wineland1998} as the time $4m\hbar\omega_z/(q^2e^2S_E)$ for the ion to leave the ground state, written there with the charge itself in place of $qe$.

Equation~\eqref{si:eq:D} is standard; it is written out because everything below follows from its structure. Two independent checks fix its normalisation. For a static separation $\Delta R$ it returns $\Gamma=q^2e^2S_E(0)\Delta R^2/(4\hbar^2)$, which is Eq.~(74) of Ref.~\cite{si:Martinetz2022} once their symmetrised spectral density is converted to the one-sided convention. For a closed path made of straight segments in the free-space field it returns the soft-photon result of Ref.~\cite{si:Manshouri2025}, including the coefficient (\esm{02}, checks V1 and V2).

\subsection{The degeneracy}\label{si:sec:degeneracy}

The free-space field, which carries both a zero-point and a thermal part, and the fields of the electrodes, patch potentials and adsorbates are different contributions to one object, the spectral density $S_E(\omega)$ at the particle. They enter Eq.~\eqref{si:eq:D} additively,
\begin{equation}
S_E(\omega)=\Sfree(\omega)+S_E^{\mathrm{surface}}(\omega)+S_E^{\mathrm{Johnson}}(\omega)+\dots ,
\label{si:eq:SE}
\end{equation}
and the charge appears once, outside the sum. Write $A_i$ for the rate the $i$-th term would produce on its own, $A_i=[e^2/(2\hbar^2T)]\int_0^\infty(d\omega/2\pi)\,S_E^{(i)}(\omega)|\Delta\tilde{x}_T(\omega)|^2$, one for each channel; the $1/T$ is the division that defined $\Gamma_T$. Then
\begin{equation}
\Gamma(q)-\Gz=q^2\sum_i A_i+(\text{channels not linear in the field}) ,
\label{si:eq:Gamma}
\end{equation}
and every $A_i$ carries the same power of $q$. The floor $\Gz$ carries a charge-state index because the channels it collects differ between charge states (Section~\ref{si:sec:left}); Section~\ref{si:sec:designs} requires each to be measured on its own. The scope of Eq.~\eqref{si:eq:Gamma} is a Gaussian environment, or any environment treated consistently to second order in a charge-linear point-particle coupling, with the environmental spectrum and the trajectory both independent of the charge. Holding those two independent of the charge is something the experiment has to do, and Sections~\ref{si:sec:constraint} and \ref{si:sec:platforms} price it. The higher cumulants of a non-Gaussian environment add $q^4$, $q^6$ and higher terms even when the coupling is linear, with either sign (\esm{17}, block 1b), which is one more reason to measure the $q^4$ term rather than assume it away. Within the stated scope four consequences follow.

First, a charge scan measures $\sum_iA_i\equiv\Atot$ and nothing finer; this degeneracy is the identifiability boundary on which the designs below rest. No precision on $\Gamma(q)$ and no number of charge states decomposes $\Atot$, since the design matrix has one column for all channels. The extension to a crystal depends on the response columns after projection onto the measured mode (Section~\ref{si:sec:twoion}).

Second, the split of $S_E$ into a free-field part and a technical part divides the environment's response; the coupling is the same for both. Near a surface the dissipative response of the field divides into a free-space piece and a scattered piece, and the scattered piece can have either sign. Inhibited spontaneous emission is the negative case; it was observed for a single electron in a Penning trap~\cite{si:Gabrielse1985}, and the cyclotron damping rate has since been suppressed far below its free-space value~\cite[Sec.~III~H]{si:Hanneke2011} (Section~\ref{si:sec:wins}). For interfering charges near a conducting plate, the plate has been found to increase decoherence in some configurations and to reduce it in others, with the visibility reduced when the plate is perpendicular to the paths and increased when it is parallel~\cite{si:Mazzitelli2003}; the same anisotropy appears in a separate treatment, where the enhancement of coherence in the parallel configuration holds close to the plate~\cite{si:Hsiang2006}. For a slowly moving charge in front of a pristine superconductor the surface contribution vanishes in the static limit~\cite[Sec.~IV~A]{si:Martinetz2022}. One may therefore not assume $\Atot\ge\Afree$. Whether the zero-point part decoheres irreversibly at all has been debated: Gundhi and Bassi find that the loss of coherence of a spatial superposition of a charge at rest, attributed to vacuum fluctuations alone, is apparent and reversible~\cite{si:Gundhi2023}, and Gundhi attributes the decoherence found near plates in earlier work to the sudden switching-on of the interaction or to bremsstrahlung from the assumed background paths~\cite{si:Gundhi2024}. Gundhi, Angeli and Bassi have since shown that two Lagrangians differing by a total derivative can give inequivalent reduced dynamics, argued that only those whose canonical and mechanical momenta coincide are operationally meaningful, and found with that choice that an accelerated non-relativistic electron decoheres in the position basis through bremsstrahlung, which they present as resolving the earlier discrepancies~\cite{si:Gundhi2026}. Nothing below depends on how that question is settled: the degeneracy is a property of the coupling, and the free-field term enters Section~\ref{si:sec:spectral} only as a computable reference value.

Third, the statement is about a point charge. For a particle that also carries a permanent multipole moment, the master equation acquires cross-terms between multipole moments~\cite[Sec.~III~A]{si:Martinetz2022}, and a monopole--dipole cross-term is linear in $q$. For an atomic ion in a spherically symmetric state there is no such moment, and the Lindblad operator of a point monopole is $q\,\delta(\mathbf{r}-\mathbf{R})$, giving exactly $q^2$~\cite[Eq.~(26)]{si:Martinetz2022}. The electronic quadrupole moment of an ion with total angular momentum $J\ge1$ and the ion's magnetic moment are estimated in Section~\ref{si:app:multipole}; neither changes the degeneracy, and the magnetic moment makes the floors differ between charge states.

Fourth, channels that are not linear in the field, and a displacement of the ion that depends on the charge, can contribute powers beyond $q^2$. A charge scan can test for these powers. Contributions with the same charge dependence require separate controls. Elastic photon scattering enters through a Thomson cross-section $\propto q^4/m^2$~\cite[Section~D]{si:Martinetz2022}. A displacement keeps the coupling linear in the field but shifts the point at which the ion samples a spatially varying noise field by an amount that depends on the charge, which adds powers of $q$ set by the displacement mechanism (Section~\ref{si:sec:left}). For the static forces considered there the shift is a polynomial in the charge, so these are integer powers, which the designs fit or test for; a noise source that itself changes with the electrode voltages enters in a form not known in advance and cannot be separated (Section~\ref{si:sec:constraint}). The induced-dipole coupling is of another kind: its leading term is linear in the noise field but not in $q$, so it is not a power of $q$ at all and lies outside the scope above (Section~\ref{si:sec:dipole}).

\subsection{What is left to identify}\label{si:sec:left}

The identifiable content of a charge scan is the functional form
\begin{equation}
\Gamma(q)=\Gz+\Atot\,q^2+B\,q^4+C\,q^6+\dots ,
\label{si:eq:model}
\end{equation}
with $\Atot$ the total linear-coupling coefficient and $B$ the leading even-order contaminant. Spontaneous decay, magnetic dephasing and preparation and readout errors all change with the charge state, so each $\Gz$ has to be characterised and removed on its own (Section~\ref{si:sec:designs}); any charge-independent remainder left by that subtraction is written $\Gamma_0$, and it is that remainder which the designs fit.

The environmental $q^4$ channel, elastic photon scattering, is far too weak to matter (Section~\ref{si:app:thomson}). The reference scenario used for that and later comparisons is a $^{40}$Ca$^{+}$ ion at 1.066~MHz, 230~$\upmu$m from the electrodes of trap~\#5 of Ref.~\cite{si:Niedermayr2014}, whose measured heating rate of 0.33(4) quanta/s gives $S_E=2.4\times10^{-15}$~V$^2$m$^{-2}$Hz$^{-1}$ (\esm{03}); for a superposition whose branch separation oscillates with a 1~$\upmu$m amplitude this noise gives the ion a $q^2$ rate $\Asurf=7.0\times10^{2}$~s$^{-1}$, with the 12\% uncertainty of the measured heating rate (\esm{08}, E5; \esm{20}, block 3). In this reference calculation, the displacement-induced $q^4$ contribution greatly exceeds photon scattering.

A static force displaces the ion from the trap centre by $\delta$ along the surface normal, counted positive towards the electrodes, and the surface noise it then samples varies as $(d-\delta)^{-4}$ with the ion--electrode distance $d$. Only the distance-dependent part of the rate is enhanced. Write $\Asurf$ for that part (throughout, $\Asurf$ means the $q^2$ rate of the positive technical noise that varies as $d^{-4}$, never of the sign-indefinite scattered response above) and $\Arest=\Atot-\Asurf$ for the rest. Two static forces scale differently with charge: a residual field gives $\delta\propto q$ and image-charge attraction gives $\delta\propto q^2$. With $\delta(q)=aq+bq^2$,
\begin{equation}
\Gamma(q)=q^2\left[\Arest+\Asurf(1-\delta/d)^{-4}\right]=\Atot q^2+C_3q^3+Bq^4+\dots ,
\label{si:eq:displacement}
\end{equation}
with $C_3=4\Asurf a/d$ and $B=\Asurf(10a^2/d^2+4b/d)$. The displacement terms exceed the photon-scattering term of Section~\ref{si:app:thomson} by 11 to 17 orders of magnitude for $\Asurf$ between $10^{-3}$ and $7.0\times10^{2}$~s$^{-1}$ (\esm{07}, block 5c). Which of the two contributions to $B$ dominates depends on the stray field: for the reference geometry they are equal at a residual static field $E_{\mathrm{dc}}=3.4$~V/m, the image term winning below and the stray term above, so a statement about $B$ has to name the stray field it assumes (\esm{08}, E4).

The image contribution is $\Asurf\cdot4b/d$, with $4b/d=e^2/(4\pi\varepsilon_0m\omega_\perp^2d^3)$ fixed by the mass, the ion--electrode distance and the confinement frequency $\omega_\perp$ along the surface normal, the direction of the image force and the only direction of displacement that changes $d$. With $\omega_\perp=\omega_z$ it is $6.4\times10^{-6}$; a surface-normal confinement frequency twice the axial one lowers it to $1.6\times10^{-6}$ (\esm{15}, block c). The stray contribution is tied to the cubic term: for one static residual field common to the whole scan, $B_{\mathrm{stray}}=(5/8)C_3^2/\Asurf$, independent of the field, the distance, the mass and the trap frequency. The constant is set by the distance exponent: for $S_E\propto d^{-\beta}$ it is $(\beta+1)/(2\beta)$, between 0.75 and 0.58 for $\beta\in[2,6]$, so $5/8$ assumes $\beta=4$ (\esm{08}, E2).

The relation has three premises, and each limits its use. It needs $\Asurf$ on its own, which a charge scan cannot supply (Section~\ref{si:sec:degeneracy}). It needs one residual field for the whole scan, whereas compensating separately in each charge state leaves state-specific residuals and no global $C_3$. And it is one-sided only for channels that add to $B$ alone. A zero-mean fluctuating residual field adds $10\Asurf\langle\delta^2\rangle/d^2$ to $B$ and nothing to $C_3$ (\esm{17}). Amplitude noise on the radio-frequency drive heats an ion displaced from the radio-frequency null, in a mode with a component along the gradient of the pseudopotential, with a prefactor carrying the fourth power of the charge at a fixed drive amplitude (Eq.~(1) of Ref.~\cite{si:Sedlacek2018JAP} and Eq.~(8) of Ref.~\cite{si:Kalincev2021}). Under the retuning of the drive amplitude, $V_{\mathrm{rf}}\propto1/q$, of Section~\ref{si:sec:constraint}, however, the drive field at the displaced ion grows only as $a+bq$. A supply that holds its absolute voltage noise then gives $q^4(a+bq)^2$, which adds to $B$ alone, while one that holds its fractional noise gives $q^2(a+bq)^2$, whose $q^3$ term adds to $C_3$ (\esm{08}, E7). For Gaussian noise acting through these channels at second order, with the drive's absolute voltage noise held, therefore, $B\ge(5/8)C_3^2/\Asurf+\Asurf\cdot4b/d$. With its fractional noise held the bound fails above a residual field of 1.7~V/m in the reference geometry for a weak drive channel, and at lower fields for a stronger one: above 1.48~V/m for a drive channel whose rate at $q=1$ is 10\% of $\Asurf$, and at 3.4~V/m such a channel puts $B$ below the bound by 10\% of $B$ (\esm{08}, E7). Non-Gaussian noise, and effects beyond second order such as slow frequency noise on a large superposition (Section~\ref{si:sec:constraint}), can contribute to the $q^4$ slot with either sign, and then the relation keeps no direction. Testing it at all means fitting $C_3$ and $B$ together, and at the levels a compensated trap produces a $3\sigma$ detection of the image term alone needs a per-point precision of $5\times10^{-7}$ of $\Gamma(4)$ (\esm{20}, block 4). The relation is therefore a diagnostic for gross displacement.

Testing that $\Atot$ dominates, and bounding $B/\Atot$, are well-posed measurements; attributing $\Atot$ to the free field is not possible on this axis.

\subsection{Assumptions of the supporting diagnostics}

The degeneracy of Section~\ref{si:sec:channels} is a statement about linear coupling of a point charge, in the long-wavelength regime and to second order in the coupling. A permanent multipole moment adds cross-terms linear in $q$; channels beyond linear coupling, and the displacement of the ion with the charge, carry other powers, which is why the $q^4$ term is identifiable at all; a strongly driven regime is outside the analysis. The boundary also assumes that the noise spectrum and the trajectory do not change with the charge; a scan retunes the electrode voltages with $q$, so noise that moves with those voltages breaks it and has to be excluded by the controls of Section~\ref{si:sec:constraint}. Equation~\eqref{si:eq:D} assumes a Gaussian environment. A power spectrum describes second-order correlations. Non-Gaussian coherence can also depend on higher cumulants, as for a small number of two-level fluctuators. The numerical Gaussian ratios then need not hold. The narrow-band cancellation of Section~\ref{si:sec:samefreq} assumes a noise field uniform over the branch separation, the local-field condition ($|R_0|\gg|\Delta R|$) attached to the static-limit rate of Ref.~\cite[Eq.~(74)]{si:Martinetz2022}. The rate ratios of Section~\ref{si:sec:samefreq} are computed for a mode confined by a static potential; for a mode confined by the radio-frequency pseudopotential the micromotion sidebands enter as described there, with the technical spectrum taken to keep its power law up to the drive frequency, and noise of the drive near the drive frequency is not modelled. The frequency-noise channel of Section~\ref{si:sec:constraint} is treated to leading order in the phase it imprints on the superposition. The free-space spectral density is itself boundary-dependent, and our numbers use it as a reference value.

\section{What a charge scan identifies}\label{si:sec:identifies}

This section asks how precisely a scan can measure $\Atot$, and what that costs in charge states and in control of the apparatus.

\subsection{Two designs}\label{si:sec:designs}

The floor has one value per charge state. With the cubic term of Section~\ref{si:sec:left} written out, $\Gamma(q)=\Gz+\Atot q^2+C_3q^3+Bq^4+\dots$, four charge states carry four unknown floors, and nothing is identifiable. The measurement is possible because $\Gz$ is not an unknown of the charge scan: it is measured on its own in each charge state, by control measurements that any such experiment runs anyway, namely magnetic-field noise from a spin-echo or clock-transition measurement, spontaneous decay from the known level structure~\cite{si:Leibfried2003}, and the preparation and readout losses of each charge state. Sideband thermometry~\cite{si:Monroe1995} does not belong on this list: it measures $\dot{n}=q^2e^2S_E(\omega_z)/(4m\hbar\omega_z)$, the charge-linear coupling itself, so it is an independent diagnostic of the field noise entering $\Atot$, though not of the voltage-noise dephasing of Section~\ref{si:sec:constraint}, and subtracting it would remove part of the signal. Each $\Gz$ must be characterised and subtracted before the charge fit, and the uncertainty of that subtraction enters the error budget on the same footing as the statistical error. An error common to all points is absorbed into $\Gamma_0$ exactly; an error $\eta_j$ on one point biases each fitted coefficient by that point's weight in the estimator, at most $0.46\,\eta_j$ on $\Atot$ for Design~A and $0.26\,\eta_j$ for Design~B (both defined below) with the four-point fit of Section~\ref{si:sec:errors}, and $1.33\,\eta_j$ and $0.67\,\eta_j$ with the three-point solutions (\esm{11}, block c). Subtracting floors also requires the exponents to add, $\chi_{\mathrm{obs}}=\chi_{\mathrm{electric}}+\chi_{\mathrm{floor}}$, which holds for independent Gaussian channels; the measurement therefore has to state whether a rate, a visibility or a fitted exponent is recorded, and interleave the control sequences with the charge scan so that like is subtracted from like.

With the floors subtracted, the rate that remains is $\Gamma(q)-\Gz=\Gamma_0+\Atot q^2+Bq^4+\dots$, and three distinct values of $q^2$ are necessary and sufficient to identify $(\Gamma_0,\Atot,B)$: the design matrix with rows $(1,q_i^2,q_i^4)$ is a Vandermonde matrix in $q_i^2$, that is, a matrix whose columns are successive powers of one variable, invertible whenever the values $q_i^2$ are distinct. A fourth charge state over-determines the model and supplies a null test. Two designs are available:
\begin{itemize}
\item Design~A, $q=0,1,2,3$, with a neutral baseline that measures the residual offset directly. Its charged points hold the axial frequency fixed by retuning the amplitude $U_{\mathrm{dc}}$ of the static confining potential as $U_{\mathrm{dc}}\propto1/q$ (Section~\ref{si:sec:constraint}); the neutral point cannot be held that way and needs a different mechanism, such as an optical trap (Section~\ref{si:sec:other}), so Design~A also needs the trajectories of the neutral and charged configurations to be matched and verified independently.
\item Design~B, $q=1,2,3,4$, with $\Gamma_0$ extrapolated.
\end{itemize}
Write $\Gamma_j\equiv\Gamma(q=j)-\Gamma_{0,j}$ for the floor-subtracted rate. In Design~A, $\Gamma_0$ in the equations below is the floor-subtracted neutral measurement, whose model value is the residual intercept. In Design~B, $\Gamma_0$ is the fitted residual intercept. The closed-form solutions through three of the four points are (\esm{06})
\begin{gather*}
\text{Design A:}\quad \Atot=(16\Gamma_1-\Gamma_2-15\Gamma_0)/12,\qquad B=(\Gamma_2-4\Gamma_1+3\Gamma_0)/12,\\
\text{Design B:}\quad \Atot=(-13\Gamma_1+16\Gamma_2-3\Gamma_3)/24,\qquad B=(5\Gamma_1-8\Gamma_2+3\Gamma_3)/120,\\
\text{Design B:}\quad \Gamma_0=(15\Gamma_1-6\Gamma_2+\Gamma_3)/10 .
\end{gather*}
Each design has an exact null contrast that annihilates every $q^0$, $q^2$ and $q^4$ term. Against a model with every power up to the sixth, writing $K_1$, $C_3$ and $C_5$ for the coefficients of $q$, $q^3$ and $q^5$ and $C$ for that of $q^6$,
\begin{gather*}
\text{Design A:}\quad \Gamma_3-6\Gamma_2+15\Gamma_1-10\Gamma_0=6K_1-6C_3+66C_5+360C,\\
\text{Design B:}\quad 2\Gamma_4-9\Gamma_3+14\Gamma_2-7\Gamma_1=2K_1-10C_3+302C_5+2520C .
\end{gather*}
Neither is a clean probe of $q^6$. Reading a non-zero contrast as $q^6$ requires $|K_1|<60|C|$, $|C_3|<60|C|$ and $|C_5|<5.5|C|$ for Design~A, and $|K_1|<1260|C|$, $|C_3|<252|C|$ and $|C_5|<8.3|C|$ for Design~B (\esm{14}). At the displacement levels of a trap compensated to a residual field of 0.1~V/m the cubic condition binds: it requires $C>1.6\times10^{-6}\Asurf$ for Design~A and $C>3.7\times10^{-7}\Asurf$ for Design~B, three to four orders of magnitude above the quintic condition. The displacement expansion also puts $\Asurf[10(b/d)^2+60(a/d)^2(b/d)+35(a/d)^4]=2.5\times10^{-11}\Asurf$ into the $q^6$ slot by itself, dominated by the image term, which a single compensation field common to the scan does not touch (\esm{14}). A non-zero contrast is therefore evidence about the odd and displacement terms first, and about $q^6$ only once those are bounded.

\subsection{Error propagation}\label{si:sec:errors}

Each design has four charge states and three parameters, and we compare two estimators (Table~\ref{si:tab:sigma}): the closed-form three-point solution above, which keeps the fourth point aside, and an ordinary least-squares fit to all four. For independent per-point errors of equal size $\sigma_\Gamma$ the four-point fit is never worse in variance and needs no further charge state (\esm{16}). Let $X$ be the design matrix and $w$ the null-contrast vector, $(-10,15,-6,1)$ for Design~A and $(-7,14,-9,2)$ for Design~B. Both satisfy $X^{\mathsf T}w=0$ exactly, so for the vector $y$ of the four measured rates and $\hat\theta=(X^{\mathsf T}X)^{-1}X^{\mathsf T}y$
\begin{equation*}
\mathrm{Cov}(\hat\theta,w^{\mathsf T}y)=\sigma_\Gamma^2(X^{\mathsf T}X)^{-1}X^{\mathsf T}w=0 .
\end{equation*}
With four points and three parameters the residual space is one-dimensional and $w$ spans it, so $w^{\mathsf T}y$ is the single coordinate of the residual, which a least-squares fit is orthogonal to by construction (\esm{18}). The fourth point therefore supplies the precision and the null test at once when the four points carry equal errors; with unequal errors this holds for least squares weighted by the inverse variances, while an unweighted fit correlates the two: for equal fractional errors and a floor between zero and $\Atot$, by $-0.70$ to $-0.77$ for Design~B and by $-0.69$ to $-0.87$ for Design~A (\esm{18}, block 5).

\begin{table}[!htbp]
\centering
\caption{Standard deviations $\sigma_A$, $\sigma_B$ and $\sigma_{\Gamma_0}$ of the fitted $\Atot$, $B$ and $\Gamma_0$, in units of the per-point error $\sigma_\Gamma$, for the closed-form three-point solution and an ordinary least-squares fit to all four points (\esm{16}).}
\label{si:tab:sigma}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & Design A, 3-point & Design A, 4-point & Design B, 3-point & Design B, 4-point\\
\midrule
$\sigma_A/\sigma_\Gamma$ & $1.830=\sqrt{482}/12$ & 0.582 & $0.868=\sqrt{434}/24$ & 0.372\\
$\sigma_B/\sigma_\Gamma$ & $0.425=\sqrt{26}/12$ & 0.0613 & $0.0825=7\sqrt2/120$ & 0.0208\\
$\sigma_{\Gamma_0}/\sigma_\Gamma$ & 1.000 & 0.851 & $1.619=\sqrt{262}/10$ & 1.197\\
\bottomrule
\end{tabular}
\end{table}

The four-point fit has a cost that its smaller variance does not show. Under an unmodelled cubic or quintic term its bias on $\Atot$ is larger than that of the three-point solution, while under a linear term it is smaller (Table~\ref{si:tab:bias}; \esm{11}, block b). Requiring the cubic bias on $\Atot$ to stay below a fraction $\varepsilon$ of $\Atot$ gives $|C_3|<(3/2)\varepsilon\Atot$ and $(12/17)\varepsilon\Atot$ for the three-point solutions of Designs~A and B, but $|C_3|<(543/659)\varepsilon\Atot$ and $(33/61)\varepsilon\Atot$ for the four-point fits. The four-point tolerance is the binding one: at $\varepsilon=1\%$ it is $|C_3|/\Atot<0.82\%$ for Design~A and $0.54\%$ for Design~B. An experiment unwilling to meet it must fit the cubic term, which costs a fourth charge state for the fit and a fifth for any null test.

\begin{table}[!htbp]
\centering
\caption{Bias of each estimator on $(\Gamma_0,\Atot,B)$ per unit of an unmodelled linear term $K_1q$ or cubic term $C_3q^3$ (exact, \esm{11}).}
\label{si:tab:bias}
\small
\begin{tabular}{@{}llccc@{}}
\toprule
 & & on $\Gamma_0$ & on $\Atot$ & on $B$\\
\midrule
Design A, 3-point & $K_1$ & 0 & $7/6$ & $-1/6$\\
 & $C_3$ & 0 & $2/3$ & $1/3$\\
Design A, 4-point & $K_1$ & $30/181$ & $673/1086$ & $-37/1086$\\
 & $C_3$ & $-30/181$ & $659/543$ & $109/543$\\
Design B, 3-point & $K_1$ & $3/5$ & $5/12$ & $-1/60$\\
 & $C_3$ & $-3/5$ & $17/12$ & $11/60$\\
Design B, 4-point & $K_1$ & $18/25$ & $109/330$ & $-13/1650$\\
 & $C_3$ & $-6/5$ & $61/33$ & $23/165$\\
\bottomrule
\end{tabular}
\end{table}

With the four-point fit, Design~B has the smaller standard deviation, by a factor of 1.57 on $\Atot$ and 2.94 on $B$, since its values of $q^2$ (1, 4, 9, 16) span a longer lever arm than Design~A's (0, 1, 4, 9); the three-point factors, 2.1 and 5.2, overstate the difference (\esm{16}). Under equal absolute errors, then, the neutral point of Design~A gives a directly measured $\Gamma_0$ but no gain in precision on $\Atot$ or $B$, and it carries a condition the charged points do not: the residual offset left after the state-specific floors are subtracted must be the same for the neutral and the charged configurations. Under equal relative per-point errors, $\sigma_j=\rho\,\Gamma_j$, the comparison depends on the floor, since $\Gamma_j=\Gamma_0+\Atot j^2$ and the $j=0$ point of Design~A is pure floor. For the closed-form estimators with no residual floor, $\sigma_A/(\rho\Atot)$ is 1.37 for Design~A and 2.94 for Design~B, so there the neutral point does improve the precision on $\Atot$; at $\Gamma_0=\Atot$ the two are 2.97 and 3.72; and the ordering reverses at $\Gamma_0/\Atot=13/83+6\sqrt{505}/83=1.78$ (\esm{11}, block d). Weighted least squares on all four points moves the reversal to 2.19 (\esm{18}). Neither design is disqualified by conditioning, and the choice should be made on systematics.

\subsection{Ratios insensitive to a common rate scale}\label{si:sec:ratios}

Absolute rate calibration is a demanding systematic in a decoherence measurement, and both designs admit ratios that cancel a common multiplicative rate scale after the separate floor measurements and subtractions. For Design~A define $R_2\equiv(\Gamma_2-\Gamma_0)/[4(\Gamma_1-\Gamma_0)]$ and $R_3\equiv(\Gamma_3-\Gamma_0)/[9(\Gamma_1-\Gamma_0)]$; for Design~B, $U_3\equiv(\Gamma_3-\Gamma_1)/(\Gamma_2-\Gamma_1)$ and $U_4\equiv(\Gamma_4-\Gamma_1)/(\Gamma_2-\Gamma_1)$. With $r\equiv B/\Atot$ and no odd terms, $R_3-1=8r/(1+r)$ and $U_3-8/3=40r/[3(1+5r)]$, while $(R_3-1)/(R_2-1)=8/3$ and $(U_4-5)/(U_3-8/3)=9/2$ for every $r\neq0$ (\esm{06}). The last two do not respond to $B$, and at $r=0$, where both are $0/0$, the difference forms below still hold. They are the null contrasts of Section~\ref{si:sec:designs} in a form independent of that common scale, since exactly
\begin{equation*}
(R_3-1)-\tfrac83(R_2-1)=\frac{\Gamma_3-6\Gamma_2+15\Gamma_1-10\Gamma_0}{9(\Gamma_1-\Gamma_0)},\qquad
(U_4-5)-\tfrac92(U_3-\tfrac83)=\frac{2\Gamma_4-9\Gamma_3+14\Gamma_2-7\Gamma_1}{2(\Gamma_2-\Gamma_1)},
\end{equation*}
and the numerators carry no $B$. They test for odd powers and $q^6$ without an absolute rate scale. The quantities that measure $B$ are $R_3-1$ and $U_3-8/3$, and for Design~B also $U_4-5=60r/(1+5r)$, which uses its outermost point. Read through $R_3$ and $U_3$, the standard deviation of $r$ is $0.168\sigma_\Gamma/\Atot$ from Design~A and $0.0825\sigma_\Gamma/\Atot$ from Design~B for equal absolute per-point errors, $0.177\rho$ and $0.351\rho$ for equal fractional errors $\rho$ without a floor, and $0.307\rho$ and $0.425\rho$ at $\Gamma_0=\Atot$; read through $U_4$, Design~B gives $0.036\sigma_\Gamma/\Atot$, $0.144\rho$ and $0.174\rho$, and so is the more sensitive $B$ diagnostic under all three error models (\esm{07}, block 6). Either way the ratios bound gross contamination at the per-cent level. For the compensated-trap estimates $B/\Atot\sim10^{-6}$--$10^{-5}$, resolving $B$ requires relative precision substantially beyond the percent-level benchmarks considered here (Section~\ref{si:sec:left}).

\subsection{The design constraint that the algebra cannot supply}\label{si:sec:constraint}

For an axial mode confined by a static quadrupole of amplitude $U_{\mathrm{dc}}$, the motional frequency follows the charge, $\omega_z\propto\sqrt{qU_{\mathrm{dc}}/(md^2)}$. A fractional fluctuation of the electrode voltage then produces a frequency fluctuation that dephases the motion as $q^{3/2}$, $q$ or $q^{1/2}$ when the scan holds the spatial separation, the phase-space separation or the momentum kick fixed (\esm{17}, block 3); low-frequency surface noise has likewise been linked to pure dephasing of motional states~\cite{si:Talukdar2016}. More seriously, the rate samples the noise at a moving frequency. With $S_E\propto\omega^{-\alpha}$~\cite{si:Brownnutt2015} and $\omega_z\propto q^{1/2}$, Eq.~\eqref{si:eq:D} gives
\begin{equation}
\Gamma\propto q^{\,2-(\alpha+n)/2},
\label{si:eq:exponent}
\end{equation}
where $n=0$ if the scan holds the spatial branch separation fixed, $n=1$ if it holds the phase-space separation $|\dalc|$ fixed, and $n=2$ if it applies the same momentum kick in every charge state (\esm{20}, block 1). At fixed spatial separation the narrow line of the trajectory filter has a weight independent of $\omega_z$ (\esm{20}, block 2), so the whole law comes from $S_E(\omega_z)$. At $\alpha=1.43$ the exponent is 1.285, 0.785 or 0.285 for $n=0,1,2$; for the free field, $\alpha=-3$, it is 3.5, 3.0 or 2.5. More generally, for a single ion on a narrow-band trajectory, a mode whose frequency goes as $q^k$ gives the exponent $2-k(\alpha+n)$, below 2 when $\alpha+n>0$ and above 2 when $\alpha+n<0$. A superposition made by momentum kicks keeps this exponent only for $\alpha\le2$: the low-frequency part of its filter carries a technical weight that grows as $T^{\alpha-1}\omega_z^{-2}$, against $T\omega_z^{-\alpha}$ for the line. For $\alpha<2$ that part is a correction that falls off with longer holds; at $\alpha=2$ it is twice the line for every hold, so the trajectory is no longer narrow-band, but it scales with $\omega_z$ as the line does and the exponent is unchanged (\esm{07}, block 4); for $\alpha>2$ and holds of many periods it dominates and the exponent tends to $2-k(2+n)$ (\esm{20}, block 2). A radial mode confined by the radio-frequency pseudopotential at fixed drive amplitude has $k=1$ only while the Mathieu parameter $q_M$ (the dimensionless strength of the drive) is small and the corresponding parameter $a_M$ of the static confinement is zero or small compared with $q_M^2/2$ (both are defined below), giving 0.57, $-0.43$ and $-1.43$ at $\alpha=1.43$ (\esm{20}, block 1). At the working point $q_M=0.30$, $a_M=0$ of the example below, $k=1.10$ between $q=1$ and 2, and the exponent at $\alpha=1.43$, $n=0$ is 0.43 rather than 0.57; it lies between 0.23 and 0.58 for $a_M\in[-0.01,0.01]$ (\esm{15}, block d). Near the stability boundary the frequency is not a power of $q$ at all (\esm{15}, block d). The integer-power contrasts used here do not in general cancel a non-integer power, and a contrast that does needs the power to be known, so the designs cannot correct for an unknown one. Even an exactly linear term is not removed: inserting $K_1q$ into Eq.~\eqref{si:eq:model} gives the biases of Table~\ref{si:tab:bias}, $7K_1/6$ and $5K_1/12$ on $\Atot$ for the three-point Designs~A and B, $-K_1/6$ and $-K_1/60$ on $B$, and $3K_1/5$ on Design~B's extrapolated $\Gamma_0$ (\esm{06}, block 7; \esm{11}).

For the freely evolving single-mode scan in this section, the trap voltage is retuned as $U_{\mathrm{dc}}\propto1/q$ so that $\omega_z$ is the same in every charge state. Holding the frequency fixed and matching the signed trajectories through preparation, sensing and closure keeps the trajectory filter of Section~\ref{si:sec:cat} fixed to the precision needed for the rate ratios.

Background-gas collisions add a term that is not an even power of $q$ and is proportional to the pressure, so it can be bounded by repeating one point at a different pressure, which no contrast in $q$ can do (Section~\ref{si:app:collisions}).

Retuning creates a second odd power. At fixed $\omega_z$, a residual static field $E_{\mathrm{dc}}$ displaces the ion by $\delta=qeE_{\mathrm{dc}}/(m\omega_\perp^2)$, and Eq.~\eqref{si:eq:displacement} then puts a cubic term into the rate. The displacement that enters is the one along the surface normal, the only direction that changes $d$, and $\omega_\perp$ is the confinement frequency in that direction, as in Section~\ref{si:sec:left}. For $^{40}$Ca$^{+}$ at 1.066~MHz and $230~\upmu$m, setting $\omega_\perp=\omega_z$, the softest direction, gives the upper bounds $|C_3|/\Asurf=4|\delta(q{=}1)|/d\le 0.094\%$ at $E_{\mathrm{dc}}=1$~V/m and $0.94\%$ at 10~V/m (\esm{07}, block 5), which bound $|C_3|/\Atot$ as well where the surface noise dominates $\Atot$ and are of the same order as the tolerance of Section~\ref{si:sec:errors}; a stiffer surface-normal confinement lowers them by the factor $(\omega_z/\omega_\perp)^2$, which is 0.11 at $\omega_\perp=3\omega_z$ (\esm{15}, block c). The geometry is somewhat larger than that of the 75--150~$\upmu$m cryogenic surface traps whose heating rates have been characterised~\cite{si:Labaziewicz2008}. Stray-field compensation is therefore a requirement of the same standing as frequency matching. Excess micromotion, which the standard compensation methods read~\cite{si:Berkeland1998}, arises when the ion is displaced from the radio-frequency null; in a surface trap the surface normal is a radial direction, so the displacement that enters $C_3$ is one those methods detect. Holding $\omega_\perp$ fixed for that radial direction across the scan needs the radio-frequency retuning described next.

The environment must also be shown not to move with the charge. The electrode voltages change by a factor $q$ across the scan, and the noise they carry need not be invariant: a supply may hold its absolute or its fractional voltage noise, and the filter network and the electrode impedance may depend on the operating point. If any of that happens the model is $\Gamma(q)=\Gz+q^2A(q)+\dots$, with a coefficient $A(q)$ that itself depends on the charge, and such an $A$ cannot be separated from the $q^2$ coupling by a charge scan at any precision. There are three ways to establish the invariance. The supply noise can be injected and its contribution measured at each voltage setting, by the method of Ref.~\cite{si:Sedlacek2018JAP}; $\omega_z$ can be held by a confinement channel that does not carry the dominant noise; or a singly charged logic ion held alone in the trap at each voltage setting can read $S_E$ at the same place through its own heating rate. That ion does not stay at one frequency, however: at the voltages set for charge $q$ it oscillates at $\omega_z/\sqrt{q}$, so its readings separate a dependence on the voltages from one on the frequency only where the noise spectrum at those frequencies is known, or where a second set of electrodes holds its frequency while the voltages are stepped (Section~\ref{si:sec:twoion}).

We connect this environmental-invariance requirement to a reanalysis of the deposited axial heating data of S\"agesser et al.~\cite{si:Sagesser2026}. After grouping records by date and both circuit flags, we retain the groups with the largest number of distinct positions and the largest number of collinear positions near 2.6~MHz (Section~\ref{si:app:public-heating-calibration}). For the fixed source ion, $f_b\dot{\bar n}_b/(f_a\dot{\bar n}_a)$ is the axial electric-field-noise spectral-density ratio at the two recorded frequencies, where $f_a,f_b$ are the motional frequencies and $\dot{\bar n}_a,\dot{\bar n}_b$ the heating rates. The observations motivate tracking position, mode frequency, circuit state and measurement time during a charge-state comparison. These Penning-trap measurements do not isolate a position-only effect or measure charge-state decoherence, and their numerical ratios are not transferred to the radio-frequency trap proposed here.

The same noise also enters through the confinement itself. A voltage fluctuation modulates the motional frequency, and low-frequency noise on that frequency dephases a motional superposition without heating the ion. After the retuning $U_{\mathrm{dc}}\propto1/q$, a supply that holds its absolute voltage noise gives a dephasing rate proportional to $q^2$ to leading order in the frequency noise, and so does field-gradient noise from the electrode surfaces, which does not depend on the charge; a supply that holds its fractional noise gives a charge-independent term that $\Gamma_0$ absorbs (\esm{17}, block 3). The $q^2$ part is a second-order term of a coupling linear in $q$, as Section~\ref{si:sec:degeneracy} requires, so it enters $\Atot$ and no contrast removes it. That leading order holds while the phase $\phi$ that the noise imprints on the superposition, a rotation of the motion in phase space rather than the branch phase $\varphi$ of Section~\ref{si:sec:master}, stays small, $|\dalc|^2\langle\phi^2\rangle\ll1$; beyond it, slow noise gives a loss whose exponent is no longer proportional to the noise variance and so carries higher powers of $q$, a negative $q^4$ term among them. Heating rates, including that of a logic ion, read the noise at the motional frequency and do not reveal it; it has to be bounded by measuring the motional coherence at each voltage setting, for example with a motional Ramsey sequence.

The radial confinement has to be retuned too. In a linear Paul trap of drive frequency $\Omega$ and distance $r_0$ from the axis to the electrodes~\cite{si:Paul1990}, the stability of the radial motion is governed by the Mathieu parameter $q_M=2qeV_{\mathrm{rf}}/(mr_0^2\Omega^2)$, the dimensionless strength of the radio-frequency drive, which grows with the charge at fixed drive amplitude $V_{\mathrm{rf}}$; the first stability boundary at $a_M=0$, where $a_M$ is the corresponding parameter of the static confinement, lies at $q_M=0.908$~\cite{si:Pearson2006}. A trap operated at $q_M=0.30$ for $q=1$ reaches 0.90 at $q=3$ and 1.20 at $q=4$, outside the stability region (Section~\ref{si:app:radial} gives the exact radial frequencies and the boundary for $a_M\neq0$). The remedy is the same law on the other electrode: $V_{\mathrm{rf}}\propto1/q$ holds $q_M$, the radial frequency and the trap depth in energy units fixed (\esm{15}). This second retuning is required: at fixed $V_{\mathrm{rf}}$ the ion leaves the first stability region by $q=4$ whenever $q_M(1)>0.227$ ($a_M=0$), as it does from $q_M=0.30$, and below that threshold the radial frequency still changes between $q=1$ and 4, by a factor of 4.0 at $q_M(1)=0.05$ and 4.8 at 0.20 (\esm{15}, block f). In a two-ion crystal this retuning holds only the scanned ion's $q_M$, and the transverse stability of the crystal as a whole is a further requirement (Section~\ref{si:app:radial}).

Which compensation protocol is used has to be stated, since $B$ depends on it. Nulling the micromotion nulls the total static force, which contains both the stray-field and the image-charge terms. Compensating once at $q=1$ and then stepping the charge leaves a residual offset $bq(q-1)$, so the image term survives with a $q^2-q$ signature; compensating in every charge state leaves a state-specific residual that is not a polynomial in $q$ and biases the fitted values instead of defining a $B$ of its own. At a residual field of 0.1~V/m the stray contamination falls to $|C_3|/\Asurf=9.4\times10^{-5}$ and $B_{\mathrm{stray}}/\Asurf=5.5\times10^{-9}$ (\esm{08}, E6).

A related limitation has no fix inside the design. A channel whose $q$-dependence is not a power, of which the induced-dipole coupling is the example, lies outside the span annihilated by any finite contrast. A null contrast that comes out zero is evidence against a $q^6$ term once the odd terms are bounded; it is not evidence that the model is complete. Table~\ref{si:tab:protocol} collects what a scan has to measure and control.

\begin{table}[!htbp]
\centering
\caption{Measurement and control requirements for the supporting narrow-band charge-state designs, with their derivations; $\varepsilon$ is the tolerated fractional bias on $\Atot$.}
\label{si:tab:protocol}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.56\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}@{}}
\toprule
step & requirement & where\\
\midrule
charge states & Design~B, $q=1,\dots,4$; Design~A, $q=0,\dots,3$, only with a neutral configuration on a matched trajectory & Section~\ref{si:sec:designs}\\
floors $\Gz$ & measured in every charge state (magnetic dephasing, spontaneous decay, preparation and readout) and interleaved with the scan; a floor error on one point enters $\Atot$ with a weight of up to 0.46 (Design~A) or 0.26 (Design~B) in the four-point fit; in a two-ion crystal, measured through the logic ion on the mode used, whose logic-ion share changes with $q$ & Sections~\ref{si:sec:designs}, \ref{si:sec:twoion}\\
motional frequency & $\omega_z$ held fixed by $U_{\mathrm{dc}}\propto1/q$; in a crystal, the frequency of the mode used & Sections~\ref{si:sec:constraint}, \ref{si:sec:twoion}\\
radial stability & $q_M$ held fixed by $V_{\mathrm{rf}}\propto1/q$; in a two-ion crystal, the whole crystal transversely stable in every charge state & Section~\ref{si:sec:constraint}, Section~\ref{si:app:radial}\\
stray field & one compensation common to the scan, with $|C_3|/\Atot<0.54\%$ for a single ion (Design~B, four-point fit, $\varepsilon=1\%$); for the two-ion crystal of Section~\ref{si:sec:twoion}, which the residual field tilts, a residual field across the axis below about 15~V/m at a pseudopotential-to-mode frequency ratio of 6 in the reference geometry with an axially symmetric static quadrupole, away from the ratios at which a transverse mode crosses the mode used & Sections~\ref{si:sec:left}, \ref{si:sec:errors}, \ref{si:sec:twoion}\\
environment & noise shown not to move with the electrode voltages: injected supply noise at each setting, a confinement channel free of the dominant noise, or the heating of a lone logic ion, whose frequency changes from setting to setting; motional coherence at each setting, since heating does not reveal voltage-noise dephasing & Section~\ref{si:sec:constraint}\\
background gas & one point repeated at a different pressure & Section~\ref{si:app:collisions}\\
fit & least squares on $(1,q^2,q^4)$ for a single ion and, for a crystal, on the mode-projected floor, uniform-field and $q^4$ columns with the residual-field column held to a tolerance, weighted by the inverse variances when the per-point errors differ; the null contrast is the residual & Sections~\ref{si:sec:errors}, \ref{si:sec:twoion}\\
common-scale-independent checks & $(R_3-1)-\tfrac83(R_2-1)=0$ or $(U_4-5)-\tfrac92(U_3-\tfrac83)=0$ & Section~\ref{si:sec:ratios}\\
two-ion readout & field noise and displacements entering through their projections on the mode used (the uniform field through the effective charge); noise at the mode frequencies read with the logic ion alone, once the environment is shown not to move with the voltages; the noise correlation between the two ions at the spacings used, or a bound on it; transverse frequencies measured for the displacement columns & Section~\ref{si:sec:twoion}\\
\bottomrule
\end{tabular}
\end{table}

\section{The trajectory enters through a filter function}\label{si:sec:trajectory}\label{si:sec:cat}

The trajectory of the superposition enters every rate through its filter $|\Delta\tilde{x}_T(\omega)|^2$ (Section~\ref{si:sec:master}). The natural starting point for a charged superposition is the closed-form soft-photon result of Ref.~\cite{si:Manshouri2025} for a path of straight segments, $\chi=(2\alpha_{\mathrm{fs}}q^2/\pi)(\Delta v/c)^2\ln\Lambda$, with $\alpha_{\mathrm{fs}}$ the fine-structure constant, $\ln\Lambda$ a logarithm of the frequency range the path covers and $\Delta v$ the relative velocity of the two branches, on the reading explained in Section~\ref{si:sec:dv}. Section~\ref{si:app:straight} also sets out its validity conditions and where its cutoff lies.

A trapped ion held in a superposition does not move on straight segments. Its branch separation oscillates, $\Delta x(t)=\Delta x_{\max}\cos(\omega_zt+\phi_0)$ with a constant phase $\phi_0$, so the trajectory filter is a narrow line at $\omega_z$ whose weight grows linearly with $T$ (at fixed $\Delta x_{\max}$ it is $\Delta x_{\max}^2T/4$; \esm{20}, block 2), plus a broadband tail and, below $\omega_z$, a low-frequency part from the finite-duration kicks that create and recombine the superposition (Section~\ref{si:sec:samefreq}). Only the tail has the logarithmic form of Section~\ref{si:sec:dv}. Inserting the oscillating filter into Eq.~\eqref{si:eq:D} with the free-space spectral density gives
\begin{equation}
\Gamma_{\mathrm{free}}=\tfrac12\gamma_{\mathrm{rad}}|\dalc|^2,\qquad \gamma_{\mathrm{rad}}=\frac{q^2e^2\omega_z^2}{6\pi\varepsilon_0mc^3},
\label{si:eq:cat}
\end{equation}
with $|\dalc|$ the phase-space separation of the two branches, $|\dalc|^2=\Delta x_{\max}^2m\omega_z/(2\hbar)$, and $\gamma_{\mathrm{rad}}$ the classical radiation damping rate of an oscillating charge. Two independent routes agree on Eq.~\eqref{si:eq:cat} exactly, Eq.~\eqref{si:eq:D} with the free-space spectral density and a direct Larmor calculation (\esm{02}, check V4). For a classical technical noise the same Eq.~\eqref{si:eq:D} gives the heating-rate relation $\Gamma=\dot{n}|\dalc|^2$ (same check); the free field at zero temperature does not heat the ion, and the rate is then the mean of the up and down rates, $\Gamma=\tfrac12(\gamma_\uparrow+\gamma_\downarrow)|\dalc|^2$ with $\gamma_\uparrow=0$ and $\gamma_\downarrow=\gamma_{\mathrm{rad}}$ (Section~\ref{si:sec:numbers}). Equation~\eqref{si:eq:cat} also places the engineered-reservoir experiment discussed in Section~\ref{si:sec:channels} within this framework: that experiment varied the phase-space separation at fixed charge, measuring the $|\dalc|^2$ factor. The charge dependence in Eq.~\eqref{si:eq:cat} sits in $\gamma_{\mathrm{rad}}$.

For a $^{40}$Ca$^{+}$ cat state, a superposition of two coherent states of the ion's motion, with a $1~\upmu$m branch separation at $\omega_z/2\pi=1$~MHz, a phase-space separation of $|\dalc|=44.5$, Eq.~\eqref{si:eq:cat} gives $\Gamma_{\mathrm{free}}=3.36\times10^{-12}$~s$^{-1}$ (\esm{02}). The straight-line formula with $\Delta v=\omega_z\Delta x_{\max}=6.3$~m/s (\esm{02}), its frequency cutoff at $m_ec^2/\hbar$, the rest-mass frequency of an electron of mass $m_e$, and its time of maximal separation $t_f$ set to the whole hold time (Section~\ref{si:app:straight}) returns $9.9\times10^{-17}$~s$^{-1}$ for a 1~s hold. Both choices make the straight-line value as large as it can be for a kick that can actually be made: the cutoff is set by the trajectory, at $1/\tau$ for a kick of duration $\tau$, and any such kick lasts far longer than $\hbar/(m_ec^2)=1.3\times10^{-21}$~s (Section~\ref{si:sec:cutoff}). The resulting gap of $3.37\times10^{4}$ is therefore a lower bound. The gap shrinks as the hold time is shortened, since the cat exponent grows linearly with $T$ while the straight-line one grows only through $\ln\Lambda$: at the 1.4~ms that the technical noise of the reference scenario permits for this separation (below), a straight-line result applied to a trapped ion understates the free-field term by a factor of at least 50 over the $1\sigma$ range of the measured heating rate (56 at its central value). This takes the noise measured at 1.066~MHz unchanged at the 1~MHz of the cat; scaling it to 1~MHz as $\omega^{-\alpha}$ lowers the bound to 47 for $\alpha=1$ and to 45 for $\alpha=1.43$. The straight-line result can overstate the free-field term only for holds shorter than about 23~$\upmu$s (\esm{20}, block 3).

This superposition is hypothetical; the closest demonstrated capabilities are these. Coherent-state cats of a trapped ion have been made with ultrafast spin-dependent momentum kicks, each built from trains of picosecond pulses, reaching separations of order a hundred photon recoil momenta~\cite{si:Johnson2017}; motional coherence times of 0.4--0.84~s have been reported for Fock-state superpositions with $\Delta n\le2$ in a Penning trap~\cite{si:Jarlaud2021}. The reference calculation asks whether such separation and coherence can be achieved together. Against the technical noise of the reference scenario (Section~\ref{si:sec:left}), the $1~\upmu$m cat loses contrast in 1.4~ms (\esm{04}), so a ($1~\upmu$m, 1~s) pair is not jointly realisable. The results below do not depend on that pair, for the reason given in Section~\ref{si:sec:samefreq}.

\section{The spectral criterion}\label{si:sec:spectral}

Under the fixed-trajectory single-ion assumptions of Section~\ref{si:sec:degeneracy}, the charge axis alone cannot separate the free-field and technical contributions. We next compare the other control axes considered here and the size of the two contributions. The criterion is spectral: an axis separates the two terms only if they respond to it differently, and along the frequency axis they do, since the free-field spectral density rises as $\omega^3$ while no measured technical one rises as fast, so the comparison is between the two spectral densities at the frequencies the trajectory samples.

\subsection{Signal and background sit at the same frequencies}\label{si:sec:samefreq}

The free-field term and the technical terms are evaluated with the same filter, so the ratio of the free-field term to the sum $A_{\mathrm{tech}}$ of the technical ones is
\begin{equation}
\frac{\Afree}{A_{\mathrm{tech}}}=\frac{\int d\omega\,\Sfree(\omega)|\Delta\tilde{x}(\omega)|^2}{\int d\omega\,\Stech(\omega)|\Delta\tilde{x}(\omega)|^2}.
\label{si:eq:ratio}
\end{equation}
For a narrow-band trajectory, one whose filter has all its weight at $\omega_z$, this collapses to the ratio of the two spectral densities at that frequency, $\Sfree(\omega_z)/\Stech(\omega_z)$, and charge, mass, superposition size and hold time all cancel. At fixed spectral content, increasing the charge or enlarging the superposition changes signal and background in the same proportion. A signal-to-background ratio and a signal-times-coherence-time product are then the same number whenever the coherence window is itself set by the background (\esm{04}, block 5).

How close a real trajectory comes to that limit depends on the trajectory and on the technical spectrum. A superposition made by a momentum kick of finite duration $\tau$, and recombined by the opposite kick a whole number of periods later, has $\Delta x(t)=\Delta x_{\max}\sin(\omega_zt)$ between the kicks. Its filter has three parts: the narrow line at $\omega_z$, whose weight grows with the hold; a tail from the two velocity steps $\Delta v=\omega_z\Delta x_{\max}$, which falls as $\omega^{-4}$ above $\omega_z$, rolls off above $1/\tau$, and is the straight-line (bremsstrahlung) term of Section~\ref{si:sec:cat}; and a low-frequency part below $\omega_z$, which falls as $\omega^2$ below $1/T$. Each integral of Eq.~\eqref{si:eq:ratio} departs from its narrow-band value, the spectral density at $\omega_z$ times the total weight of the filter, through the parts away from the line. The free-field integral gains the tail, which grows as $\ln(1/\omega_z\tau)$ while the line grows as $\omega_zT$: for holds of 13 to 441 periods at 4.41~MHz with kicks of 1 and 10~ns it exceeds its narrow-band value by 0.08 to 6.2\%, and for a single period with 1~ps kicks it is 3.2 times that value. The technical integral equals its narrow-band value for white noise, $\alpha=0$, and gains the low-frequency part when its spectrum falls with frequency: over the same holds it exceeds that value by up to 7.0\% at $\alpha=1$ and is 3.0 times it at $\alpha=2$ (\esm{07}, block 4).

If each integral is written as its narrow-band value times a factor, the ratio of Eq.~\eqref{si:eq:ratio}, evaluated with the exact Fourier transform of this trajectory, is the narrow-band ratio times the free-field factor divided by the technical one. At $\alpha=1$ the two factors stay close: over these holds the ratio stays within 4.1\% of the narrow-band value, does not change when the frequency at which the integrals are cut off is raised eightfold, and across motional frequencies of 0.5 to 20~MHz follows the narrow-band law $\omega^{3+\alpha}$. For steeper spectra the technical factor wins and the ratio falls, to 0.816--0.965 of the narrow-band value at $\alpha=1.43$ and 0.332--0.354 at $\alpha=2$; for $2<\alpha<3$ the technical factor grows with the hold, as $(\omega_zT)^{\alpha-2}$, and for $\alpha\ge3$ a power law continued to zero frequency would make the technical integral diverge, so that the ratio depends on how the noise flattens at low frequency. For these holds and kicks of 1 and 10~ns the free-field factor wins for $\alpha\le0.5$, where the ratio rises by at most 7.1\%, and the two factors balance at an exponent between 0.60 and 0.96, set by the hold and the kick duration (\esm{07}, block 4). Even a single-period hold with 1~ps kicks puts the ratio at only 1.07 to 3.56 times the narrow-band value for $-1\le\alpha\le2$, and shorter kicks raise it only logarithmically (\esm{07}, block 4). Shortening the kick therefore does not move the comparison by orders of magnitude for any reported exponent; raising the motional frequency does, since the narrow-band value grows as $\omega_z^{3+\alpha}$.

A trajectory that outruns the harmonic motion, such as a push--stop displacement that reaches $\Delta x_{\max}$ within $\tau$, does put weight at high frequency, most of it above $1/\tau$. For a 100~$\upmu$s hold and 1~ns steps at $\alpha=1$ it raises the ratio by a factor of 4.73 to 7.21 as the cutoff of the integrals goes from 2 to 16~GHz, but each of its steps needs an impulse $1/(\omega_z\tau)$ times that of the single kick that gives the same amplitude, 36 at 1~ns and 4.41~MHz (\esm{07}, block 4). The reference result for the technical channel, Eq.~(74) of Ref.~\cite{si:Martinetz2022}, also carries the condition $|R_0|\gg|\Delta R|$, with $R_0$ the particle's position measured from the surface, and the same work notes that a spatially extended superposition probes non-local noise correlations; the size cancellation used here is a local-limit result, applied in the reference geometry at branch separations much smaller than the ion--electrode distance.

All of this concerns a mode confined by a static potential, such as the axial mode used throughout, whose branch separation oscillates at the single frequency $\omega_z$. A mode confined by the radio-frequency pseudopotential also carries micromotion. Its Floquet solution, the exact solution of the periodically driven motion, has lines at $|\beta_F+2\ell|\Omega/2$ for integer $\ell$, with $\beta_F$ its characteristic exponent and $\Omega$ the drive frequency, and over a hold of many periods each line enters Eq.~\eqref{si:eq:ratio} with its weight. Since the free-field density rises as $\omega^3$, the sidebands near $\Omega$ make the free-field factor 9.96 at $q_M=0.30$, while the technical factor, with the same power law continued to $\Omega$, is 0.989 at $\alpha=1$ and 0.988 at $\alpha=1.43$; the ratio therefore exceeds the narrow-band value of the line at the secular (motional) frequency by a factor of 10.07 and 10.08, approaching $1+2\sqrt2/q_M$ at small $q_M$ (\esm{15}, block e). Noise of the drive itself near $\Omega$, which these sidebands would also sample, is not modelled here and would add to the technical side. For such a mode the ratio of the rates is therefore not the ratio of the spectral densities at the secular frequency, and the drive frequency relative to the secular one is a further lever, limited by that drive noise; the comparison of spectral densities in Section~\ref{si:sec:numbers} is unaffected.

\subsection{The numbers}\label{si:sec:numbers}

The free-space spectral density is $\Sfree(\omega)=[\hbar\omega^3/(3\pi\varepsilon_0c^3)]\coth(\hbar\omega/2k_B\Theta)$ at temperature $\Theta$, normalised by the spontaneous-emission rate and checked against the Rayleigh--Jeans blackbody variance in the classical limit (\esm{02}, check V3). We evaluate it at zero temperature, so that the quantity compared is the zero-point part. The convention matters: at the 4.5~K of the trap whose noise is used below, the thermal factor $\coth(\hbar\omega/2k_B\Theta)$ is $4.3\times10^4$ at 4.41~MHz, so a comparison with the free-space field at the trap's own temperature gives a number more than four orders of magnitude larger (\esm{07}, block 2). Three objects share the symbol $S_E$ and coincide only in the classical limit: the absorption side, the emission side, and their mean, the symmetrised density. A measured heating rate inverts to the absorption side; the zero-point expression above is the symmetrised density, whose absorption side vanishes. A coherent-state superposition is decohered by the mean of the up and down rates, the symmetrised density, so the comparison below is like with like; it is legitimate for the measured noise since $k_B\Theta/\hbar\omega$ is $2.0\times10^5$ for the 10~K trap at 1.066~MHz and $2.1\times10^4$ at 4.5~K and 4.41~MHz (\esm{12}).

The technical noise is taken from measured heating rates. The lowest in-situ electric-field noise we have found reported for a radio-frequency ion trap, when each value is taken at the frequency at which it was measured, is $S_E=3.5(3)\times10^{-16}$~V$^2$m$^{-2}$Hz$^{-1}$ at 4.41~MHz, for a mode of a $^{9}$Be$^{+}$--Ar$^{13+}$ crystal~\cite{si:King2021}, in the cryogenic trap of Ref.~\cite{si:Leopold2019}, which has a 0.9~mm ion--electrode distance and a cold stage at 4.5~K. That value is the field noise that would cause the observed heating of a mode dominated by the Ar$^{13+}$ ion, obtained through the relation that the heating rate grows as the square of the charge (Section~\ref{si:sec:hci}), the scaling a charge scan would test, and on the assumption, stated with it, that the heating comes from noise at the mode frequency rather than through micromotion sidebands at the drive frequency $\Omega$ and at $\Omega$ plus or minus the mode frequency~\cite{si:King2021}; the mode is a radial one, for which Section~\ref{si:sec:samefreq} shows that such sidebands enter. A value measured directly with a singly charged ion, $5.2(11)\times10^{-16}$~V$^2$m$^{-2}$Hz$^{-1}$ at 1.51~MHz, comes from a $^{40}$Ca$^{+}$ ion $225~\upmu$m above a surface trap at 12~K~\cite{si:Lakhmanskiy2019}. The conversion from heating rate to $S_E$ carries the argument, so it is checked against values quoted by two groups for two species in two traps: it returns $4.39\times10^{-15}$~V$^2$m$^{-2}$Hz$^{-1}$ where Ref.~\cite{si:Niedermayr2014} quotes $4.4\times10^{-15}$ for its trap~\#1, and $3.55\times10^{-15}$ where Ref.~\cite{si:Leopold2019} quotes $3.6(2)\times10^{-15}$ for a $^{9}$Be$^{+}$ axial mode (\esm{03}, check CAL). At 4.41~MHz the zero-point value is $\Sfree=9.98\times10^{-28}$~V$^2$m$^{-2}$Hz$^{-1}$, so
\begin{equation*}
\Sfree/\Stech=2.9\times10^{-12} .
\end{equation*}
With the directly measured value of Ref.~\cite{si:Lakhmanskiy2019} as the anchor instead, the ratio is $7.7\times10^{-14}$ (\esm{07}, block 9). Penning traps reach lower noise: for a single antiproton in a cryogenic Penning trap the field noise at 17.845~MHz is below $7.5(3.4)\times10^{-20}$~V$^2$m$^{-2}$Hz$^{-1}$~\cite{si:Borchert2019}, so the ratio of the zero-point density to it is at least $8.8\times10^{-7}$ at the quoted bound and at least $6\times10^{-7}$ if the bound is raised by its quoted uncertainty (\esm{07}, block 9). The apparatus requirements of Section~\ref{si:sec:constraint} are written for radio-frequency traps, and the comparison below is made there. For comparison, the free-space blackbody field at 300~K is $2.83\times10^{-21}$~V$^2$m$^{-2}$Hz$^{-1}$ at 4.41~MHz, five orders of magnitude below the 4.41~MHz value (\esm{10}): the near-field noise of the electrodes dominates both the zero-point and the free-space thermal field, and a charge scan would be measuring it.

The zero-point density, and with it the ratio $2.9\times10^{-12}$, is a reference value. At 4.41~MHz the free-space wavelength is 68~m (\esm{07}, block 2) while the trap is of order a millimetre, so neither the zero-point nor the thermal free-space density describes the field at the ion: the mode structure is set by the electrodes, and the boundary contribution can raise or lower it (Section~\ref{si:sec:degeneracy}). The cavity suppression of the single-electron cyclotron (Section~\ref{si:sec:wins}) is that effect at a frequency where it can be seen. A boundary-corrected free-field term requires the trap's own mode structure, which we have not computed.

\subsection{Where the free field wins}\label{si:sec:wins}

The free-field density grows as $\omega^3$. If the field noise measured in traps fell as $\omega^{-\alpha}$, the two would cross, and the crossing frequency would be the design target. Existing data do not license that extrapolation. The compilation from which a frequency scaling would have to come fits $S_E\propto\omega^{-\alpha}d^{-\beta}\Theta^{\gamma}$ and cautions that the ansatz has no a priori justification, that the exponents are local scaling coefficients, and that no overall frequency-scaling law holds for all systems~\cite{si:Brownnutt2015}. The local exponents it reports include 0.57(3), 0.93(6), 1.43(1) and about 1.5, one trap at $\alpha=4.0(8)$, another that changed from $\alpha\approx0$ to $\alpha=6.0(2)$, and a heating rate independent of the trap frequency that would require $S_E\propto\omega$, that is $\alpha=-1$~\cite{si:Brownnutt2015}. A trap with movable electrodes gave a heating rate falling as $\omega_z^{-1.8\pm0.2}$, that is $\alpha=0.8(2)$~\cite{si:Deslauriers2006}; a microscopic model of adsorbate-induced noise predicts a $1/f$ regime rather than one power~\cite{si:SafaviNaini2011}; a surface trap showed $\alpha\approx1$ with a decrease of 0.12(3) between room temperature and about 480~K~\cite{si:Noel2019}; and niobium traps at room temperature showed heating rates falling as $f^{-2.4}$, so $\alpha\approx1.4$, a scaling unchanged by an ion-milling treatment that did change the temperature dependence~\cite{si:Sedlacek2018PRA}. In the trap of the highly charged ion platform discussed in Section~\ref{si:sec:platforms}, a radial heating rate in quanta per second was independent of the secular (motional) frequency between 1.9 and 3.2~MHz; its authors note that noise with an $f^{1}$ spectrum or a residual uncompensated radio-frequency field at the ion could explain this, and for the axial mode of the same trap they find indications that the heating is also limited by radio-frequency drive noise~\cite{si:Leopold2019}.

Anchoring the technical curve at the lowest value of Section~\ref{si:sec:numbers} and scanning $\alpha$ over the reported range gives a crossing that moves from 85~MHz at $\alpha=6$ to 2.6~THz at $\alpha=-1$, across 4.5 decades (\esm{07}, block 3; Fig.~\ref{si:fig:spectral}); anchored at the directly measured value of Ref.~\cite{si:Lakhmanskiy2019} it moves from 43~MHz to 5.4~THz (\esm{07}, block 9). These crossings compare the two spectral densities at one frequency, as for a narrow-band trajectory. For a superposition made by nanosecond momentum kicks and held for many periods, a technical spectrum steeper than $\omega^{-1}$ makes the ratio of the rates smaller than that of the densities, so the free field would dominate only above the crossing, by a margin that grows with the hold for $2<\alpha<3$ and for $\alpha\ge3$ depends on how the noise flattens at low frequency (Section~\ref{si:sec:samefreq}). Two further facts make the extrapolation unavailable. The quasi-static treatment of the technical channel holds while the wavelength is large compared with the electrode structure; the wavelength falls to 3~mm at 100~GHz, the scale of millimetre electrodes, so in the upper part of the range both sides of the comparison leave their models at once (\esm{07}, block 3). And a resistive environment contributes white Johnson noise, which adds to the technical spectrum and so pushes the crossing up: no crossing can lie below the frequency at which the free field reaches the white level. For $1~\Omega$ at $230~\upmu$m and 300~K that level is $3.1\times10^{-13}$~V$^2$m$^{-2}$Hz$^{-1}$, which the free-field curve reaches at 300~GHz. We do not use it as a bound, since every measured value in Fig.~\ref{si:fig:spectral} sits below it, by 1.9 to 3.0 decades at this distance and by 0.75 to 2.8 decades when the estimate is evaluated at each trap's own electrode distance (\esm{07}, block 3): a room-temperature resistive estimate does not describe cryogenic traps. That some white noise level exists, and so pushes the crossing up, is established; its value in a cryogenic trap at gigahertz frequencies has not been measured.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{Fig1}
\caption{The comparison on which the spectral criterion turns. The free-space zero-point field spectral density is the solid line of slope 3 and involves no fitting. Every in-situ trap field-noise point used here lies between 1.0 and 4.6~MHz: five values from four experiments~\cite{si:Niedermayr2014,si:Leopold2019,si:Lakhmanskiy2019,si:King2021}. The shaded fan is the family of power laws through the lowest of them over the range of exponents the literature reports; its width shows that the frequency at which the curves cross is unconstrained across four and a half decades. The dashed line is a room-temperature resistive estimate for a 230~$\upmu$m electrode distance, shown because an approximately white Johnson component would push the crossing up to at least the frequency where the free field reaches it; the measured values sit 0.75 to 3.0 decades below it, depending on the distance at which it is evaluated (Section~\ref{si:sec:wins}), so this estimate does not describe them and is not used as a bound. The star is the free-space zero-point density at the 150~GHz cyclotron frequency of a single electron in a Penning trap, a different platform; there the comparison is between damping rates, and the observed damping is that of free space modified by the trap cavity (Section~\ref{si:sec:wins}). The fan does not apply to it. The Matplotlib figure script is in \texttt{ESM\_1.zip}.}
\label{si:fig:spectral}
\end{figure}

Existing measurements therefore do not determine the frequency at which the free field wins, and this makes item~2 of the requirements in Section~\ref{si:sec:requirements} a precondition: without in-situ trap field noise measured well beyond the present range, the design target for a free-field identification cannot be stated. The measured values used here all lie between 1.0 and 4.6~MHz (Fig.~\ref{si:fig:spectral}). Frequency-resolved measurements, from which an exponent could be read, extend further, to about 17~MHz for one trap of Ref.~\cite{si:Turchette2000} (its Fig.~5); the values collected in Ref.~\cite{si:Brownnutt2015} span 0.1--20~MHz. Neither reaches the gigahertz band the comparison needs. A trapped ion has detected applied radio-frequency fields in situ over a wider range, from 100~kHz to 1~GHz, with an electric-field sensitivity of 66(13)~mV\,m$^{-1}$\,Hz$^{-1/2}$ at 82~MHz~\cite{si:Wu2025}; as a spectral density that is about $1.2\times10^{13}$ times the lowest trap noise used here (\esm{07}, block 9), so such sensing does not yet reach the level of trap noise.

One charged-particle motional system sits high enough in frequency for the free field to win outright: a single electron in a Penning trap, whose cyclotron motion at about 150~GHz in a 5.36~T field is damped radiatively, with the damping controlled by the cavity formed by the electrodes. Measured lifetimes of 3.4(1)~s and up to 16~s correspond to suppression factors of 38 and 180 relative to the free-space rate~\cite[Sec.~III~H]{si:Hanneke2011}, following the first observation of inhibited emission of this motion~\cite{si:Gabrielse1985}. The free-space reference rate, 1/(89~ms), follows from the published expression~\cite[Eq.~(21)]{si:Hanneke2011}, whose prefactor is exactly twice the one-dimensional $\gamma_{\mathrm{rad}}$ of Eq.~\eqref{si:eq:cat}, the factor 2 being the difference between circular and linear motion; our evaluation gives 89.8~ms, within 1\% (\esm{03}, R4). Radiative damping dominates there, while the corresponding contribution is negligible at the megahertz frequencies of ion traps.

\subsection{The other axes}\label{si:sec:axes}

An additional control axis separates the free-field term from the technical terms only if the two respond to it differently. Table~\ref{si:tab:axes} collects the responses (\esm{03}, R5; \esm{07}, block 7; \esm{19}). The distance axis has been used in this way for free electrons, where contrast loss measured at several beam separations, surface distances and conductivities ruled out three of four decoherence models~\cite{si:Kerker2020}.

\begin{table}[!htbp]
\centering
\caption{The charge baseline and the alternative control axes, and what each would have to deliver to separate the free-field term from the technical one. Among the controls and spectral models considered, only the frequency axis both separates the two and has a lever arm that grows within apparatus scales (\esm{03}, R5; \esm{07}, block 7; \esm{19}).}
\label{si:tab:axes}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.19\linewidth}>{\raggedright\arraybackslash}p{0.16\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}@{}}
\toprule
axis & free-field term & technical term & separates? & lever arm required\\
\midrule
charge $q$ & $q^2$ & $q^2$ & no & ---\\
superposition size at fixed spectrum & filter & same filter & no & ---\\
kick duration and hold time & line at $\omega_z$, low-frequency part, $\omega^{-4}$ tail & same filter & in principle & none that grows; for kicks of 1~ps or longer neither raises the ratio above a few times its narrow-band value (Section~\ref{si:sec:samefreq})\\
frequency $\omega$ & $\omega^3$ & no universal law & in principle & frequency unknown (Section~\ref{si:sec:wins})\\
distance to surface $d$ & boundary-dependent; free-space far from structures & $\sim d^{-4}$ & in principle & 0.43--0.83~m; needs a boundary model\\
environment temperature & $\coth(\hbar\omega/2k_B\Theta)$ & mechanism-dependent & only within a technical-noise model & 94~GHz at 4.5~K; 2.1~GHz at 100~mK\\
injected calibrated noise & calibrates the filter & same & no & ---\\
mass $m$ & equal for $q^2$ channels & equal & no (yes for $q^4$) & ---\\
spatial correlation (common vs differential mode) & common to $1.4\times10^{-14}$ & decorrelates on the scale $d$ & in principle & none; the differential mode suppresses the free field harder\\
mode direction & isotropic & anisotropic & in principle & none; the shift is below the free-field fraction\\
coupling switched suddenly (laser-induced dipole) & responds & not evaluated here & proposed, on a different object~\cite{si:Gundhi2025} & a polarisable neutral in an interferometer\\
\bottomrule
\end{tabular}
\end{table}

Under the assumed $S_E^{\mathrm{surface}}\propto d^{-4}$ scaling, suppressing the surface term to the zero-point reference needs an ion--electrode distance of 0.69~m when the noise of Ref.~\cite{si:King2021} is paired with the 0.9~mm of the same trap~\cite{si:Leopold2019}, 0.83~m for trap~\#5 of Ref.~\cite{si:Niedermayr2014} with its own $230~\upmu$m, and 0.43~m for the trap of Ref.~\cite{si:Lakhmanskiy2019} with its $225~\upmu$m (\esm{07}, block 7). Each figure pairs a measured noise value with the geometry of the trap that measured it, ignores the boundary dependence of the radiative term itself, and lies far outside the trap geometries used in this comparison. The temperature axis is not independent of the frequency axis: it becomes available only once $\hbar\omega\gtrsim k_B\Theta$, which is 94~GHz at the 4.5~K of the trap with the lowest reported noise, 208~GHz at the 10~K of Ref.~\cite{si:Niedermayr2014}, and still 2.1~GHz at 100~mK (\esm{07}, block 7). Injected noise calibrates the filter and the response but cannot identify the channel.

Two further axes respond differently to the two channels but give no lever arm. A two-ion crystal splits the motion into a common and a differential mode, and the two channels weight them differently. In the reference scenario two $^{40}$Ca$^{+}$ ions at 1.066~MHz sit $5.4~\upmu$m apart, 230~$\upmu$m from the electrodes, and the free-space wavelength is 281~m, so the free field is common across the crystal to within $(2\pi\Delta z/\lambda)^2=1.4\times10^{-14}$, while surface noise decorrelates on the scale of the ion--electrode distance and is therefore nearly common as well. The differential mode then suppresses both channels; where the surface field does decorrelate, it suppresses the free field far more than the surface term and so lowers the free-field fraction. Taking the difference of the common and the differential mode instead does not help: that difference still has to resolve the free-field fraction, $5.8\times10^{-15}$ in this scenario. Mode direction meets the same limit: surface noise is anisotropic and the free field is isotropic, so a measured anisotropy does carry the mixture, but shifted by less than the free-field fraction (\esm{19}).

Gundhi and Ulbricht take a different route, on a different object. Since the charge of an elementary particle is fixed, they switch a laser-induced dipole moment of a polarisable molecule on and off, so that the zero-point field cannot adjust to the particle's position, and compute the resulting decoherence for a molecular matter-wave interferometer between conducting plates~\cite{si:Gundhi2025}. That proposal and the present analysis approach the same channel from opposite ends, so the limits found in Section~\ref{si:sec:wins} apply to the charge route and leave the switching route open. The switching axis, in turn, is not available to the designs of Section~\ref{si:sec:identifies} without changing the object, since for an atomic ion the induced-dipole coupling is negligible (Section~\ref{si:sec:dipole}).

\section{Platforms for narrow-band spectral comparisons}\label{si:sec:platforms}

For the narrow-band free-field comparison evaluated here, a platform would need several charge states of one species at fixed motional frequency and a sensing frequency at which the free-field term can be resolved. The cited platform examples do not demonstrate both capabilities together.

\subsection{Multiply charged ions with a logic ion}\label{si:sec:hci}

Multiply charged ions trapped together with a singly charged logic ion are the natural realisation of the charge axis, with demonstrated components for mixed-charge trapping and logic readout. A highly charged ion has been held with a singly charged logic ion, cooled sympathetically through their Coulomb coupling, in a cryogenic radio-frequency trap in which all three modes of a single logic ion have been cooled to the ground state~\cite{si:Leopold2019}; in the same trap the axial modes and the weakly coupled radial modes of a two-ion crystal containing a highly charged ion have since been cooled to the ground state~\cite{si:King2021}. Xenon ions in two charge states, Xe$^{11+}$ and Xe$^{19+}$, have each been crystallised in a $^{40}$Ca$^{+}$ Coulomb crystal in a cryogenic radio-frequency trap, and the axial modes of Xe$^{11+}$--Ca$^{+}$ strings have been characterised; no heating or decoherence rate is reported there~\cite{si:Prokhorov2026}. Quantum-logic spectroscopy, in which the internal state of the spectroscopy ion is read out through a co-trapped logic ion, provides a method for this readout~\cite{si:Schmidt2005}. Coherent laser spectroscopy of a highly charged ion by quantum logic has been performed~\cite{si:Micke2020}. A superconducting radio-frequency trap at 4.1~K has been built for this class of ions, motivated in part by the fact that their heating rate for a given field noise grows as the square of the charge state~\cite{si:Stark2021}. Highly charged ions generally lack accessible cooling and readout transitions, which is why the logic-ion architecture is used. The Ca$^{+}$/Ca$^{2+}$ example of Sec.~\ref{si:sec:channels} shows how directly this applies: Ca$^{+}$ is [Ar]4s, with the transitions used for cooling and readout, while Ca$^{2+}$ is a closed shell with none, so every point with $q>1$ needs a co-trapped logic ion. Ca$^{2+}$ made from a trapped Ca$^{+}$ by laser ionisation has been sympathetically cooled by Ca$^{+}$ and the modes of the mixed crystal have been studied~\cite{si:Kwapien2007,si:Feldker2014}, as have its linear--zigzag configurations~\cite{si:Feldker2014}.

Heating of such a crystal has been measured. In the $^{9}$Be$^{+}$--Ar$^{13+}$ trap, heating rates and the corresponding field noise were measured for the radial modes of the two-ion crystal, and the field noise of the modes dominated by the Ar$^{13+}$ ion was obtained from their heating through the relation a charge scan would test, ``for a mode dominated by a single ion with charge $Z$, $\Gamma_h\propto Z^2$''~\cite{si:King2021}; the relation is used there without being tested. Two of the rates it reports, 9.9(10) and 2.0(2) quanta/s at 4.59 and 4.41~MHz, belong to the two weakly coupled radial modes, along $x$ and along $y$, both dominated by the Ar$^{13+}$ motion, so that pair compares two directions of motion of one ion at nearly the same frequency. That work does not supply the scan, and the fixed-frequency requirement of Section~\ref{si:sec:constraint} is not tested there.

For highly charged ions the available charge states are neighbours at high $q$, and that range conditions the fit poorly. With a per-point uncertainty equal to a fraction $\rho$ of the largest rate, a scan over $q=11,\dots,14$ determines $\Atot$ to a relative uncertainty of $50\rho$, against $5.9\rho$ for $q=1,\dots,4$: the lever arm is the relative spread of $q^2$, which is small for neighbouring high charge states, while $B/\Atot$ is better determined there (\esm{20}, block 5). On such a scan the per-charge-state floors are decisive, since over so narrow a range of $q^2$ a common offset, like the $q^4$ term, is nearly degenerate with $\Atot$ (\esm{20}, block 5).

\subsection{The two-ion crystal changes the charge law}\label{si:sec:twoion}

One electrode voltage cannot hold two ions of different charge-to-mass ratio at fixed frequencies. Retuning $U_{\mathrm{dc}}\propto1/q$ fixes the single-ion frequency of the scanned ion and leaves the crystal's modes moving: for a logic ion at $q=1$ and a scanned ion of the same species at $q=1,\dots,4$, the lower axial mode falls from 1.066 to 0.736~MHz while the scanned ion's share of it falls from 0.50 to 0.16 (\esm{13}). The rate of a mode, however, depends on more than its frequency. In mass-weighted normal coordinates, with the orthonormal mode vector $u_k$, whose squared components $u_{ik}^2$ give each ion's share in the motion of mode $k$, the noise forces $q_ieE_i$ on the two ions act on mode $k$ through their projection onto the mode vector, as in Ref.~\cite[Eq.~(10)]{si:Kalincev2021}, which gives
\begin{equation}
\Gamma_k=\frac{e^2S_E(\omega_k)}{4\hbar\omega_k}\,G_k\,|\Delta\alpha_k|^2,\qquad G_k=\frac{1}{m}\Big(\sum_iu_{ik}q_i\Big)^2 ,
\label{si:eq:twoion}
\end{equation}
in the uniform-field approximation across the crystal; the reference geometry has ions 5.4 to $11.6~\upmu$m apart at $d=230~\upmu$m, and that geometry alone does not establish the required field correlations; for a single ion this reduces to the heating-rate relation of Section~\ref{si:sec:master}, and for a mode dominated by one ion to the relation used in Ref.~\cite{si:King2021}. The quantity $mG_k$ is the square of the effective charge of the mode, the charge with which the mode couples to a uniform field. For the lower mode it is 2.00, 3.85, 5.28 and 6.29 for $q=1,\dots,4$, against 1, 4, 9 and 16 for a single ion (\esm{13}): as the charge grows the mode is increasingly carried by the logic ion. The coefficient the scan reports, $A(q)=\Gamma(q)/q^2$, therefore moves with $q$ through two factors, the noise at the shifted mode frequency and the effective charge, and how they combine depends on what the scan holds fixed (Table~\ref{si:tab:twoion}).

\begin{table}[!htbp]
\centering
\caption{The coefficient a two-ion charge scan reports, $A(q)/A(1)$, for $q=2,3,4$ (lower mode, uniform field noise, \esm{13}). Upper rows: the scanned ion's single-ion frequency is held fixed, at a spectral exponent $\alpha=1.43$, with the range for $q=4$ over $\alpha\in[0,2]$, within the exponents $\alpha\le2$ for which a superposition made by momentum kicks keeps the exponent law once the hold is long (Section~\ref{si:sec:constraint}); this range includes most of the exponents listed in Section~\ref{si:sec:wins}. Lower rows: the crystal's mode frequency is held fixed, which removes the dependence on $\alpha$. Uncorrelated noise at the two ions changes the entries by at most 7.2\%.}
\label{si:tab:twoion}
\small
\begin{tabular}{@{}llcc@{}}
\toprule
held fixed & what the scan fixes & $q=2/3/4$ & $q=4$, $\alpha\in[0,2]$\\
\midrule
single-ion frequency & phase-space separation $|\Delta\alpha_k|$ & 0.74/0.59/0.48 & 0.28--0.60\\
 & separation of the scanned ion & 0.95/0.99/1.06 & 0.62--1.30\\
 & kick delivered through the logic ion & 1.18/1.21/1.18 & 0.69--1.46\\
mode frequency & phase-space separation $|\Delta\alpha_k|$ & 0.48/0.29/0.20 & ---\\
 & separation of the scanned ion & 0.74/0.66/0.62 & ---\\
 & kick delivered through the logic ion & 0.65/0.46/0.33 & ---\\
\bottomrule
\end{tabular}
\end{table}

Three conclusions follow. First, a two-ion scan does not measure $q^2$ directly: depending on the convention, $A(q)/A(1)$ at $q=4$ ranges from 0.20 to 1.46 in Table~\ref{si:tab:twoion}. Taking only the frequency shift into account, as if the mode carried the scanned ion's charge, gives 1.28, 1.50 and 1.70 at $\alpha=1.43$, which describes none of the rows.

Second, the correction is computable. It depends on the mode vectors, which follow from the charge and mass ratios and the measured mode frequencies, on the convention, and, while the single-ion frequency is held, on the noise at the two mode frequencies. That noise has to be read without the law under test. The heating of a crystal mode does not do this even where the logic ion carries most of the motion: at $q=4$ the scanned ion carries 16\% of the lower mode's motion but supplies 63\% of its coupling to a uniform field, so that its own term, the square of that share, is 40\% of the rate (\esm{13}, block i), and the field noise reported for the Ar$^{13+}$-dominated modes of Ref.~\cite{si:King2021} was obtained with that law (Section~\ref{si:sec:numbers}). A single logic ion trapped alone and tuned to each mode frequency does read that noise, but the tuning changes the electrode voltages, so this reading rests on the invariance of Section~\ref{si:sec:constraint}, established first with injected noise or with a confinement channel that does not carry the dominant noise. Holding the crystal's mode frequency instead of the single-ion frequency removes the spectral factor altogether and leaves a correction fixed by the mode vectors alone. For the freely evolving single-mode designs in Section~\ref{si:sec:constraint}, the fixed-frequency condition applies to the crystal mode.

The fit, too, has to be built for the crystal. Each channel enters a crystal mode through its own projection: with the mode frequency and $|\Delta\alpha_k|$ held, a uniform field enters through $mG_k=(u_{Lk}+qu_{Sk})^2$, with $u_{Lk}$ and $u_{Sk}$ the logic- and scanned-ion components of $u_k$, a floor stays constant, and a channel acting on the scanned ion alone, such as photon scattering, enters through $u_{Sk}^2$. The displacement terms of Section~\ref{si:sec:left} act on neither ion alone: a static force moves both ions, the logic ion farther at $q=4$ because $V_{\mathrm{rf}}\propto1/q$ weakens its pseudopotential, and each moved ion samples the common field more strongly, so at first order they enter through $4(u_{Lk}+qu_{Sk})(u_{Lk}x_L+qu_{Sk}x_S)/d$, with displacements $x_L$ and $x_S$, from the residual field and from the pull of each ion's own image and of the other ion's, that follow from the crystal's transverse Hessian, the matrix of second derivatives of its potential energy in the transverse coordinates (Section~\ref{si:app:radial}; \esm{13}, block j). Multiplying the data by the one factor that restores $q^2$ for the uniform field turns the other columns into new functions of $q$, and Design~B's null contrast then reads 0.80 per unit floor and 2.89 per unit coefficient of a scanned-ion-only $q^4$ channel instead of zero (\esm{13}, block i); with the pseudopotential frequency six times the mode frequency it reads 15 and 243 per unit of the single-ion coefficients $C_3$ and $\Asurf\cdot4b/d$ of the residual-field and image terms. In the reference geometry these readings are $4\times10^{-4}\Asurf$ per V/m of residual field and $4\times10^{-5}\Asurf$ for the image term, so the displacement columns matter for gross displacement and near the transverse stability threshold, where the logic ion's displacement diverges (block j).

The coefficient tables, the cubic tolerance and the null contrasts of Section~\ref{si:sec:identifies} are therefore single-ion results. For a crystal the fit and its null vector are recomputed from the projected columns, and four charge states carry the floor, the uniform field and one $q^4$ column, which in a compensated trap is dominated by the image displacement, leaving one degree of freedom for the null test (\esm{13}, block k; block i gives the same construction with a scanned-ion-only $q^4$ column). The residual-field displacement column, the crystal's counterpart of $C_3q^3$, is computed from the measured transverse frequencies (block j) and held to a tolerance, as $C_3$ is for one ion; fitting it as well would take a fifth charge state to keep the null test. That column is first order in the displacements, and the tolerance is set beyond it: at $q>1$ a residual field across the axis pushes the logic ion, whose pseudopotential weakens as $1/q$, farther than the scanned ion, so the crystal tilts, and the tilt mixes the mode used with the logic ion's transverse mode. With the tilt included and the mode frequency held at every field (block l), keeping the bias on $\Atot$ below 1\% in the unweighted four-point fit requires a residual field across the axis below about 7.8~V/m when the scanned ion's pseudopotential frequency is 3.5 times the mode frequency and 15~V/m when it is six times, in the reference geometry with an axially symmetric static quadrupole and for field noise along the axis; isotropic noise allows about 10~V/m at 3.5. These bounds are set by the component along the surface normal; where the surface noise dominates $\Atot$, they read $|C_3|/\Atot$ below 0.062\% and 0.039\%, with $C_3$ the single-ion coefficient of the same trap, against 0.54\% for one ion and six to nine times below what the displacement column alone would allow. The bound collapses where the logic ion's transverse frequency crosses that of the mode used, at ratios of 3.97 for $q=3$ and 5.20 for $q=4$: within 0.1 of them it is below 2.5~V/m, and at 0.01 about 0.2~V/m, so a scan keeps away from these ratios. An asymmetric static quadrupole moves the transverse frequencies, and with them the crossings and the bound; with that of Section~\ref{si:app:radial} a ratio of 3.5 no longer holds the crystal at $q=4$. The tilt hardly depends on the distance to the electrodes: between 100 and 900~$\upmu$m the bound in V/m changes by 15\%, while in units of $C_3$ it tightens roughly as $1/d$. The floors are defined as for one ion, by the control measurements of Section~\ref{si:sec:designs}, here run through the logic ion on the mode used; the logic ion's share of the lower mode grows from 0.50 at $q=1$ to 0.84 at $q=4$ (\esm{13}, block a), so the parts of a floor that act through that mode, such as preparation and readout, change with the charge state and are measured in each one rather than carried over from $q=1$.

The correction has an uncertainty of its own, set by the noise correlation between the two ions. The rate of each mode is linear in the correlation coefficient of the fields at the two ions, so a coefficient common to all charge states gives entries between those for uniform and for fully uncorrelated noise, which differ by at most 7.2\% (Table~\ref{si:tab:twoion}). The ion spacing, however, grows from 5.4 to 11.6~$\upmu$m across the scan while the single-ion frequency is held (\esm{13}, block a), so the coefficient changes with the charge state, by an amount the correlation model sets: for a correlation of $1-(s/d)^2$, one simple model of decorrelation on the scale of $d$ at the spacing $s$, the entries move by a fraction of at most $9\times10^{-4}$ (\esm{13}, block f), and models that decay faster with $s$ move them more. The correction therefore needs the noise correlation at the spacings used.

The single-ion non-identifiability result extends to a crystal when the channel response columns, evaluated across charge states after projection onto the measured mode, are proportional. Independently characterised spatial noise correlations can make these columns linearly independent. Identifying all fitted amplitudes then requires the complete design matrix, including background and contamination columns, to have full column rank; nearly proportional columns can still amplify measurement errors. These additional inputs and a full-rank fit do not establish practical sensitivity to the small free-space reference contribution considered here.

Third, the stretch mode, in which the two ions move in opposite directions, does not couple to a uniform field at $q=1$ and does for $q>1$ (\esm{13}, block d); in crystals of mixed charge, modes other than the centre-of-mass mode have been excited with an applied radio-frequency field~\cite{si:Kwapien2007,si:Feldker2014,si:Heugel2016}. A scan that includes $q=1$ therefore cannot be normalised on it.

With these corrections in place, a fit built from the projected columns with the residual field held below the bound that the tilt sets, and a crystal that stays transversely stable in every charge state (Section~\ref{si:app:radial}), a scan with a logic ion of the same element, as computed here, can be run at the cost of measured inputs per charge state: the noise at the mode frequencies, the transverse frequencies, and the noise correlation between the two ions at the spacing used, or a bound on it. For the highly charged ion platform, whose logic ion is lighter and of another element, the mode vectors, the columns and the transverse thresholds follow from the same construction with the actual mass and charge ratios and have to be recomputed.

\subsection{Other platforms}\label{si:sec:other}

A neutral baseline in the same apparatus is an engineering target. Neutral Rb atoms and a Ba$^{+}$ ion have been held in a common optical potential with the radio-frequency field switched off~\cite{si:Schmidt2020}, and optical trapping of a single ion has been demonstrated with a lifetime of milliseconds~\cite{si:Schneider2010}. Design A requires comparable interferometric trajectories and coherence for the same species in the neutral and charged configurations. Section~\ref{si:sec:errors} shows that dropping the neutral point leaves $\Gamma_0$ to be extrapolated and, under equal absolute errors, costs no precision on the coefficients.

Levitated charged particles allow the charge to be varied over many units, and there the induced-dipole coupling of Section~\ref{si:sec:dipole} is no longer negligible; their motional frequencies are in the kilohertz range, further below any crossing. A spatial superposition of a micrometre-sized charged particle co-trapped with an atomic ion has been proposed in detail, with a stated macroscopicity, a measure of the size of a superposition, of up to 17~\cite{si:Leontica2022}; the particle carries about 430 elementary charges, and the superposition is made in the centre-of-mass mode of the pair, near 9~kHz for the 1~MHz ion frequency of that proposal (\esm{07}, block 9), so it belongs with the other levitated particles. Charged systems above the megahertz band exist but offer no charge axis: electrons confined in a room-temperature microwave Paul trap with secular frequencies tunable over tens to hundreds of megahertz~\cite{si:Matthiesen2021}, and the motion of a single electron on solid neon coupled to a microwave photon in a superconducting resonator, with an energy relaxation time $T_1=15~\upmu$s~\cite{si:Zhou2022}. In both, the charge is one electron and cannot be stepped. Penning traps are a further candidate: their field noise can be far lower than in radio-frequency traps~\cite{si:Borchert2019}, but the frequency-matching and readout requirements derived here would have to be re-derived for their modes, which we do not attempt.

\subsection{Requirements}\label{si:sec:requirements}

For the supporting narrow-band spectral comparison, five requirements follow from Sections~\ref{si:sec:identifies}--\ref{si:sec:platforms}:
\begin{enumerate}
\item Raise the motional frequency. For superpositions made by nanosecond momentum kicks in a mode confined by a static potential, such as the axial mode, and held for 13 to 441 periods, the ratio of Eq.~\eqref{si:eq:ratio} at 4.41~MHz stays within 7.1\% of its narrow-band value or below it, and kicks as short as 1~ps raise it there by less than a factor of 4 even for a single period (Section~\ref{si:sec:samefreq}), so the frequency of the motion itself has to rise. At a given frequency the ratio scales as $d^\beta$ with the ion--electrode distance, $\beta=4$ for the surface noise assumed here, so a rise obtained by shrinking the trap gains less than the same rise at fixed distance and can lose. At fixed electrode voltages and drive frequency, for a trap scaled as a whole, the net change goes as $d^{1-\alpha}$ under static confinement, a loss for $\alpha<1$. Under the radio-frequency pseudopotential it goes as $d^{-2-2\alpha}$ for the secular line alone; with the micromotion sidebands of Section~\ref{si:sec:samefreq} counted it goes as $d^{-2.36}$ at $\alpha=1$ and $d^{-3.26}$ at $\alpha=1.43$ from $q_M=0.30$, and approaches $d^{-2\alpha}$ at small $q_M$ (\esm{15}, block e). The Mathieu parameter $q_M$ then grows as $d^{-2}$ and leaves the stability region once the trap is shrunk by a factor of 1.74 from $q_M=0.30$ (\esm{07}, block 4). Raising ion-trap motional frequencies by an order of magnitude, to 30~MHz and more, has been proposed together with the trap parameters that set them~\cite{si:Rasmusson2026}, and electrons have been held in a microwave Paul trap at tens to hundreds of megahertz~\cite{si:Matthiesen2021}, though without a charge axis.
\item Measure the noise there. This is the precondition for item~1. Trap field-noise spectra exist below about 20~MHz, and Section~\ref{si:sec:wins} shows that no extrapolation of them is licensed, so without in-situ spectra well above 20~MHz the target frequency for item~1 cannot be stated. At the steep end of the reported exponents a measurement near 100~MHz would already discriminate.
\item For the free-evolution designs considered here, fix the frequency across charge states: the axial frequency for a single ion, the frequency of the mode used for a crystal, together with the radial Mathieu parameter (Sections~\ref{si:sec:constraint} and \ref{si:sec:twoion}); a crystal must also stay transversely stable in every charge state, with its transverse frequencies measured (Section~\ref{si:app:radial}).
\item Keep the environment temperature below $\hbar\omega/k_B$ at whatever frequency item~1 reaches. The condition relates temperature to frequency: 0.096~K at 2~GHz, 0.48~K at 10~GHz, 4.5~K at 94~GHz (\esm{07}, block 7); item~2 has to supply the frequency that would turn it into a number.
\item Provide several charge states of one species on comparable trajectories, with the per-state floors measured and the mode structure of the crystal accounted for (Section~\ref{si:sec:twoion}).
\end{enumerate}
The reviewed platforms have not combined the required sensing frequencies with calibrated noise spectra and comparable charge-state trajectories.

\section{Channels that do not enter the \texorpdfstring{$q^2$}{q2} sum}\label{si:app:channels}

\subsection{Elastic photon scattering}\label{si:app:thomson}

For a $^{40}$Ca$^{+}$ ion in a 10~K blackbody field the rate of elastic photon scattering is $7.6\times10^{-20}$~s$^{-1}$, the photon number density times the Thomson cross-section times $c$ (\esm{08}, E5). Against the $q^2$ rate $\Asurf=7.0\times10^{2}$~s$^{-1}$ of the reference scenario (Section~\ref{si:sec:left}), that is $B/\Asurf\approx1.1\times10^{-22}$. Decoherence needs path resolution as well, which suppresses the scattering channel further, so this bounds it from above.

\subsection{Electronic quadrupole and magnetic moments}\label{si:app:multipole}

An ion whose electronic state has total angular momentum $J\ge1$ carries an electric quadrupole moment $Q$, which couples to the field gradient; for $J\le1/2$, as in the ground state of Ar$^{13+}$~\cite{si:Micke2020}, it vanishes. Over a branch separation $\Delta x$ that coupling is of size $Q\,\delta E\,\Delta x/L^2$ against $qe\,\delta E\,\Delta x$ for the monopole, where $L$ is the spatial scale of the field. Taking the radius of the outer electrons of charge state $q$ as $a_0/q$, with $a_0$ the Bohr radius, and $L$ equal to the 230~$\upmu$m ion--electrode distance, the ratio $Q/(qeL^2)$ is of order $5\times10^{-14}$ at $q=1$ and falls as $q^{-3}$ (\esm{07}, block 8). The estimate of the radius is crude, but the ratio would have to grow by many orders of magnitude to matter. The ion's magnetic moment couples to magnetic-field noise and so does not enter the $q^2$ sum; it does imply that $\Gz$ differs between charge states, since $g$-factors and level structure change with the charge state.

\subsection{Background-gas collisions}\label{si:app:collisions}

Background-gas collisions proceed through the ion--induced-dipole potential, which falls as $r^{-4}$ with a strength proportional to $q^2$. The Langevin capture rate is proportional to $q$; a micrometre superposition is also decohered by glancing elastic collisions, whose cross-section scales as the two-thirds power of that strength in an eikonal estimate (one that counts the phase a passing molecule imprints along a straight path), giving a rate $\propto q^{4/3}$ (\esm{17}, block 2). Either way the term is not an even power of $q$; Section~\ref{si:sec:constraint} gives the remedy.

\subsection{The induced-dipole systematic}\label{si:sec:dipole}

The energy of an induced dipole is $-\tfrac12\alpha_{\mathrm{pol}}E^2$. With the field at the particle written as the static trapping field $E_0$ plus the noise $\delta E$, the force $\alpha_{\mathrm{pol}}(E\cdot\nabla)E$ has a term linear in the noise, $\alpha_{\mathrm{pol}}\,\delta E\,\partial_xE_0$, and a term quadratic in it. For a particle confined by a static field, the confining gradient is fixed by the motional frequency, $qe\,\partial_xE_0=-m\omega^2$, so the linear term acts on the same noise as the monopole coupling $qe\,\delta E$ with the ratio
\begin{equation*}
r_{\mathrm{cross}}=\frac{\alpha_{\mathrm{pol}}\,m\omega^2}{(qe)^2},
\end{equation*}
independent of bandwidth (\esm{05}, block B). The total linear coupling is $qe\,\delta E\,(1-r_{\mathrm{cross}})$, so the rate changes by the factor $(1-r_{\mathrm{cross}})^2$, and over a charge scan at fixed $\omega$ the law becomes $q^2[1-\kappa(q)/q^2]^2$, with $\kappa(q)=\alpha_{\mathrm{pol}}(q)\,m\omega^2/e^2$ and $\alpha_{\mathrm{pol}}(q)$ the polarisability of charge state $q$; this law is not a power of $q$. For $^{40}$Ca$^{+}$ at 1.066~MHz, with a representative polarisability of 75 atomic units, $r_{\mathrm{cross}}=1.4\times10^{-13}$; it would reach 1\% for a particle of that mass only above $5\times10^{12}$ atomic units, so the conclusion does not depend on the value, and the quadratic term is smaller again, $1.6\times10^{-21}$ in a 1~MHz band (\esm{05}). For any atomic or molecular ion the systematic is negligible. For a levitated dielectric sphere it need not be: a silica sphere of radius $1~\upmu$m carrying 100 to 1000 elementary charges at a motional frequency of 1 to 10~kHz would have $r_{\mathrm{cross}}$ between $7.6\times10^{-4}$ and 7.6 if it were held by a static field, which at these parameters needs gradients of $2.3\times10^{9}$ to $2.3\times10^{12}$~V/m$^2$, $10^2$ to $10^5$ times that of the reference ion trap (\esm{05}). Such particles are held by radio-frequency or optical fields in practice, for which the cross term has to be worked out separately; for them the charge law has to be modelled with the induced dipole included.

\section{Radial stability across the scan}\label{si:app:radial}

An exact Floquet calculation (the stability analysis of the periodically driven motion) shows that in a trap operated at $q_M=0.30$ for $q=1$, the radial frequency at $q=3$ is already 4.24 times its $q=1$ value at $a_M=0$ (4.62 at $a_M=-0.01$), against 3.00 in the pseudopotential approximation (\esm{15}, block d). Between $q=1$ and 2 it grows as $q^{1.10}$, which is why the apparent exponent of Section~\ref{si:sec:constraint} is 0.43 rather than 0.57 at that working point; over $a_M\in[-0.01,0.01]$ the apparent exponent ranges from 0.23 to 0.58 (\esm{15}, block d). The retuning $U_{\mathrm{dc}}\propto1/q$ holds the parameter $a_M$ fixed, but not at zero; for $a_M\in[-0.01,0.01]$ the boundary lies between 0.900 and 0.916, so the $q=3$ point sits on the edge (\esm{15}, block d). Retuning $V_{\mathrm{rf}}\propto1/q$ removes the problem.

In a two-ion crystal that retuning holds only the scanned ion's $q_M$; the logic ion's falls as $1/q$, and with the static curvature retuned to hold the lower axial mode, the Coulomb repulsion between the two ions can push the pair off the axis. For equal masses and an axially symmetric static quadrupole the linear crystal stays transversely stable at $q=2$, 3 and 4 only if the scanned ion's radial pseudopotential frequency exceeds 1.92, 2.63 and 3.35 times the axial mode frequency; at a ratio of 3 the exact coupled Floquet multiplier at $q=4$ is 1.028 for $q_M=0.10$ and 1.088 for $q_M=0.30$ (a modulus above 1 means that the transverse motion grows, so the crystal is unstable), and at 3.5 the crystal is stable (\esm{15}, block g). A static quadrupole that defocuses one transverse direction $1+\zeta$ times as strongly as the symmetric one raises these ratios, to 2.08, 2.87 and 3.64 at $\zeta=0.5$, so that 3.5 no longer suffices at $q=4$ (block g). The structure and stability of linear crystals have been studied as functions of temperature and of the trap's axial-to-radial anisotropy, with Ar$^{11+}$ in Be$^{+}$ crystals at two trap settings~\cite{si:Rueffert2024}, and in crystals of Ca$^{2+}$ with Ca$^{+}$ the transition from a linear to a zigzag configuration depends on the position of the doubly charged ion and on the trap parameters, since the static and dynamic parts of the confinement scale differently with the charge-to-mass ratio~\cite{si:Feldker2014}. Holding the scanned ion inside the Mathieu stability region therefore does not keep the crystal on the axis, and its transverse stability has to be checked in every charge state, from the transverse Hessian where the pseudopotential holds and by a coupled Floquet calculation near the boundary.

\section{The straight-line soft-photon formula}\label{si:app:straight}

This appendix sets out the closed-form result for a path of straight segments with which Section~\ref{si:sec:cat} compares the trapped cat.

\subsection{What \texorpdfstring{$\Delta v$}{Delta v} means}\label{si:sec:dv}

The closed form quoted in Section~\ref{si:sec:cat} is the non-relativistic vacuum dephasing factor of Ref.~\cite{si:Manshouri2025}, Eq.~(27) and Eq.~(A19) of its appendix in arXiv:2510.18833v1, the version to which the equation numbers here refer; the destruction of coherence through bremsstrahlung emitted by the relative motion of the two components was analysed earlier in Ref.~\cite{si:BreuerPetruccione2000}. The velocity in it is the relative velocity of the two branches. The sentence introducing Eq.~(27) in that version writes the maximal separation as $\xi=vt_f$, with $v$ the particle velocity and $t_f$ the time of maximal separation; the step (A17)$\to$(A19) instead requires $\xi/t_f=2v$, since $(1/2v)\,\mathrm{artanh}(2v)-1=(2v)^2/3+O(v^4)$. We use the latter reading, which is the one consistent with the appendix, and re-derived the formula independently from the dipole radiation of the difference current and the overlap of the two coherent field states, recovering the coefficient $2\alpha_{\mathrm{fs}}/\pi$ (\esm{01}, checks E and F). Two further points are needed when the formula is applied here. Its sign convention differs between the main text and the appendix, and we take $\chi$ positive throughout. Its validity conditions are stated there for an electron of mass $m_e$: a low-energy condition, $\hbar\omega\ll m_ec^2$, which the source also writes as $\bar\lambda\gg\bar\lambda_C$ (the reduced wavelength large compared with the reduced Compton wavelength), and a semiclassical description of the current, which requires the velocity uncertainty to be small compared with the velocity. For a trapped ion the cutoff is set by the trajectory instead (Section~\ref{si:sec:cutoff}), and the electron rest-mass frequency serves only as an upper reference.

The infrared behaviour of soft-photon decoherence depends on how the asymptotic states are dressed: with infrared dressing, the leading soft photons carry no which-path information, and the sub-leading contribution takes a time-independent form set by the size of the interferometer~\cite{si:DeLisle2024}. The closed loop used here is already infrared-finite: $\Delta\tilde{x}_T(\omega)$ tends to $\int_0^T\Delta x\,dt$ as $\omega\to0$ while $\Sfree\propto\omega^3$, so the logarithm in the closed form is an ultraviolet one. Whether it survives a fully dressed treatment does not affect the results of Sections~\ref{si:sec:channels}--\ref{si:sec:spectral}: the degeneracy of Section~\ref{si:sec:channels} follows from the coupling alone, the spectral criterion of Section~\ref{si:sec:spectral} is a ratio in which the trajectory cancels in the narrow-band limit, and the trapped-cat rate of Section~\ref{si:sec:cat} is a narrow-band emission rate at $\omega_z$.

\subsection{The cutoff is a property of the trajectory}\label{si:sec:cutoff}

The logarithm comes from a trajectory with instantaneous velocity changes, whose acceleration spectrum extends to arbitrarily high frequency. A momentum kick of finite duration $\tau$ rolls the spectrum off at $\omega\approx1/\tau$, so $\ln\Lambda=\ln(g\,\Omega_{\max}t_f)$ with $\Omega_{\max}=1/\tau$ and $g=e^{\gamma_E}$, $\gamma_E$ being Euler's constant. Any kick that can be made lasts far longer than $\hbar/(m_ec^2)=1.3\times10^{-21}$~s, so $\Omega_{\max}$ lies far below the electron rest-mass frequency $m_ec^2/\hbar$, $m_e$ the electron mass, which serves only as an upper reference. For $t_f=1$~s, a microsecond kick gives $\ln\Lambda=14.4$ and a picosecond kick 28.2, against 48.7 at the rest-mass frequency (\esm{01}, check H). The choice moves the result by a factor of a few, and it is a parameter of the apparatus; every rate in Section~\ref{si:sec:cat} states its $\Omega_{\max}$.

\section{Exponent, rate and decay time}\label{si:app:exponents}

Script~05 of \path{ESM_1.zip} keeps apart four quantities that are easily conflated: the exponent $\chi$, a Markovian rate $\chi/T$, the Gaussian decay time $T_2^{*}$ defined by $\chi=(T/T_2^{*})^2$, and the exponent with which an error in a parameter transfers to each. The distinction matters whenever a tolerance is quoted, since one parameter error can transfer to these quantities with different exponents. An example outside the motional superposition analysed here shows it: if the two branches differed in electronic state, as in an internal-state interferometer, a polarisability difference $\dalp$ between them would dephase them with $\chi\propto(\dalp)^2$ in both the white-noise and the quasi-static limit, while $1/T_2^{*}\propto|\dalp|$ in the quasi-static limit; a calibration requirement on $\dalp$ therefore has to name the observable it constrains (\esm{05}, blocks A and D).

\section{Public heating data as a calibration example}\label{si:app:public-heating-calibration}

The measurements of Ref.~\cite{si:Sagesser2026} use a single $^{9}$Be$^{+}$ ion in a Penning trap. We use the axial mode, whose sensing direction is the source's $z$ axis; the physical $y$ coordinate denotes height above the surface. For this fixed ion, dividing the source's axial heating-to-noise relation at two records gives
\begin{equation}\label{si:eq:public-heating-ratio}
 \frac{S_{E,z}(2\pi f_b,\mathbf r_b)}{S_{E,z}(2\pi f_a,\mathbf r_a)}
 = \frac{f_b\dot{\bar n}_b}{f_a\dot{\bar n}_a}.
\end{equation}
Here $S_{E,z}$ is the axial electric-field-noise spectral density, $\mathbf r_a,\mathbf r_b$ are the recorded physical positions, and $\dot{\bar n}_a,\dot{\bar n}_b$ are the axial heating rates. Frequencies $f_a,f_b$ are in Hz; the source's numerical frequencies in MHz are multiplied by $10^6$ before use in $2\pi f$. The conversion factor cancels in the ratio. We evaluate each spectral density at its recorded frequency and apply no unmeasured spectral-law correction.

The deposited figure-index lists select 28 axial records near nominal 2.6~MHz. Grouping by measurement date and both circuit flags gives 15 strata, of which eight contain distinct positions and yield 19 unordered within-group pair ratios. For the illustrative subsets in Table~\ref{si:tab:public-heating-calibration}, we select the stratum with the largest number of distinct positions and the one with the largest number of collinear positions, breaking ties by date and flags, rather than by the ratio magnitude. These choices were made after inspecting the data and were not preregistered. The respective frequency ranges are 2.59876--2.60044~MHz and 2.59947--2.60007~MHz. There is no multi-position group with exactly equal recorded frequency, date and both flags, so these data do not provide a strictly matched position-only comparison.

\begin{table}[htbp]
\centering
\small
\caption{Axial spectral-density ratios from the deposited heating-rate register. Coordinates are physical $(x,y,z)$ in $\upmu$m; the position before the slash is the numerator. For the two selected groups, all pairs differing in only one physical coordinate are shown. The February 6 records have both circuit flags false, and the February 26 records both true. Errors are propagated quoted $1\sigma$ rate errors, assuming independent numerator and denominator errors. Ratios sharing a record are correlated.}
\label{si:tab:public-heating-calibration}
\begin{tabular}{lll}
\toprule
Date & Positions: numerator / denominator & Spectral-density ratio \\
\midrule
2024-02-06 & $(100,100,0)/(-100,100,0)$ & $1.46\pm0.35$ \\
2024-02-06 & $(0,100,100)/(0,100,-100)$ & $1.13\pm0.18$ \\
2024-02-26 & $(0,100,0)/(0,75,0)$ & $0.242\pm0.018$ \\
2024-02-26 & $(0,452,0)/(0,75,0)$ & $0.0115\pm0.0029$ \\
2024-02-26 & $(0,452,0)/(0,100,0)$ & $0.047\pm0.012$ \\
\bottomrule
\end{tabular}
\end{table}

The data README calls the deposited rate errors one-sigma standard errors, whereas the published figure caption calls its error bars one standard deviation. We retain the deposited errors without converting between these descriptions or using them for significance tests. Frequency errors, cross-record covariances and a time-drift model are not supplied. The table is a calibration example for tracking documented conditions, not a charge-state scan, a dephasing measurement or a numerical control budget for the radio-frequency proposal. The selection, record identifiers and reproduction commands are in \path{Supplement_public_heating.txt}.

\section{Independent actuator gains and a specified covariance example}\label{si:sec:independent-actuator-gains}
For each fixed charge let $M\ddot x+Kx=F$ start from coincident branches. The quantities $x$ and $\delta x$ are branch separations. Define the matrix Green function
\[
 R(t)=M^{-1/2}\Omega^{-1}\sin(\Omega t)M^{-1/2},
 \qquad \Omega^2=M^{-1/2}KM^{-1/2}.
\]
For two independent constant gains, the complete sensitivity is
\[
 \delta x(t)=\lambda_L u_L(t)+\lambda_Su_S(t),\qquad
 u_j(t)=\int_0^tR(t-s)e_je_j^TF(s)ds.
\]
This formula includes the residual displacement and velocity at the final time. The field-coupling error kernel is $\delta k=(\delta x_L,q\delta x_S)^T$; division by $q$ gives the charge-normalized error. For the specified charge-quadratic positional noise, the additional phase error is $(eq^2/\hbar)\int\delta x_S\eta\,dt$.

For the archived unmodulated example, take a jointly Gaussian ordinary field and an independent additional field, both white. With one-sided densities per Hz, the non-centred phase-error bound is
\begin{align*}
 V_\delta={}&\frac{e^2S_{E,1}}{2\hbar^2}\int_0^T
 [\delta x_L^2+q^2\delta x_S^2+2\rho q\delta x_L\delta x_S]dt\\
 &+\frac{e^2q^4S_{\eta,1}}{2\hbar^2}\int_0^T\delta x_S^2dt,
 \qquad \epsilon_{\rm phase}\le\sqrt{V_\delta}.
\end{align*}
The ordinary baseline has $S_{\eta,1}=0$. For this example we use the candidate's larger positive covariance to bound both hypotheses. For another common-phase class the covariance bound must be independently supplied. A nominal phase-RMS bound alone need not control a kernel error in a different spatial direction.

Let $O^TM^{-1/2}KM^{-1/2}O=\operatorname{diag}(\omega_j^2)$ and define mass-normalized final residuals $X=O^TM^{1/2}\delta x(T)$, $V=O^TM^{1/2}\delta\dot x(T)$. Independent thermal modes with means $\bar n_j$ have motional contrast
\[
 |c_{\rm mot}|=e^{-D},\qquad
 D=\sum_j\frac{2\bar n_j+1}{4\hbar}
       (\omega_jX_j^2+V_j^2/\omega_j).
\]
A calibrated deterministic phase can be removed, or the phase-offset-invariant modulus test can be used; $1-e^{-D}$ then bounds the overlap loss. This thermal Gaussian-state formula uses the declared mode occupations. General motional states require their measured displacement characteristic function instead.

This reproducible unmodulated example uses the difference trajectory, $q=1,2$, equal masses $40\,\mathrm u$, separation $10~\upmu$m, $\ell=20$~nm and $T=10~\upmu$s. Each gain lies in $[-10^{-3},10^{-3}]$. Integrating the two unit-gain sensitivities once gives all four corners. The positive quadratic form $V_\delta$ and $D$ attain their maxima over the gain rectangle at corners. Thus each hypothesis radius can be bounded by
\[
 \epsilon_q=\epsilon_{\rm stat}+0.002+
       \max_{\text{corners}}\sqrt{V_\delta}
       +\max_{\text{corners}}(1-e^{-D}),
\]
with the $0.002$ calibration allowance covering the other errors once. Taking $\bar n_j\le10$, the complex-coherence design certificate has a sufficient interval in this example $0.00809<\gamma<0.28778$. This is a covariance-calibrated example; the $1$~MHz modulus forecast in the main article uses its own common-gain and spatial calibration conditions. The rounded interval lies strictly inside the calculated roots.

The dimensionless maximum Euclidean error of the normalized kernel, divided by $\ell$, is at most $0.004585$ for $q=1$ and $0.004471$ for $q=2$. The largest ground-state exponent $D_0$, obtained with every mode in its ground state, is below $5.90\times10^{-11}$ and $1.38\times10^{-13}$ respectively. For $\bar n_j\le10$, the thermal exponent satisfies $D\le21D_0$. These small closure losses refer to this harmonic pulse and its gain errors. The phase radius also accounts for errors accumulated during the pulse.

The accompanying \texttt{independent\_gain\_check.py} records parameters, all gain corners, covariance terms, residuals, mode frequencies, software versions and numerical roots in \path{ESM_6.zip}. It evaluates the added actuator-error calculation separately from the existing control and public-data analyses.

\section{Finite-mode source projections and response-model comparison}\label{si:sec:finite-source-projections}
For a positive reference measure of total rate $\nu$ at the axial modes $\pm\pi/(3s_0)$, the exact branch-density difference has squared magnitude
\[
 |\Delta n|^2=4[\sin^2(qu)+q^2\sin^2u
             \pm2q\sin(qu)\sin u\cos(k_0s_0)],
 \quad u=k_0g/2.
\]
Multiplication by $\nu/2$ and integration over the complete pulse gives $B_{q,\pm}$. For $s_0=10~\upmu$m, $\ell=20$~nm, $T=10~\upmu$s and $g=\ell\sin^6(\pi t/T)$ the projections, quoted per unit rate, are
\begin{center}
\begin{tabular}{crr}
\toprule
$q$ & $B_{q,+}/\nu$ (s) & $B_{q,-}/\nu$ (s)\\
\midrule
1 & $1.484295587\times10^{-11}$ & $4.947651956\times10^{-12}$\\
2 & $5.937180021\times10^{-11}$ & $1.979060007\times10^{-11}$\\
\bottomrule
\end{tabular}
\end{center}
Both the direct integral and a sine-series moment evaluation give these values. For $q=1$, $B_{1,+}/B_{1,-}=3$ exactly. For $q=2$ the ratio is approximately $2.999999999999648$; the equality to 3 belongs to the leading small-amplitude expression. An exact-source implementation $\Lambda=\zeta\Lambda_V$ gives $\chi^{\rm src}_{q,\pm}=\zeta B_{q,\pm}$. A lower relation $d\Lambda\ge\zeta d\Lambda_V$ supplies inequalities, with the excess positive measure contributing its own spatial response.

The Gaussian positional model's modulus region follows by solving two linear equations in $a$ and $\gamma$. The bath pair gives the background boundary
\[
 a_*=[16\ln|z_1^Q|-\ln|z_2^Q|]/12
      =0.148608556546984338\ldots.
\]
This is the boundary for that specified Gaussian family. The positive common-phase witness has a different zero. The phase-blind witness is a lower bound on the original complex witness, and their agreement for the displayed bath pair and centred positional example follows from $0\le z_2\le z_1^2$. The supplied high-precision calculation records the exact bath formula, source parameters and integral/series comparison separately from existing numerical data.

\clearpage
\endgroup

\end{document}